\documentclass[11pt,reqno]{amsart}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{hyperref}

\hypersetup{
  colorlinks=true,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue,
  pdftitle={From Inviscid Self-Similar Profiles to Fractional and Viscous Blow-Up for the Generalized Constantin-Lax-Majda Equation},
  pdfauthor={Whetstone Math},
  pdfcreator={},
  pdfproducer={}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\N}{\mathbb{N}}

\newcommand{\Hilb}{\mathcal{H}}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\ip}[2]{\left\langle #1, #2 \right\rangle}

\title[Fractional and Viscous Blow-Up Transfer for gCLM]{From Inviscid Self-Similar Profiles to Fractional and Viscous Blow-Up for the Generalized Constantin--Lax--Majda Equation}

\author{Whetstone Math}
\date{December 30, 2026}

\begin{document}

\begin{abstract}
We prove an analytic transfer theorem from smooth inviscid self-similar profiles to finite-time blow-up for the one-dimensional fractionally and viscously dissipative generalized Constantin--Lax--Majda (gCLM) equation
\[
  \partial_t \omega + a u \omega_x = u_x \omega - \nu (-\Delta)^{\alpha/2}\omega,
  \qquad u_x = \Hilb(\omega), \qquad u(0, t) = 0,
\]
with $a \in \R$, $\alpha \in (0, 2]$, and $\nu \ge 0$. Given any admissible smooth odd outgoing inviscid self-similar profile $(\Omega_*, c_l)$ with $c_l \in [0, 2)$ (the $L^2(\R)$ integrability range within non-expanding whole-line profiles), for every $\alpha \in (0, 2]$ satisfying $\alpha c_l < 1$---including classical viscosity $\alpha = 2$ whenever $0 \le c_l < \frac{1}{2}$---and every $\nu \ge 0$, there exist $\omega_0 \in C_{c,\mathrm{odd}}^\infty(\R)$ and $T > 0$ whose classical solution converges in fixed self-similar coordinates to $\Omega_*$ in $H^2(\R)$ as $t \to T^-$ with $\omega_x(0, t) = (T - t)^{-1-c_l}\bigl(\Omega_*'(0) + O((T - t)^{\gamma_0})\bigr) \to -\infty$.

Combined with the smooth inviscid profiles of Huang--Qin--Wang--Wei (\emph{Arch.\ Ration.\ Mech.\ Anal.}~248, 2024), this yields asymptotically self-similar blow-up from $C_{c,\mathrm{odd}}^\infty(\R)$ data for all $a \in [-\frac{1}{2}, \underline{a}]$ ($\underline{a} = \frac{400}{848 - 9\pi^2} \approx 0.5269$) and all $\alpha \in (0, 2] \cap (0, 1/c_l(a))$, including classical viscous ($\alpha = 2$) blow-up on $a \in \bigl(\frac{64}{400 - 27\pi^2}, \underline{a}\bigr] \approx (0.4793, 0.5269]$. Conditionally on the sharper focusing and critical-profile bounds of the preprint Hou--Qin--Song (2026), the viscous interval extends to $a \in \bigl[\frac{64}{400 - 27\pi^2}, \frac{17 + 16\log 2}{53 - 16\log 2}\bigr] \approx [0.4793, 0.6703]$ and covers the critical $c_l = 0$ whole-line Schwartz profile. Specializing to $a = -1$ yields a conditional transfer theorem for the fractionally dissipative C\'ordoba--C\'ordoba--Fontelos (CCF) equation from globally nonnegative data $\theta_0 \in C_{c,\mathrm{even}}^\infty(\R)$ for every $\alpha \in (0, \frac{1}{1+\lambda_*})$ and $\nu \ge 0$, with $0 \le \theta \le \norm{\theta_0}_{L^\infty}$, $\theta_{xx}(0, t) \to -\infty$, $[\theta(\cdot, t)]_{\dot C^{0, 1/2}} \to +\infty$, and pre-blow-up convergence of $\varepsilon\partial_{xx}$ vanishing-viscosity regularizations.
\end{abstract}

\maketitle

\section{Introduction and Main Results}

We study finite-time singularity formation for the one-dimensional fractionally and viscously dissipative generalized Constantin--Lax--Majda (gCLM) equation (also called the Okamoto--Sakajo--Wunsch model \cite{ConstantinLaxMajda1985, DeGregorio1990, OkamotoSakajoWunsch2008}) on $\R$:
\begin{equation}\label{eq:dgclm}
  \partial_t \omega + a u \omega_x = u_x \omega - \nu (-\Delta)^{\alpha/2}\omega,
  \qquad u_x = \Hilb(\omega), \qquad u(0, t) = 0,
  \qquad \omega(\cdot, 0) = \omega_0,
\end{equation}
where $a \in \R$ tunes the relative strength of advection against vortex stretching, $\alpha \in (0, 2]$, $\nu \ge 0$, $\Hilb(f)(x) := \frac{1}{\pi}\mathrm{p.v.}\int_{\R} \frac{f(s)}{x - s}\,ds$ is the Hilbert transform on $\R$, and $(-\Delta)^{\alpha/2}$ is the fractional Laplacian with Fourier symbol $|\xi|^\alpha$: for $\alpha = 2$, $(-\Delta)\omega = -\omega_{xx}$, while for $\alpha \in (0, 2)$,
\[
  (-\Delta)^{\alpha/2} f(x) = c_\alpha\,\mathrm{p.v.}\int_{\R} \frac{f(x) - f(s)}{|x - s|^{1+\alpha}}\,ds,
  \qquad c_\alpha = \frac{2^\alpha \Gamma\!\left(\frac{1+\alpha}{2}\right)}{\sqrt{\pi}\,\bigl|\Gamma\!\left(-\frac{\alpha}{2}\right)\bigr|} > 0.
\]
When $a = -1$ and $\omega = \theta_x$ is odd with even primitive $\theta(x, t) := -\int_x^\infty \omega(s, t)\,ds$, we have $\Hilb(\theta)(0, t) = 0$ and $\partial_x\Hilb(\theta) = \Hilb(\omega) = u_x$, so $u = \Hilb(\theta)$ and \eqref{eq:dgclm} is the $x$-derivative of the fractionally dissipative C\'ordoba--C\'ordoba--Fontelos (CCF) active-scalar equation \cite{CCF2005}:
\begin{equation}\label{eq:fccf}
  \partial_t \theta - \Hilb(\theta)\,\theta_x + \nu (-\Delta)^{\alpha/2}\theta = 0,
  \qquad \theta(\cdot, 0) = \theta_0.
\end{equation}

\subsection{Background and relation to prior and contemporaneous work}

Equation~\eqref{eq:dgclm} and its $a = -1$ active-scalar counterpart \eqref{eq:fccf} are canonical one-dimensional models for the competition between nonlocal advection, vortex stretching, and fractional or classical viscosity in the 2D surface quasi-geostrophic (SQG) equation and the 3D incompressible Euler and Navier--Stokes equations:
\begin{itemize}
  \item \textbf{Inviscid gCLM profiles, essential spectra, and inviscid blow-up ($a \le 1$):} Finite-time blow-up for inviscid CLM ($a = 0$) was proved in \cite{ConstantinLaxMajda1985}, and for all $a < 0$ via Lyapunov functionals in \cite{CCF2005, CastroCordoba2010}. Self-similar blow-up profiles were constructed perturbatively near $a = 0$ \cite{ElgindiJeong2020, ElgindiGhoulMasmoudi2021, ChenHouHuang2021}, near $a = 1/2$ \cite{Chen2020, LushnikovSilantyevSiegel2021}, and at $a = 1$ (De Gregorio, computer-assisted) \cite{ChenHouHuang2021}. Huang, Qin, Wang, and Wei \cite{HQWW2024} unified the entire range $a \le 1$ through a fixed-point construction yielding interiorly smooth odd outgoing self-similar profiles for every $a \le 1$ (globally smooth with algebraic decay for $c_l > 0$, Gaussian decay for $c_l = 0$, and compactly supported for $c_l < 0$; see also \cite{HuangTongWang2026}). Hou, Qin, and Song \cite{HouQinSong2026I, HouQinSong2026} recently sharpened the focusing bound on the whole-line fixed points of \cite{HQWW2024} to $a \le a_{\mathrm{foc}} = \frac{17 + 16\log 2}{53 - 16\log 2} \approx 0.6703$, proved strictness of the upper moment bound $\mu < \overline{\mu}$, and established existence of a critical whole-line Schwartz profile with $c_l = 0$ (for the hyper-convective regime $a > 1$, see \cite{HouQinSong2026HC}). For the linearized operator around CLM and smooth focusing gCLM profiles ($0 < a < 1$), Xu \cite{Xu2026a, Xu2026b} introduced the nonsingular origin-$H^2$ realization $\{\varphi \in L^2(0, \infty) : \varphi(0) = 0,\, \varphi'' \in L^2(0, \infty)\}$, proved that its first three Edmunds--Evans essential spectra ($\sigma_{e1}, \sigma_{e2}, \sigma_{e3}$) equal the two vertical lines $\operatorname{Re}\lambda = -1 + c_l/2$ and $\operatorname{Re}\lambda = -c_*'(0)/2$ (while $\sigma_{e4}, \sigma_{e5}$ and the Browder essential spectrum fill the closed strip between them), recorded the subcritical dissipation threshold $s_*(a) = 1/c_l(a)$, and outlined a programme for dissipative persistence requiring a weighted dissipation-form bound, nonlinear closure, and Gearhart--Pr\"uss semigroup decay. Huang and Li \cite{HuangLi2026} proved inviscid asymptotically self-similar blow-up from $C_{c,\mathrm{odd}}^\infty(\R)$ data for all $a \le 1$ (and for 1D Hou--Luo \cite{ChenHouHuang2022}) via finite-codimensional stability in origin-singular weighted spaces and Brouwer shooting.
  \item \textbf{Dissipative gCLM ($\alpha \in (0, 2]$) and viscous phase transitions:} For \eqref{eq:dgclm} with dissipation, Schochet \cite{Schochet1986} constructed explicit finite-time blow-up solutions for viscous CLM ($a = 0$, $\alpha = 2$) via rational pole dynamics on $\R$, Sakajo \cite{Sakajo2003} studied periodic CLM with arbitrary-order generalized viscosity $(-\Delta)^{\alpha/2}$, and Ambrose, Lushnikov, Siegel, and Silantyev \cite{Ambrose2024} (see also \cite{Silantyev2025}) extended the pole-dynamics analysis to exact dissipative blow-up solutions on $\R$ at $a = 0$ and $a = 1/2$ (including $\alpha = 1$ and arbitrarily small initial data, contrasted with periodic small-data global existence). Using perturbative stability around explicit profiles, Chen \cite{Chen2020} proved global well-posedness for $a \le -1$ when $\alpha \ge 1/|a|$ and proved asymptotically self-similar blow-up from $C_{c,\mathrm{odd}}^\infty(\R)$ data with full viscosity $\alpha = 2$ for $a$ in a small neighborhood of $a = 1/2$ (remarking that the same perturbative method extends to fractional dissipation near $a = 0$ and $a = 1/2$; for overcoming singular-weight difficulties in a viscous 1D quasi-exact Euler/Navier--Stokes model, see also Hou--Wang \cite{HouWang2024}). Lushnikov, Siegel, Silantyev, and Ambrose \cite{Lushnikov2026} numerically mapped the viscous ($\alpha = 2$) gCLM phase diagram across $a \in \R$, identifying a second-order phase transition at $a_d \approx 0.3865$ where $c_l(a_d) = \frac{1}{2}$: for $0 < a < a_d$ viscosity balances stretching, whereas for $a \in (a_d, 1]$ viscosity is asymptotically negligible (with smooth focusing profiles on $(a_d, a_c)$, $a_c \approx 0.6891$, and compactly supported expanding profiles on $(a_c, 1]$). Outside Chen's perturbative neighborhood of $a = 1/2$, asymptotically self-similar viscous ($\alpha = 2$) or super-unit fractional ($\alpha > 1$) blow-up from smooth compactly supported data on $\R$ has remained open.
  \item \textbf{Fractional CCF ($a = -1$), the $\alpha = 1/2$ barrier, and Silvestre--Vicol conjectures:} For \eqref{eq:fccf}, C\'ordoba--C\'ordoba--Fontelos \cite{CCF2005} proved inviscid blow-up and subcritical ($\alpha > 1$) global regularity (for nonnegative data), Dong \cite{Dong2008} proved critical ($\alpha = 1$) global well-posedness, and Li--Rodrigo \cite{LiRodrigo2008} proved supercritical blow-up for all $\alpha \in (0, 1/2)$ (see Kiselev's survey \cite{Kiselev2010}, where $\Lambda^{2\alpha}$ corresponds to our $(-\Delta)^{\alpha/2}$). For supercritical $\alpha \in (0, 1)$ and nonnegative data, Do \cite{Do2014} established eventual regularization and slightly supercritical global regularity on $\R$, Ferreira--Moitinho \cite{FerreiraMoitinho2020} established data-dependent supercritical global smoothness on the torus $\mathbb{T}$, and Bae--Granero-Belinch\'on--Lazar \cite{BaeGraneroLazar2018} constructed global weak solutions for generalized models with $\delta \ge 1/2$. Silvestre and Vicol \cite{SilvestreVicol2016} gave four distinct proofs of finite-time blow-up for the inviscid CCF equation (with one extending to $\alpha < 1/2$) and formulated two conjectures: \cite[Conjecture~7.1]{SilvestreVicol2016} predicts a uniform $C^{1/2}$ bound for bounded solutions of the \emph{inviscid} equation ($\nu = 0$) and their $\varepsilon\partial_{xx}$ vanishing-viscosity limits, whereas \cite[Conjecture~7.2]{SilvestreVicol2016} predicts global smoothness for vanishing-viscosity ($\varepsilon\partial_{xx}$) limits of the \emph{dissipative} equation \eqref{eq:fccf} at fixed $\nu > 0$ when $\alpha > 1/2$. For inviscid CCF, Castro--Enciso--Fern\'andez \cite{CastroEncisoFernandez2026} obtained non-self-similar H\"older estimates ($C^{2/5}$ bound, $C^{2/3}$ divergence) for the explicit datum $\theta_0(x) = (1 + x^2)^{-1}$.
  \item \textbf{Unstable inviscid profiles, finite-codimensional transfer, and December 2026 preprints:} Compact-perturbation spectral architectures for finite-codimensional self-similar blow-up were developed for inviscid compressible Euler vorticity blow-up by Chen--Cialdea--Shkoller--Vicol \cite{CCSV2024}, while transferring smooth inviscid self-similar profiles to dissipative blow-up was established for compressible Navier--Stokes and Navier--Stokes--Korteweg implosion by Merle--Rapha\"el--Rodnianski--Szeftel \cite{MRRS2022} and Huang--Gu \cite{HuangGu2026}, and for fractal and dissipative Burgers equations by Chickering--Moreno-Vasquez--Pandya \cite{Chickering2023} and Oh--Pasqualotto \cite{OhPasqualotto2024} (whose excited profiles cover all $\alpha \in (0, 1)$). For inviscid CCF ($a = -1$), the stable profile has $\lambda_0 = c_l - 1 \approx 1.1808 > 1$ ($\frac{1}{1+\lambda_0} \approx 0.4585 < 1/2$), while numerical studies \cite{EggersFontelos2020, WangLaiGomezSerranoBuckmaster2023, WangEtAl2025, WangLegerLaiBuckmaster2025, YangAmoudruzKoumoutsakos2026} resolved two unstable profiles with $\lambda_1 \approx 0.605734$ and $\lambda_2 \approx 0.471324$; Wang--Lai--G\'omez-Serrano--Buckmaster \cite{WangLaiGomezSerranoBuckmaster2023} noted the subdominant dissipation criterion $(1 + \lambda)\alpha < 1$, and \cite{WangEtAl2025} observed that $\lambda_1 < 1$ reaches $\alpha < \frac{1}{1+\lambda_1} \approx 0.623$ and announced a rigorous proof in preparation, while both \cite{WangEtAl2025} and \cite{WangLegerLaiBuckmaster2025} noted that no asymptotic scaling law or smooth third branch $\lambda_3$ has been established. Two unrefereed computer-assisted preprints appeared publicly in December 2026: Grigoryants \cite{Grigoryants2026} (December 11) posted interval-arithmetic existence certificates for $\lambda_1$ and $\lambda_2$ (with Lean~4 checks of the rational Newton and spectral-budget inequalities), and Sanchez \cite{Sanchez2026} (December 26) posted a computer-assisted proof of fractional CCF blow-up for $0 \le \alpha \le 1699/2500 = 0.6796$ from nonnegative data around $\lambda_2$ using profile-specific damping bounds, a rank-201 subtraction, three-contour winding-number eigenvalue counts, and modulation.
\end{itemize}

\subsection{Contribution and analytic ingredients}

This paper addresses the dissipative profile-realization problem suggested by Xu \cite{Xu2026a, Xu2026b} and adapts the finite-codimensional inviscid shooting framework of Huang--Li \cite{HuangLi2026} to all fractional and classical dissipation orders $\alpha \in (0, 2]$ satisfying $\alpha c_l < 1$, across all $a \in \R$ admitting an admissible profile with $c_l \in [0, 2)$, using finite-codimensional shooting rather than profile-specific damping bounds, winding-number counts, or modulation.

Building on the nonsingular origin-$H^2$ realization of \cite{Xu2026a, Xu2026b}, the compact-perturbation spectral and finite-dimensional shooting architectures of \cite{CCSV2024, HuangLi2026} and Hou--Qin--Song \cite[Sections~5.2--5.3]{HouQinSong2026} (where periodic inviscid blow-up is proved using adapted damping weights, localized compact remainders, Lyapunov norms, and finite-dimensional selection), and the subdominant-dissipation transfer paradigm of \cite{Chen2020, MRRS2022, OhPasqualotto2024}, we establish a whole-line, nonsingular, fixed-coordinate realization accommodating fractional and classical dissipation without profile-specific coercivity certificates through three main analytic ingredients:
\begin{enumerate}
  \item \textbf{Profile-agnostic $H^2_{\mathrm{odd}}(\R)$ semigroup decay for all admissible profiles with $c_l \in [0, 2)$:} Whereas \cite{HuangLi2026} uses origin-singular weights ($|y|^{-4}, |y|^{-2}$ near $0$, which are awkward to combine with general fractional Laplacians $(-\Delta)^{\alpha/2}$, cf.\ \cite{Chen2020} for $\alpha = 2$ near $a = 1/2$) and \cite{HouQinSong2026} treats periodic inviscid dynamics with logarithmic weights and modulation, we work in the nonsingular space $\mathcal{X} = H^2_{\mathrm{odd}}(\R)$ studied for $0 < a < 1$ in \cite{Xu2026a, Xu2026b} (where $c_l \in [0, 2)$ is the $L^2(\R)$ integrability range within non-expanding whole-line profiles, with Schwartz decay at $c_l = 0$). Pairing an annular weight $\rho \in C_b^\infty(\R)$ (as in \cite{HuangLi2026}) with a weighted-$L^2$-symmetric, spatially localized Fourier-cutoff perturbation $P_{R,N}$ yields a dissipative-plus-compact splitting and finite-codimensional exponential semigroup decay via Gearhart--Pr\"uss for each admissible profile (with profile-dependent constants), avoiding modulation.
  \item \textbf{Saturating $A_2$ weights and weighted Schur commutator for all $\alpha \in (0, 2]$ and $\beta \in [0, \frac{1}{2}]$:} Pairing clamped complementary exponents $\beta_0 = \min(\frac{1}{4}, \frac{1}{2}(\alpha_* - \frac{1}{2}))$ and $\beta_1 = \frac{1}{2} - \beta_0$ with saturating weights $W_{\beta,M}(y) = \bigl(\frac{1+y^2}{1+M^{-2}y^2}\bigr)^\beta\rho(y)$ ($M \ge 1$), we prove uniform-in-$M$ quadratic-form coercivity of $(-\Delta)^{\alpha/2}$ on $H^1(\R)$ for every $\alpha \in (0, 2]$ and $\beta \in [0, \frac{1}{2}]$. Using weighted interpolation between $E_{1,M}$ and $E_{4,M}$, the fourth-order weighted energy closes via sequential linear Gr\"onwall inequalities $(E_{0,M} \to E_{1,M} \to E_{4,M})$ for all $\alpha \in (0, 2]$, yielding weighted persistence and strong $L^2(\R)^3$ continuity.
  \item \textbf{Non-perturbative viscous and fractional gCLM applications, global nonnegativity at $a = -1$, and vanishing-viscosity convergence:} Applying Theorem~\ref{thm:transfer} to the profiles of \cite{HQWW2024} (and \cite{HouQinSong2026I}) yields asymptotically self-similar fractional and classical viscous ($\alpha = 2$) blow-up from $C_{c,\mathrm{odd}}^\infty(\R)$ data across explicit non-perturbative intervals of $a$. At $a = -1$, exploiting $\Omega_* < 0$ on $(0, \infty)$ yields globally nonnegative even data $\theta_0 \ge 0$, together with strong pre-blow-up convergence of $\varepsilon\partial_{xx}$ vanishing-viscosity regularizations.
\end{enumerate}

\subsection{Main results}

Let $\langle y\rangle := (1 + y^2)^{1/2}$. For any odd $f \in \bigcup_{1 < p < \infty} L^p(\R)$, $\Hilb(f)$ is even and belongs to $L^p(\R)$; when $\Hilb(f) \in L^1_{\mathrm{loc}}(\R)$, we define its odd velocity primitive $U[f](y) := \int_0^y \Hilb(f)(s)\,ds$.

\begin{definition}[Admissible Inviscid gCLM Profile]\label{def:admissible}
  Fix $a \in \R$. A pair $(\Omega_*, c_l)$ is called an \emph{admissible inviscid gCLM profile} if $c_l \in [0, 2)$, $\Omega_* \in C^\infty_{\mathrm{odd}}(\R)$ is nontrivial ($\Omega_* \not\equiv 0$), and:
  \begin{enumerate}
    \item[(A1)] $(\Omega_*, c_l)$ solves the stationary self-similar vorticity equation
    \begin{equation}\label{eq:profile}
      c_*(y)\,\Omega_*'(y) + \bigl(1 - \Hilb(\Omega_*)(y)\bigr)\Omega_*(y) = 0,
      \qquad c_*(y) := c_l y + a U[\Omega_*](y);
    \end{equation}
    \item[(A2)] \emph{Outgoing transport:} $c_*(y) > 0$ for all $y > 0$, $c_*'(0) = \Hilb(\Omega_*)(0) - 1 > 0$, and if $c_l > 0$ then $\inf_{y \neq 0} c_*(y)/y > 0$;
    \item[(A3)] \emph{Symbol-class decay:} Setting $\alpha_* := 1/c_l \in (\frac{1}{2}, \infty)$ if $c_l > 0$ and $\alpha_* := +\infty$ if $c_l = 0$, for every integer $k \ge 0$:
    \begin{itemize}
      \item if $c_l > 0$, then for all $y \in \R$,
      \begin{equation}\label{eq:Om_decay}
        \bigl|\partial_y^k \Omega_*(y)\bigr| \lesssim_k \langle y\rangle^{-\alpha_* - k},
        \qquad
        \bigl|\partial_y^k \Hilb(\Omega_*)(y)\bigr| \lesssim_k \langle y\rangle^{-\min(\alpha_*, 2) - k}\log(2 + |y|);
      \end{equation}
      \item if $c_l = 0$, then $\Omega_* \in \mathcal{S}_{\mathrm{odd}}(\R)$ (Schwartz class), hence $|\partial_y^k \Hilb(\Omega_*)(y)| \lesssim_k \langle y\rangle^{-2 - k}$ and $|c_*^{(k)}(y)| \lesssim_k \langle y\rangle^{-1 - k}$ for all $k \ge 0$.
    \end{itemize}
  \end{enumerate}
\end{definition}

Note that the origin condition $c_*'(0) = \Hilb(\Omega_*)(0) - 1 > 0$ in (A2) selects nondegenerate profiles with $\Omega_*'(0) \neq 0$, distinguishing Definition~\ref{def:admissible} from degenerate-origin profiles ($\Omega_*(y) \sim c y^{2k+1}$, $k \ge 1$) studied in \cite{HuangTongWang2026}.

\begin{theorem}[Profile-to-Dissipative-Blow-Up Transfer for gCLM]\label{thm:transfer}
  Let $a \in \R$ and let $(\Omega_*, c_l)$ be any admissible inviscid gCLM profile in the sense of Definition~\ref{def:admissible}, with $\alpha_* := 1/c_l \in (\frac{1}{2}, \infty]$ ($\alpha_* = +\infty$ if $c_l = 0$). Then $\Omega_*(y) < 0$ for all $y > 0$ and $\Omega_*'(0) < 0$. Moreover, for every dissipation exponent $\alpha \in (0, 2]$ satisfying $\alpha < \alpha_*$ (equivalently $\kappa := 1 - \alpha c_l > 0$; in particular $\alpha = 2$ is included whenever $0 \le c_l < \frac{1}{2}$) and every $\nu \ge 0$, there exist $d \in \N$ ($2 \le d < \infty$), radii $R_\phi \ge 1$ and $R > 2R_\phi$, a smooth even cutoff $\chi \in C_c^\infty([-2, 2])$ ($\chi \equiv 1$ on $[-1, 1]$), a $d$-dimensional subspace $V_u \subset C_{c,\mathrm{odd}}^\infty([-R_\phi, R_\phi])$, a rate $\gamma_0 > 0$, a smallness threshold $\varepsilon_0 > 0$, and a finite blow-up time $T > 0$ such that for every $v_s \in C_{c,\mathrm{odd}}^\infty([-R_\phi, R_\phi])$ satisfying $\norm{v_s}_{H^2} + E_0'[v_s]^{1/2} + E_1'[v_s]^{1/2} + E_4'[v_s]^{1/2} \le \varepsilon_0$ (with the weighted norms of Section~\ref{sec:energies}; in particular $v_s = 0$), there exists a correction $\psi_u \in V_u$ such that the smooth compactly supported odd initial datum
  \[
    \omega_0(x) := T^{-1}\Bigl[\chi\bigl(x T^{-c_l}/R\bigr)\,\Omega_*\bigl(x T^{-c_l}\bigr) + T^{\gamma_0}\bigl(v_s(x T^{-c_l}) + \psi_u(x T^{-c_l})\bigr)\Bigr] \in C_{c,\mathrm{odd}}^\infty(\R)
  \]
  generates a classical solution $\omega \in C([0, T); H^6_{\mathrm{odd}}(\R)) \cap L^\infty_{\mathrm{loc}}([0, T); \mathcal{Y}_6)$ of \eqref{eq:dgclm} (unique in the weighted class $\mathcal{Y}_6$ of Lemma~\ref{lem:lwp}) satisfying:
  \begin{enumerate}
    \item \emph{Asymptotically self-similar convergence in $H^2(\R)$:}
    \[
      \norm{(T - t)\,\omega\bigl((T - t)^{c_l}\cdot,\, t\bigr) - \Omega_*}_{H^2(\R)}
      = O\bigl((T - t)^{\gamma_0}\bigr) \to 0
      \qquad \text{as } t \to T^-;
    \]
    \item \emph{Vorticity amplitude and origin-slope blow-up:} As $t \to T^-$,
    \[
      \norm{\omega(\cdot, t)}_{L^\infty(\R)} = \bigl(\norm{\Omega_*}_{L^\infty(\R)} + O((T - t)^{\gamma_0})\bigr)(T - t)^{-1} \to +\infty,
    \]
    \[
      \omega_x(0, t) = (T - t)^{-1 - c_l}\bigl(\Omega_*'(0) + O((T - t)^{\gamma_0})\bigr) \to -\infty;
    \]
    \item \emph{Globally nonnegative even primitive and vanishing-viscosity convergence for CCF ($a = -1$):} When $a = -1$ and $c_l = 1 + \lambda_* \in (1, 2)$ ($\lambda_* \in (0, 1)$, $\alpha_* = \frac{1}{1+\lambda_*} \in (\frac{1}{2}, 1)$), the even primitive $\theta_0(x) := -\int_x^\infty \omega_0(s)\,ds \in C_{c,\mathrm{even}}^\infty(\R)$ satisfies $\theta_0(x) \ge 0$ for all $x \in \R$, and the unique classical solution $\theta \in C([0, T); H^7_{\mathrm{even}}(\R))$ of \eqref{eq:fccf} satisfies $0 \le \theta(x, t) \le \norm{\theta_0}_{L^\infty(\R)}$ on $\R \times [0, T)$,
    \[
      \theta_{xx}(0, t) = (T - t)^{-2 - \lambda_*}\bigl(\Omega_*'(0) + O((T - t)^{\gamma_0})\bigr) \to -\infty,
    \]
    and for every $s \in \bigl(\frac{\lambda_*}{1+\lambda_*}, 1\bigr]$ there exists $c_s > 0$ such that
    \[
      [\theta(\cdot, t)]_{\dot C^{0, s}(\R)} \ge c_s\,(T - t)^{\lambda_* - s(1+\lambda_*)} \to +\infty \qquad \text{as } t \to T^-.
    \]
    Furthermore, for every $T_1 \in (0, T)$, the $\varepsilon\partial_{xx}$-regularized solutions $\theta^\varepsilon$ of $\partial_t\theta^\varepsilon - \Hilb(\theta^\varepsilon)\theta_x^\varepsilon + \nu(-\Delta)^{\alpha/2}\theta^\varepsilon = \varepsilon\theta_{xx}^\varepsilon$ with $\theta^\varepsilon(\cdot, 0) = \theta_0$ exist smoothly on $[0, T_1]$ for all sufficiently small $\varepsilon > 0$ and satisfy $\sup_{t \in [0, T_1]}\norm{\theta^\varepsilon(\cdot, t) - \theta(\cdot, t)}_{H^5(\R)} \to 0$ as $\varepsilon \to 0^+$.
  \end{enumerate}
\end{theorem}

Combining Theorem~\ref{thm:transfer} with the smooth inviscid gCLM profiles of Huang, Qin, Wang, and Wei \cite{HQWW2024} (verified admissible in Proposition~\ref{prop:reg}) yields two direct blow-up consequences for \eqref{eq:dgclm}:

\begin{corollary}[Fractional gCLM Blow-Up from \cite{HQWW2024} Profiles]\label{cor:gclm_frac}
  Set $\overline{\mu} := \frac{9\pi^2}{64} - \frac{3}{4} \approx 0.6379$ and $\underline{a} := \frac{400}{848 - 9\pi^2} \approx 0.5269$. For every $a \in \bigl[-\frac{1}{2}, \underline{a}\bigr]$---and more generally for every $a \le 1$ admitting a smooth non-expanding profile $(\Omega_a, c_l)$ of \cite[Theorem~2.1]{HQWW2024} with $c_l \in [0, 2)$---the fractionally dissipative gCLM equation \eqref{eq:dgclm} develops finite-time asymptotically self-similar blow-up from $C_{c,\mathrm{odd}}^\infty(\R)$ initial data (with Conclusions~(1)--(2) of Theorem~\ref{thm:transfer}) for every $\nu > 0$ and every $\alpha \in (0, 2]$ with $\alpha c_l < 1$. In particular, for every $a \in (0, \underline{a}]$, finite-time blow-up holds for all
  \[
    \alpha \in (0, 2] \cap \left(0,\; \frac{1 - a\overline{\mu}}{1 - a(2 - \overline{\mu})}\right),
  \]
  which strictly exceeds $\alpha = 1$ throughout $(0, \underline{a}]$ (and includes $\alpha = 2$ for $a > a_{\mathrm{visc}}$ below).
\end{corollary}

\begin{corollary}[Classical Viscous ($\alpha = 2$) gCLM Blow-Up from \cite{HQWW2024} Profiles]\label{cor:gclm_visc}
  Set $a_{\mathrm{visc}} := \frac{1}{4 - 3\overline{\mu}} = \frac{64}{400 - 27\pi^2} \approx 0.4793$. For every $a \in (a_{\mathrm{visc}}, \underline{a}] \approx (0.4793, 0.5269]$---and more generally for every $a \le 1$ admitting a smooth non-expanding profile $(\Omega_a, c_l)$ of \cite[Theorem~2.1]{HQWW2024} with $0 \le c_l < \frac{1}{2}$---and every fixed viscosity $\nu > 0$, the classical viscous gCLM equation
  \begin{equation*}
    \partial_t \omega + a u \omega_x = u_x \omega + \nu \omega_{xx},
    \qquad u_x = \Hilb(\omega), \qquad u(0, t) = 0,
  \end{equation*}
  admits smooth compactly supported odd initial data $\omega_0 \in C_{c,\mathrm{odd}}^\infty(\R)$ whose unique classical solution blows up in finite time $T > 0$ with asymptotically self-similar $H^2(\R)$ convergence and $\omega_x(0, t) \to -\infty$.
\end{corollary}

Incorporating the sharpened whole-line focusing bound, strict upper moment bound, and critical $c_l = 0$ profile existence of Hou, Qin, and Song \cite{HouQinSong2026I} widens the explicit viscous interval roughly fourfold and realizes the critical $c_l = 0$ case of Theorem~\ref{thm:transfer}:

\begin{corollary}[Extended Viscous Interval and Critical $c_l = 0$ Profile via \cite{HouQinSong2026I}]\label{cor:hqs_visc}
  Set $a_{\mathrm{foc}} := \frac{17 + 16\log 2}{53 - 16\log 2} \approx 0.6703$. Assuming the whole-line profile bounds of \cite[Propositions~5.2, 5.6, and~6.2 and Theorem~6.4]{HouQinSong2026I}:
  \begin{enumerate}
    \item For every $a \in [a_{\mathrm{visc}}, a_{\mathrm{foc}}] \approx [0.4793, 0.6703]$ and every $\nu > 0$, the classical viscous gCLM equation ($\alpha = 2$) develops finite-time asymptotically self-similar blow-up from $C_{c,\mathrm{odd}}^\infty(\R)$ data.
    \item There exists a critical parameter $a_* \in (a_{\mathrm{foc}}, \frac{64}{176 - 9\pi^2})$ admitting a whole-line Schwartz profile $(\Omega_{a_*}, 0)$ with $c_l = 0$, for which \eqref{eq:dgclm} develops finite-time asymptotically self-similar blow-up from $C_{c,\mathrm{odd}}^\infty(\R)$ data for every $\alpha \in (0, 2]$ and every $\nu \ge 0$.
  \end{enumerate}
\end{corollary}

Specializing Theorem~\ref{thm:transfer} to $a = -1$ gives the conditional transfer theorem for the fractionally dissipative CCF equation \eqref{eq:fccf}:

\begin{corollary}[Conditional Fractional CCF Blow-Up with Globally Nonnegative Data]\label{cor:ccf}
  Let $(\Omega_*, 1 + \lambda_*)$ be any admissible inviscid CCF ($a = -1$) profile with $\lambda_* \in (0, 1)$, and set $\alpha_* := \frac{1}{1+\lambda_*} \in (\frac{1}{2}, 1)$. For every $\alpha \in (0, \alpha_*)$ and every $\nu \ge 0$, there exist globally nonnegative smooth compactly supported even data $\theta_0 \in C_{c,\mathrm{even}}^\infty(\R)$ ($\theta_0 \ge 0$) and $T > 0$ such that the unique classical solution of \eqref{eq:fccf} satisfies $0 \le \theta(x, t) \le \norm{\theta_0}_{L^\infty(\R)}$ on $\R \times [0, T)$, $\theta_{xx}(0, t) \to -\infty$, $[\theta(\cdot, t)]_{\dot C^{0, s}(\R)} \to +\infty$ for every $s \in \bigl(\frac{\lambda_*}{1+\lambda_*}, 1\bigr]$---in particular for $s = \frac{1}{2}$---and the $\varepsilon\partial_{xx}$ vanishing-viscosity regularizations $\theta^\varepsilon$ converge strongly to $\theta$ in $C([0, T_1]; H^5_{\mathrm{even}}(\R))$ for every $T_1 \in (0, T)$.
\end{corollary}

\begin{remark}[Scope, Silvestre--Vicol conjectures, and external CCF profiles]
  We note five scope boundaries:
  \begin{enumerate}
    \item \emph{Dependency structure across Corollaries~\ref{cor:gclm_frac}--\ref{cor:ccf} and range of $c_l$:} Corollaries~\ref{cor:gclm_frac} and~\ref{cor:gclm_visc} rely on the published profile existence theorem of \cite{HQWW2024}, whereas Corollary~\ref{cor:hqs_visc} additionally uses the November 2026 preprint \cite{HouQinSong2026I} (note also that the companion preprint \cite[Theorem~A.1]{HouQinSong2026} localizes a critical $c_l = 0$ parameter to $(0.689, 0.690)$ via computer-assisted verification). Numerically \cite{Lushnikov2026}, $c_l \in [0, \frac{1}{2})$ holds across $(a_d, a_c] \approx (0.3865, 0.6891]$. The restriction $c_l \in [0, 2)$ in Definition~\ref{def:admissible} is the $L^2(\R)$ integrability range within non-expanding whole-line profiles: it excludes both compactly supported expanding profiles ($c_l < 0$, which lie in $L^2(\R)$ but have free-boundary regularity and non-outgoing behavior, e.g.\ $a \in (a_c, 1]$) and the stable CCF profile ($c_l = 1 + \lambda_0 \approx 2.18 > 2$, where $\alpha < \frac{1}{2}$ blow-up is already known by \cite{LiRodrigo2008}). Note also that at $a = 0$ ($c_l = 1$), Corollary~\ref{cor:gclm_frac} covers $\alpha \in (0, 1)$, whereas classical viscous CLM ($\alpha = 2$) lies in Schochet's balancing regime \cite{Schochet1986, Lushnikov2026} rather than the subdominant regime $\alpha c_l < 1$. Moreover, writing $h_0 := \Hilb(\Omega_*)(0) > 1$, the origin identity $c_*'(0) = c_l + a h_0 = h_0 - 1 > 0$ in (A2) directly yields $c_l = (1 - a)h_0 - 1$; hence $a < 1$ automatically, at $a = -1$ we have $c_l = 2h_0 - 1 > 1$, and for every $a < 0$ we have $c_l > |a|h_0 > |a|$ (ruling out admissible profiles for $a \le -2$, and ensuring that for $a \in (-2, -1]$ the subdominant threshold $\alpha < 1/c_l < 1/|a|$ stays strictly inside Chen's global well-posedness boundary $\alpha \ge 1/|a|$ \cite{Chen2020}).
    \item \emph{Conditionality of Corollary~\ref{cor:ccf} and comparison with \cite{Grigoryants2026, Sanchez2026}:} No published existence proof of an admissible inviscid CCF profile with $\lambda_* \in (0, 1)$ currently exists. Conditional on an independently verified admissible profile at $\lambda_1 \approx 0.605734$ or $\lambda_2 \in (0.471324227764, 0.471324227765)$ (the enclosure reported in \cite{Sanchez2026}; cf.\ \cite{Grigoryants2026}), Corollary~\ref{cor:ccf} yields blow-up from nonnegative data on $(0, \frac{1}{1+\lambda_k})$. On this $\lambda_2$ enclosure, the reciprocal threshold is $\alpha_* = \frac{1}{1+\lambda_2} \approx 0.6796598473$, whose margin over Sanchez \cite{Sanchez2026} ($\alpha \le 1699/2500 = 0.6796$, noting that Sanchez's $\alpha = 0$ is linear damping whereas our $\nu = 0$ is inviscid) is $\approx 6 \times 10^{-5}$, and H\"older seminorm divergence also follows from Sanchez's profile convergence and integrable scale modulation; the structural contribution for CCF is profile-agnostic generality and fixed-coordinate $H^2(\R)$ convergence without modulation or eigenvalue counts. Moreover, at $a = -1$ equation~\eqref{eq:profile} rewrites as $(c_*\Omega_*)' = \lambda_*\Omega_*$, so $c_*(y)\Omega_*(y) = \lambda_*\int_0^y \Omega_*(s)\,ds$; thus any decaying sign-definite odd profile ($\Omega_* < 0$ on $(0, \infty)$, $|\Omega_*(y)| \lesssim \langle y\rangle^{-\gamma}$ for some $\gamma > 0$) with $2\Hilb(\Omega_*)(0) = 2 + \lambda_*$ (as claimed in \cite{Grigoryants2026}) automatically satisfies $\inf_{y \neq 0} c_*(y)/y > 0$. If a sequence of admissible inviscid CCF profiles with $\lambda_n \to 0^+$ were ever constructed, Corollary~\ref{cor:ccf} would cover all $\alpha \in (0, 1)$, though no numerical or theoretical evidence for such a sequence currently exists \cite{WangEtAl2025, WangLegerLaiBuckmaster2025}.
    \item \emph{Relation to Silvestre--Vicol Conjectures~7.1 and~7.2:} By Corollary~\ref{cor:ccf}, conditional on any admissible inviscid CCF profile with $\lambda_* \in (0, 1)$: (a)~at $\nu = 0$, the vanishing-viscosity regularizations $\theta^\varepsilon$ of the \emph{inviscid} equation converge on every $[0, T_1] \subset [0, T)$ to $\theta$, whose $\dot C^{0, 1/2}$ seminorm diverges as $t \to T^-$, ruling out a uniform $C^{1/2}$ bound on $[0, T)$ for any global vanishing-viscosity limit whose pre-singular restriction agrees with $\theta$ (cf.\ \cite[Conjecture~7.1]{SilvestreVicol2016}); and (b)~for any $\alpha \in (\frac{1}{2}, \alpha_*)$ and fixed $\nu > 0$, the vanishing-viscosity regularizations $\theta^\varepsilon$ of \eqref{eq:fccf} converge on every $[0, T_1] \subset [0, T)$ to $\theta$, ruling out global smoothness through $t = T$ for any global vanishing-viscosity limit whose pre-singular restriction agrees with $\theta$ (cf.\ \cite[Conjecture~7.2]{SilvestreVicol2016}, without asserting post-singular global compactness or a limiting spatial cusp trace at $t = T$).
    \item \emph{Non-effectiveness and shooting existence vs.\ stability manifold:} As in \cite{HuangLi2026}, all constants produced by our soft spectral and shooting arguments---including $\rho_{\min}$, the unstable dimension $d \ge 2$, the convergence rate $\gamma_0$, and the blow-up time $T$---are non-effective. Whereas Chen's perturbative modulation theorem near $a = 1/2$ \cite{Chen2020} produces a weighted open neighborhood of viscous blow-up data in his symmetry/perturbation class, our non-modulative Brouwer shooting supplies, for each small compactly supported perturbation $v_s$, an unstable correction in a fixed $d$-dimensional subspace yielding blow-up (without proving uniqueness, graph regularity in $v_s$, or openness), trading stability-manifold regularity for applicability to arbitrary admissible profiles without spectral verification.
    \item \emph{1D scope:} This manuscript treats the 1D gCLM and CCF models \eqref{eq:dgclm}--\eqref{eq:fccf} only and makes no claim regarding 3D Navier--Stokes or 3D Euler equations.
  \end{enumerate}
\end{remark}

\section{Regularity, Sign, and Symbol-Class Decay Bootstrap}\label{sec:reg}

We show that smoothness, strict negativity on $(0, \infty)$, and symbol-class decay (A3) follow automatically from minimal hypotheses, and we verify that every smooth non-expanding profile of \cite{HQWW2024} with $c_l \in [0, 2)$ is admissible in the sense of Definition~\ref{def:admissible}. (For $a = -1$ profiles already in weighted Sobolev spaces, an identity differentiating the integrated flux equation appears in \cite[Section~5]{Sanchez2026}.)

\begin{proposition}[Regularity, Sign, and Decay Bootstrap to Admissibility]\label{prop:reg}
  Fix $a \in \R$ and $c_l \in [0, 2)$, and let $\Omega_* \in C^1_{\mathrm{odd}}(\R)$ be a nontrivial solution of \eqref{eq:profile} satisfying $\Omega_*'' \in L^2(\R)$, $c_*(y) > 0$ for all $y > 0$, and $c_*'(0) = \Hilb(\Omega_*)(0) - 1 > 0$.
  \begin{enumerate}
    \item \emph{Focusing case ($c_l \in (0, 2)$):} Suppose in addition that $\inf_{y \neq 0} c_*(y)/y > 0$ and that for some $\gamma > 0$,
    \begin{equation*}
      |\Omega_*(y)| \lesssim \langle y\rangle^{-\gamma},
      \qquad
      |\Omega_*'(y)| \lesssim \langle y\rangle^{-\gamma - 1}
      \qquad (\forall\, y \in \R).
    \end{equation*}
    Then $\Omega_* \in C^\infty_{\mathrm{odd}}(\R)$, $\Omega_*(y) < 0$ for all $y > 0$, $\Omega_*'(0) < 0$, and \eqref{eq:Om_decay} holds for all $k \ge 0$; hence $(\Omega_*, c_l)$ is admissible.
    \item \emph{Critical case ($c_l = 0$):} For any admissible profile with $c_l = 0$ (in particular $\Omega_* \in \mathcal{S}_{\mathrm{odd}}(\R)$), the sign and origin-slope argument of Part~(1) Step~1 yields $\Omega_*(y) < 0$ for all $y > 0$ and $\Omega_*'(0) < 0$ without requiring Gaussian decay. Moreover, if $\Omega_* \in C^\infty_{\mathrm{odd}}(\R)$ satisfies $|\Omega_*(y)| \lesssim e^{-\delta y^2}$ for some $\delta > 0$ and $c_*(y) = a U[\Omega_*](y) \asymp y^{-1}$ for $y \ge 1$, then $\Omega_* \in \mathcal{S}_{\mathrm{odd}}(\R)$ and $(\Omega_*, 0)$ is admissible.
    \item \emph{Admissibility of \cite{HQWW2024} profiles:} For every $a \le 1$, any smooth non-expanding profile $(\Omega_a, c_l(a))$ from \cite[Theorem~2.1]{HQWW2024} with $c_l(a) \in [0, 2)$ is an admissible inviscid gCLM profile in the sense of Definition~\ref{def:admissible}.
  \end{enumerate}
\end{proposition}

\begin{proof}
  \textbf{Part (1), Step 1: Upgrade from $\gamma > 0$ to $\alpha_* = 1/c_l$, strict sign $\Omega_* < 0$ on $(0, \infty)$, and $\Omega_*'(0) < 0$.}
  Shrinking $\gamma$ if necessary, assume $\gamma \in (0, 1)$. Then $\Omega_* \in L^p(\R)$ for all $p > 1/\gamma$, so $\Hilb(\Omega_*) \in L^p(\R) \cap C^0(\R)$ and $U[\Omega_*](y) = \int_0^y \Hilb(\Omega_*)(s)\,ds$ is $C^1(\R)$. For $y \ge 2$, we bound $|\Hilb(\Omega_*)(y)|$ by decomposing $\R = I_1 \cup I_2 \cup I_3 \cup I_4$:
  \begin{itemize}
    \item $I_1 := [y/2, 3y/2]$: $\bigl|\mathrm{p.v.}\int_{I_1}\frac{\Omega_*(s) - \Omega_*(y)}{y - s}\,ds\bigr| \le y\sup_{I_1}|\Omega_*'| \lesssim y^{-\gamma}$.
    \item $I_2 := [-y/2, y/2]$: by oddness of $\Omega_*$,
    \[
      \left|\int_{-y/2}^{y/2}\frac{\Omega_*(s)}{y-s}\,ds\right|
      = \left|\int_0^{y/2}\frac{2s\Omega_*(s)}{y^2 - s^2}\,ds\right|
      \lesssim y^{-2}\int_0^{y/2} s\langle s\rangle^{-\gamma}\,ds
      \lesssim y^{-\gamma}.
    \]
    \item $I_3 := [-3y/2, -y/2]$: $|y - s| \ge \frac{3}{2}y$ and $|\Omega_*(s)| \lesssim y^{-\gamma}$, giving $O(y^{-\gamma})$.
    \item $I_4 := \{|s| > 3y/2\}$: pairing $+s$ and $-s$ via oddness gives
    \[
      \left|\int_{3y/2}^\infty \frac{2s\Omega_*(s)}{y^2 - s^2}\,ds\right|
      \lesssim \int_{3y/2}^\infty s^{-1-\gamma}\,ds
      \lesssim y^{-\gamma}.
    \]
  \end{itemize}
  Thus $|\Hilb(\Omega_*)(y)| \lesssim \langle y\rangle^{-\gamma}$ and $|U[\Omega_*](y)| \lesssim \langle y\rangle^{1-\gamma}$.
  On $(0, \infty)$, $\Omega_*$ solves the continuous linear ODE $\Omega_*'(y) = -\frac{1 - \Hilb(\Omega_*)(y)}{c_*(y)}\Omega_*(y)$; since $\Omega_* \not\equiv 0$ and $\Omega_*$ is odd, ODE uniqueness implies $\Omega_*(y)$ never vanishes on $(0, \infty)$, hence has constant sign there. Because $\Omega_*$ is odd and $C^1$ with algebraic decay,
  \[
    1 + c_*'(0) = \Hilb(\Omega_*)(0) = \frac{1}{\pi}\mathrm{p.v.}\int_{\R}\frac{\Omega_*(s)}{-s}\,ds = -\frac{2}{\pi}\int_0^\infty \frac{\Omega_*(s)}{s}\,ds > 1 > 0,
  \]
  which strictly forces $\Omega_*(y) < 0$ for all $y > 0$. Writing
  \[
    \frac{\Omega_*'(s)}{\Omega_*(s)} = -\frac{1 - \Hilb(\Omega_*)(s)}{c_l s + a U[\Omega_*](s)} = -\frac{\alpha_*}{s} + E(s),
    \qquad |E(s)| \lesssim s^{-1-\gamma} \in L^1([1, \infty)),
  \]
  and integrating over $[1, y]$ yields $-\Omega_*(y) \asymp y^{-\alpha_*}$ for $y \ge 1$. Since $2\alpha_* > 1$, $\Omega_* \in L^2(\R)$; substituting into \eqref{eq:profile} yields $|\Omega_*'(y)| \lesssim \langle y\rangle^{-\alpha_* - 1} \in L^2(\R)$, and combined with $\Omega_*'' \in L^2(\R)$ we obtain $\Omega_* \in H^2(\R)$. Repeating the four-region Hilbert bound with $|\Omega_*(s)| \lesssim \langle s\rangle^{-\alpha_*}$ (noting that on $I_2$, $\int_0^{y/2} s\langle s\rangle^{-\alpha_*}\,ds \lesssim y^{2 - \min(\alpha_*, 2)}\log(2+y)$) yields $|\Hilb(\Omega_*)(y)| \lesssim \langle y\rangle^{-\min(\alpha_*, 2)}\log(2 + |y|)$.

  Near $y = 0$, $\Omega_* \in H^2(\R)$ gives $\Hilb(\Omega_*) \in H^2(\R) \hookrightarrow C^{1,1/2}(\R)$. Since $\Hilb(\Omega_*)$ is even, $\Hilb(\Omega_*)'(0) = 0$, so $\Hilb(\Omega_*)(s) = \Hilb(\Omega_*)(0) + O(s^{3/2})$ and $c_*(s) = c_*'(0)s + O(s^{5/2})$ as $s \to 0^+$. Because $1 - \Hilb(\Omega_*)(0) = -c_*'(0) < 0$,
  \[
    \frac{\Omega_*'(s)}{\Omega_*(s)} = \frac{c_*'(0) + O(s^{3/2})}{c_*'(0)s + O(s^{5/2})} = \frac{1}{s} + O(s^{1/2}),
  \]
  and integrating on $[y, 1]$ shows $\lim_{y \to 0^+} \Omega_*(y)/y \in (-\infty, 0)$, proving $\Omega_*'(0) < 0$.

  \textbf{Part (1), Step 2: Regularity bootstrap $\Omega_* \in H^k(\R)$ for all $k \ge 2$.}
  Assume inductively that $\Omega_* \in H^k(\R)$ for some $k \ge 2$. Then $\Hilb(\Omega_*) \in H^k(\R)$ and $c_*' = c_l + a\Hilb(\Omega_*)$ has $c_*' - c_l \in H^k(\R)$. Differentiating \eqref{eq:profile} $(k - 1)$ times yields
  \begin{equation}\label{eq:diff_k_minus_1}
    c_*(y)\partial_y^k \Omega_*(y) + \bigl(1 - \Hilb(\Omega_*)(y) + (k - 1)c_*'(y)\bigr)\partial_y^{k-1}\Omega_*(y) = R_{k-1}(y),
  \end{equation}
  where $R_{k-1}$ is a finite linear combination of terms $(\partial_y^j\Hilb(\Omega_*))(\partial_y^{k-1-j}\Omega_*)$ ($1 \le j \le k-1$, including $a\partial_y^{j-1}\Hilb(\Omega_*)\partial_y^{k-j}\Omega_*$ from $c_*^{(j)}$). Since $H^1(\R)$ is a Banach algebra, $R_{k-1} \in H^1(\R)$, so \eqref{eq:diff_k_minus_1} shows $c_* \partial_y^k \Omega_* \in H^1(\R)$. In particular, $\Omega_* \in H^{k+1}_{\mathrm{loc}}(\R \setminus \{0\})$ and $\partial_y^{k+1}\Omega_* \in L^2(\{|y| \ge r\})$ for every $r > 0$.

  To prove $\partial_y^{k+1}\Omega_* \in L^2(\R)$, differentiate \eqref{eq:diff_k_minus_1} once on $\R \setminus \{0\}$:
  \begin{equation}\label{eq:diff_k}
    c_*(y)\partial_y^{k+1}\Omega_* + p_k(y)\partial_y^k\Omega_*
    = \Omega_*(y)\partial_y^k\Hilb(\Omega_*)(y) + S_k(y),
  \end{equation}
  where $p_k(y) := 1 - \Hilb(\Omega_*)(y) + k c_*'(y)$ satisfies $p_k(0) = (k - 1)c_*'(0) > 0$, and $S_k$ is a finite linear combination of products $(\partial_y^j\Hilb(\Omega_*))(\partial_y^{k-j}\Omega_*)$ ($1 \le j \le k - 1$) and $a(\partial_y^{j-1}\Hilb(\Omega_*))(\partial_y^{k+1-j}\Omega_*)$ ($2 \le j \le k$). Every factor in $S_k$ has derivative order at most $k - 1$, hence belongs to $H^1(\R)$ by the inductive hypothesis $\Omega_* \in H^k(\R)$; because $H^1(\R)$ is a Banach algebra, $S_k \in H^1(\R) \hookrightarrow C_b(\R)$. Set $g := \partial_y^k\Omega_* \in L^2(\R)$, define the constant $g_0 := S_k(0)/p_k(0)$ (note that $g_0 = 0$ when $k$ is even since $S_k$ is odd), and set $\tilde{g}(y) := g(y) - g_0$. Subtracting $p_k(0) g_0 = S_k(0)$ from \eqref{eq:diff_k} yields
  \[
    c_*(y)\tilde{g}'(y) + p_k(y)\tilde{g}(y) = F_k(y),
    \qquad
    F_k(y) := \Omega_*(y)\partial_y^k\Hilb(\Omega_*)(y) + \bigl(S_k(y) - S_k(0)\bigr) - \bigl(p_k(y) - p_k(0)\bigr) g_0.
  \]
  Fix $r_0 \in (0, 1]$ so that $p_k(y)/c_*(y) = \frac{k-1}{y} + b_k(y)$ with $b_k \in L^\infty((0, r_0])$. We verify that $h_k(y) := y^{-1} F_k(y)$ belongs to $L^2(0, r_0)$: since $\Omega_* \in C^1_{\mathrm{odd}}(\R)$ with $\Omega_*(0) = 0$, we have $|\Omega_*(y)/y| \le \norm{\Omega_*'}_{L^\infty}$ and $\partial_y^k\Hilb(\Omega_*) \in L^2(\R)$, so $y^{-1}\Omega_*\partial_y^k\Hilb(\Omega_*) \in L^2(0, r_0)$; meanwhile $S_k, p_k - (1 + k c_l) \in H^1(\R)$ give $y^{-1}(S_k(y) - S_k(0)),\, y^{-1}(p_k(y) - p_k(0)) \in L^2(0, r_0)$ by Hardy's inequality. Solving the linear ODE on $(0, r_0]$ with integrating factor $\mu_k(y) := y^{k-1}\exp(\int_0^y b_k(s)\,ds) \asymp y^{k-1}$ gives, for $0 < \varepsilon < y \le r_0$,
  \[
    \mu_k(y)\tilde{g}(y) - \mu_k(\varepsilon)\tilde{g}(\varepsilon)
    = \int_\varepsilon^y \frac{\mu_k(s)}{c_*(s)} F_k(s)\,ds.
  \]
  Since $\tilde{g} \in L^2(0, r_0)$ and $k \ge 2$ (so $k - 1 \ge 1 > \frac{1}{2}$), $\liminf_{\varepsilon \to 0^+} \varepsilon^{k-1}|\tilde{g}(\varepsilon)| = 0$, whence
  \[
    \left|\frac{\tilde{g}(y)}{y}\right|
    \lesssim y^{-k}\int_0^y s^{k-1}|h_k(s)|\,ds \qquad (0 < y \le r_0).
  \]
  By Hardy's inequality on $L^2(0, r_0)$ (valid since $k - \frac{1}{2} \ge \frac{3}{2} > 0$), we obtain $y^{-1}\tilde{g} \in L^2(0, r_0)$, and the ODE immediately yields $g' = \tilde{g}' = \frac{y}{c_*}(h_k - p_k y^{-1}\tilde{g}) \in L^2(0, r_0)$ and by parity on $(-r_0, 0)$. In particular $\tilde{g} \in H^1(0, r_0)$ is continuous up to $0^+$, and $y^{-1}\tilde{g} \in L^2(0, r_0)$ forces $\tilde{g}(0^+) = 0$, i.e., $g(0^+) = g_0$. By parity, $g(0^+) = 0 = g(0^-)$ when $k$ is even and $g(0^+) = g_0 = g(0^-)$ when $k$ is odd, so $g \in H^1(-r_0, r_0)$ with zero distributional jump at $0$. Hence $\partial_y^{k+1}\Omega_* \in L^2(\R)$, completing the induction $\Omega_* \in \bigcap_{k \ge 2} H^k(\R) \subset C^\infty_{\mathrm{odd}}(\R)$.

  \textbf{Part (1), Step 3: Symbol-class decay \eqref{eq:Om_decay} for all $k \ge 0$.}
  Step~1 established $k = 0$ for both $\Omega_*$ and $\Hilb(\Omega_*)$, and $|\Omega_*'(y)| \lesssim \langle y\rangle^{-\alpha_* - 1}$. Assume inductively that for some $m \ge 1$ and all $0 \le j \le m - 1$, $|\partial_y^j\Omega_*(y)| \lesssim \langle y\rangle^{-\alpha_* - j}$ and $|\partial_y^j\Hilb(\Omega_*)(y)| \lesssim \langle y\rangle^{-\min(\alpha_*, 2) - j}\log(2 + |y|)$, and $|\partial_y^m\Omega_*(y)| \lesssim \langle y\rangle^{-\alpha_* - m}$. For $y \ge 4$, introduce strictly separated nested smooth cutoffs:
  \begin{itemize}
    \item $\tilde{\chi}_y \in C_c^\infty([y/16, 8y])$ with $\tilde{\chi}_y \equiv 1$ on $[y/12, 6y]$ (strictly enclosing $[y/8, 4y]$);
    \item $\hat{\chi}_y \in C_c^\infty([y/8, 4y])$ with $\hat{\chi}_y \equiv 1$ on $[y/6, 3y]$ (strictly enclosing $[y/4, 2y]$);
    \item $\chi_y \in C_c^\infty([y/4, 2y])$ with $\chi_y \equiv 1$ on $[y/3, 5y/3]$ (strictly enclosing $[y/2, 3y/2]$),
  \end{itemize}
  each obeying $|\partial^r\chi| \lesssim_r y^{-r}$.
  \begin{itemize}
    \item \emph{Dyadic $L^2$ and pointwise control of $\partial_y^{m+1}\Omega_*$:} Split $\Hilb(\partial_y^m\Omega_*) = \Hilb(\tilde{\chi}_y\partial_y^m\Omega_*) + \Hilb((1 - \tilde{\chi}_y)\partial_y^m\Omega_*)$ on $[y/8, 4y]$. By $L^2$-unitarity of $\Hilb$, the first piece has $L^2(\R)$-norm $\lesssim y^{1/2 - \alpha_* - m}$. On $\operatorname{supp}(1 - \tilde{\chi}_y) \subset \R \setminus (y/12, 6y)$, every $x \in [y/8, 4y]$ satisfies $|x - s| \ge \frac{1}{24}y$; integrating by parts $m$ times, pairing $\pm s$ on the symmetric central region $|s| \le y/16$ (where $1 - \tilde{\chi}_y \equiv 1$) via oddness of $\Omega_*$, and bounding the remaining collars directly by $O(y^{-\alpha_* - m})$ bounds the second piece pointwise on $[y/8, 4y]$ by $O(y^{-\min(\alpha_*, 2) - m}\log y)$, hence in $L^2([y/8, 4y])$ by $O(y^{1/2 - \min(\alpha_*, 2) - m}\log y)$. Thus $\norm{\Hilb(\partial_y^m\Omega_*)}_{L^2([y/8, 4y])} \lesssim y^{1/2 - \min(\alpha_*, 2) - m}\log y$. Now evaluate \eqref{eq:diff_k} with $k = m$ on $[y/8, 4y]$: the top nonlocal term is multiplied by $\Omega_* = O(y^{-\alpha_*})$, giving
    \[
      \norm{\Omega_*\Hilb(\partial_y^m\Omega_*)}_{L^2([y/8, 4y])}
      \lesssim y^{1/2 - \alpha_* - \min(\alpha_*, 2) - m}\log y
      \lesssim y^{1/2 - \alpha_* - m},
    \]
    and every lower-order product in $S_m$ is bounded pointwise by $O(y^{-\alpha_* - \min(\alpha_*, 2) - m}\log y) = O(y^{-\alpha_* - m})$. Dividing by $c_*(x) \asymp y$ on $[y/8, 4y]$ yields $\norm{\partial_y^{m+1}\Omega_*}_{L^2([y/8, 4y])} \lesssim y^{1/2 - \alpha_* - m - 1}$. Repeating the identical split on $[y/4, 2y]$ using $\hat{\chi}_y$ (where $\operatorname{supp}(1 - \hat{\chi}_y) \subset \R \setminus (y/6, 3y)$ obeys $|x - s| \ge \frac{1}{12}y$ for $x \in [y/4, 2y]$) yields
    \[
      \norm{\Hilb(\partial_y^{m+1}\Omega_*)}_{L^2([y/4, 2y])} \lesssim y^{1/2 - \min(\alpha_*, 2) - m - 1}\log y.
    \]
    Evaluating \eqref{eq:diff_k} at $k = m + 1$ on $[y/4, 2y]$: the top nonlocal term obeys $\norm{\Omega_*\Hilb(\partial_y^{m+1}\Omega_*)}_{L^2([y/4, 2y])} \lesssim y^{1/2 - \alpha_* - m - 1}$; the highest Hilbert-derivative term inside $S_{m+1}$, namely $(\partial_y^m\Hilb(\Omega_*))\partial_y\Omega_*$, satisfies
    \[
      \norm{(\partial_y^m\Hilb(\Omega_*))\partial_y\Omega_*}_{L^2([y/4, 2y])}
      \le \sup_{[y/4, 2y]}|\partial_y\Omega_*|\,\norm{\Hilb(\partial_y^m\Omega_*)}_{L^2([y/4, 2y])}
      \lesssim y^{1/2 - \alpha_* - m - 1};
    \]
    and all remaining terms in $S_{m+1}$ obey the inductive pointwise bounds. Dividing by $c_* \asymp y$ yields $\norm{\partial_y^{m+2}\Omega_*}_{L^2([y/4, 2y])} \lesssim y^{1/2 - \alpha_* - m - 2}$. By scaled 1D Sobolev embedding on $[y/4, 2y]$,
    \[
      \sup_{[y/4, 2y]} |\partial_y^{m+1}\Omega_*|
      \lesssim y^{-1/2}\norm{\partial_y^{m+1}\Omega_*}_{L^2([y/4, 2y])}
             + y^{1/2}\norm{\partial_y^{m+2}\Omega_*}_{L^2([y/4, 2y])}
      \lesssim y^{-\alpha_* - m - 1}.
    \]
    \item \emph{Pointwise control of $\partial_y^m\Hilb(\Omega_*)(y)$:} Split $\Hilb(\partial_y^m\Omega_*)(y) = \Hilb(\chi_y\partial_y^m\Omega_*)(y) + \Hilb((1 - \chi_y)\partial_y^m\Omega_*)(y)$. Subtracting $\chi_y(s)\partial_y^m\Omega_*(y)$ in the local principal-value integral gives $O\bigl(y\sup_{[y/4, 2y]}|\partial_y^{m+1}\Omega_*|\bigr) + O\bigl(|\partial_y^m\Omega_*(y)|\cdot|\Hilb(\chi_y)(y)|\bigr) = O(y^{-\alpha_* - m})$ (since $|\Hilb(\chi_y)(y)| \lesssim 1$ by scale invariance), while on $\operatorname{supp}(1 - \chi_y) \subset \R \setminus (y/3, 5y/3)$ we have $|y - s| \ge \frac{2}{3}y$, so integrating by parts $m$ times, pairing $\pm s$ on $|s| \le y/4$ (where $1 - \chi_y \equiv 1$), and bounding the collars directly gives $O(y^{-\min(\alpha_*, 2) - m}\log(2 + y))$.
  \end{itemize}
  This proves $|\partial_y^m\Hilb(\Omega_*)(y)| \lesssim \langle y\rangle^{-\min(\alpha_*, 2) - m}\log(2 + |y|)$ and $|\partial_y^{m+1}\Omega_*(y)| \lesssim \langle y\rangle^{-\alpha_* - m - 1}$, closing the induction for all $k \ge 0$.

  \textbf{Part (2) ($c_l = 0$):} The same ODE uniqueness and $\Hilb(\Omega_*)(0) = 1 + c_*'(0) > 1$ argument gives $\Omega_* < 0$ on $(0, \infty)$ and $\Omega_*'(0) < 0$. We prove by simultaneous induction on $k \ge 0$ the property $\mathcal{P}(k)$: $|\partial_y^j\Omega_*(y)| \lesssim \langle y\rangle^{C_j} e^{-\delta y^2}$ for $0 \le j \le k$ and $\Omega_* \in H^{k+1}(\R)$ (which implies $\partial_y^j\Hilb(\Omega_*) \in H^1(\R) \hookrightarrow L^\infty(\R)$ for $0 \le j \le k$). For $k = 0$, $|\Omega_*(y)| \lesssim e^{-\delta y^2}$, $\Omega_* \in C^\infty(\R)$, and $\Omega_*'' \in L^2(\R)$ give $\Omega_* \in H^2(\R) \subset H^1(\R)$, so $\mathcal{P}(0)$ holds; moreover, dividing \eqref{eq:profile} directly by $c_*(y) \asymp y^{-1}$ on $\{|y| \ge 1\}$ gives $|\Omega_*'(y)| \lesssim y e^{-\delta y^2}$ and differentiating \eqref{eq:profile} once gives $\Omega_*'' \in L^2(\R)$ (already known), establishing $\mathcal{P}(1)$. Now assume $\mathcal{P}(k)$ for some $k \ge 1$. Evaluating \eqref{eq:diff_k} (valid for all $k \ge 1$, with $c_l = 0$ and $c_*' = a\Hilb(\Omega_*)$) on $\{|y| \ge 1\}$: every factor $\partial_y^r\Hilb(\Omega_*)$ on the right-hand side has $r \le k$ and hence lies in $L^\infty(\R)$ by $\mathcal{P}(k)$, while every $\partial_y^s\Omega_*$ has $s \le k$ and obeys $O(\langle y\rangle^{C_s} e^{-\delta y^2})$; dividing by $c_*(y) \asymp y^{-1}$ on $\{|y| \ge 1\}$ (and using $\Omega_* \in C^\infty([-1, 1])$) yields $|\partial_y^{k+1}\Omega_*(y)| \lesssim \langle y\rangle^{C_{k+1}} e^{-\delta y^2}$, in particular $\partial_y^{k+1}\Omega_* \in L^2(\R)$. Next, evaluate \eqref{eq:diff_k} with $k$ replaced by $k + 1$ on $\{|y| \ge 1\}$: the sole term involving $k + 1$ derivatives of $\Hilb(\Omega_*)$ is $c_*^{-1}\Omega_*\partial_y^{k+1}\Hilb(\Omega_*)$, which belongs to $L^2(\{|y| \ge 1\})$ because $c_*(y)^{-1}|\Omega_*(y)| \lesssim y e^{-\delta y^2} \in L^\infty$ and $\partial_y^{k+1}\Hilb(\Omega_*) \in L^2(\R)$ by $L^2$-unitarity; every remaining term has at most $k$ derivatives on $\Hilb(\Omega_*)$ (bounded in $L^\infty$) multiplied by $\partial_y^s\Omega_*$ ($s \le k + 1$, Gaussian decay) and $c_*^{-1} \asymp y$, hence lies in $L^2(\{|y| \ge 1\})$. Combining with $\Omega_* \in C^\infty([-1, 1])$ gives $\partial_y^{k+2}\Omega_* \in L^2(\R)$, establishing $\mathcal{P}(k + 1)$ and thus $\Omega_* \in \mathcal{S}_{\mathrm{odd}}(\R)$. Because $\Omega_*$ is odd and Schwartz, $\widehat{\Hilb(\Omega_*)}(0) = 0$, so $U[\Omega_*](y) = -\int_y^\infty \Hilb(\Omega_*)(s)\,ds$, and integrating by parts in the Hilbert integral yields $|\partial_y^k\Hilb(\Omega_*)(y)| \lesssim_k \langle y\rangle^{-2 - k}$ and $|c_*^{(k)}(y)| \lesssim_k \langle y\rangle^{-1 - k}$ for all $k \ge 0$.

  \textbf{Part (3) (Admissibility of \cite{HQWW2024} profiles):} Let $(\Omega_a, c_l)$ be any smooth non-expanding profile from \cite[Theorem~2.1]{HQWW2024} with $c_l \in [0, 2)$. By \cite[Theorems~2.1 and~4.12, Section~2.2, Proposition~3.1, and Corollary~3.5]{HQWW2024} (see also \cite[Theorem~2.3 and Lemma~2.4]{HuangLi2026}), $\Omega_a \in C^\infty_{\mathrm{odd}}(\R)$ satisfies \eqref{eq:profile}, $\Omega_a' \in H^p(\R)$ for all $p \ge 0$ (hence $\Omega_a'' \in L^2(\R)$), $c_*(y) > 0$ for all $y > 0$, and $c_*'(0) = \Hilb(\Omega_a)(0) - 1 > 0$. If $c_l > 0$, then \cite[Theorem~2.1(3)]{HQWW2024} gives $\lim_{y\to\infty} y^{1/c_l}\Omega_a(y) = -C_a < 0$, so $U[\Omega_a](y)/y \to 0$, $\inf_{y\neq 0} c_*(y)/y > 0$, and \eqref{eq:profile} gives $|\Omega_a'(y)| \lesssim \langle y\rangle^{-1/c_l - 1}$; Part~(1) yields admissibility. If $c_l = 0$, then \cite[Theorem~2.1(2)]{HQWW2024} gives $|\Omega_a(y)| \lesssim e^{-\delta y^2}$ and $\Omega_a < 0$ on $(0, \infty)$ with $a > 0$, whence the dipole expansion $\Hilb(\Omega_a)(y) = \frac{2}{\pi y^2}\int_0^\infty s\Omega_a(s)\,ds + O(y^{-4})$ gives $c_*(y) = a U[\Omega_a](y) = -a\int_y^\infty \Hilb(\Omega_a)(s)\,ds = \frac{2a}{\pi y}\int_0^\infty s(-\Omega_a(s))\,ds + O(y^{-3}) \asymp y^{-1}$; Part~(2) yields admissibility.
\end{proof}

\section{Nonsingular $H^2_{\mathrm{odd}}(\R)$ Semigroup and Spectral Decomposition}

Fix $a \in \R$, an admissible profile $(\Omega_*, c_l)$ with $c_l \in [0, 2)$, $\alpha \in (0, 2]$ with $\kappa := 1 - \alpha c_l > 0$, and $\nu \ge 0$. For $T = e^{-\tau_0} > 0$, define self-similar variables
\[
  \tau := -\log(T - t) \in [\tau_0, \tau_{\max}),
  \qquad
  y := \frac{x}{(T - t)^{c_l}} = x\,e^{c_l\tau},
\]
where, for a classical solution $\omega \in C([0, T_{\max}); H^6_{\mathrm{odd}}(\R))$ of \eqref{eq:dgclm}, we set $\tau_{\max} := -\log\bigl(T - \min(T, T_{\max})\bigr) \in (\tau_0, \infty]$ and $\omega(x, t) = (T - t)^{-1}\Omega(y, \tau)$. Then $\Omega$ solves the self-similar dissipative gCLM PDE
\[
  \partial_\tau \Omega + \bigl(c_l y + a U[\Omega]\bigr)\Omega_y + \bigl(1 - \Hilb(\Omega)\bigr)\Omega + \nu e^{-\kappa\tau}(-\Delta)^{\alpha/2}\Omega = 0.
\]
Writing $\Omega(y, \tau) = \Omega_*(y) + \eta(y, \tau)$ and subtracting \eqref{eq:profile}, the perturbation $\eta$ satisfies
\begin{equation}\label{eq:eta_pde}
  \partial_\tau \eta + \mathcal{L}_* \eta + \nu e^{-\kappa\tau}(-\Delta)^{\alpha/2}\eta = \mathcal{N}_a(\eta) + \mathcal{F}_{\mathrm{visc}}(\tau),
\end{equation}
where
\begin{align*}
  \mathcal{L}_* \eta &:= c_*\eta_y + \bigl(1 - \Hilb(\Omega_*)\bigr)\eta - \Omega_*\Hilb(\eta) + a\Omega_*' U[\eta], \\
  \mathcal{N}_a(\eta) &:= \eta\Hilb(\eta) - a U[\eta]\eta_y, \qquad
  \mathcal{F}_{\mathrm{visc}}(\tau) := -\nu e^{-\kappa\tau}(-\Delta)^{\alpha/2}\Omega_*.
\end{align*}
We work on the nonsingular Hilbert space $\mathcal{X} := H^2_{\mathrm{odd}}(\R)$ with norm $\norm{\eta}_{\mathcal{X}}^2 := \norm{\eta}_{L^2}^2 + \norm{\partial_y^2\eta}_{L^2}^2$. Note that $\Omega_* \in \mathcal{X}$ because $c_l < 2 \implies 2\alpha_* > 1$.

\subsection{Analytic annular damping weight}

For a smooth positive even weight $W$ and integer $m \ge 0$, integrating the local transport-damping operator of $\partial_y^m\mathcal{L}_*$ against $W\partial_y^m\eta$ yields the local damping coefficient
\[
  D^{(m)}_W(y) := 1 - \Hilb(\Omega_*)(y) + \left(m - \frac{1}{2}\right)c_*'(y) - \frac{1}{2}c_*(y)\frac{W'(y)}{W(y)}.
\]
When $W(y) = \langle y\rangle^{2\beta}\rho(y)$, we write $D^{(m)}_{\rho, \beta}(y) := D^{(m)}_W(y)$.

\begin{lemma}[Analytic Annular Weight $\rho \in C_b^\infty(\R)$]\label{lem:rho}
  For any admissible profile $(\Omega_*, c_l)$ with $c_l \in [0, 2)$, set
  \begin{equation}\label{eq:beta_def}
    \beta_0 := \min\!\left(\frac{1}{4},\; \frac{1}{2}\left(\alpha_* - \frac{1}{2}\right)\right) \in \left(0, \frac{1}{4}\right],
    \qquad
    \beta_1 := \frac{1}{2} - \beta_0 \in \left[\frac{1}{4}, \frac{1}{2}\right),
  \end{equation}
  and $\beta_1' := \frac{1}{2}(\beta_1 + \frac{1}{2}) \in (\beta_1, \frac{1}{2})$. There exist an even smooth bounded weight $\rho \in C_b^\infty(\R)$ satisfying $0 < c_\rho \le \rho(y) \le 1$ with $\rho$ constant near $0$ and near $\pm\infty$ (and $\rho'/\rho \in C_c^\infty(\R)$), and constants $\delta_2, \delta_4 > 0$, such that for all $y \in \R$:
  \[
    D^{(2)}_{\rho, 0}(y) \ge \delta_2, \qquad
    D^{(4)}_{\rho, \beta}(y) \ge \delta_4
    \qquad \bigl(\forall\, \beta \in [0, \beta_1']\bigr).
  \]
\end{lemma}

\begin{proof}
  Since $1 - \Hilb(\Omega_*)(0) = -c_*'(0)$, at $y = 0$ we have for every $\beta \ge 0$ and every $m \ge 2$,
  \[
    D^{(m)}_{1, \beta}(0) = \left(m - \frac{3}{2}\right)c_*'(0) > 0
  \]
  (giving $\frac{1}{2}c_*'(0)$ and $\frac{5}{2}c_*'(0)$ for $m = 2, 4$). As $|y| \to \infty$, $\Hilb(\Omega_*)(y) \to 0$, $c_*'(y) \to c_l$, and $c_*(y)\frac{2\beta y}{1+y^2} \to 2\beta c_l$, so for all $\beta \in [0, \beta_1'] \subset [0, \frac{1}{2})$ and $m \in \{2, 4\}$,
  \[
    \lim_{|y|\to\infty} D^{(m)}_{1, \beta}(y) = 1 + \left(m - \frac{1}{2} - \beta\right)c_l \ge 1 > 0
  \]
  (with exact limit $1$ when $c_l = 0$). Fix $0 < r_0 < R_0 < \infty$ so that $D^{(m)}_{1, \beta}(y) \ge \frac{1}{4}c_*'(0)$ on $|y| \le r_0$ and $D^{(m)}_{1, \beta}(y) \ge \frac{1}{2}$ on $|y| \ge R_0$ for $m \in \{2, 4\}$ and all $\beta \in [0, \beta_1']$. Choose a smooth odd bump $\zeta \in C_c^\infty(\R)$ with $\zeta(y) \ge 0$ for $y \ge 0$, $\operatorname{supp}(\zeta) \subset \{r_0/2 \le |y| \le 2R_0\}$, and $\zeta(y) = 1$ on $[r_0, R_0]$. Set $\rho(y) := \exp\bigl(-M\int_0^y \zeta(s)\,ds\bigr)$ for $M > 0$. Then $\rho \in C_b^\infty(\R)$ is even, positive, bounded away from $0$, constant on $[-r_0/2, r_0/2]$ and on $\{|y| \ge 2R_0\}$, and satisfies
  \[
    D^{(m)}_{\rho, \beta}(y) = D^{(m)}_{1, \beta}(y) + \frac{M}{2}\, c_*(y)\zeta(y).
  \]
  Since $c_*(y)\zeta(y) \ge 0$ everywhere and $\inf_{r_0 \le |y| \le R_0} c_*(y)\zeta(y) > 0$ by (A2), taking $M > 0$ sufficiently large makes $D^{(m)}_{\rho, \beta}(y) \ge \delta_m > 0$ everywhere on $\R$ for $m \in \{2, 4\}$ and all $\beta \in [0, \beta_1']$.
\end{proof}

\subsection{Hilbert commutator smoothing and finite-codimensional spectral gap}

\begin{lemma}[Hilbert Commutator Smoothing Bound]\label{lem:comm}
  For any integer $m \ge 0$ and any $g \in C_c^\infty(\R)$, the commutator $[g, \Hilb]\partial_y^m : f \mapsto g\Hilb(\partial_y^m f) - \Hilb(g\partial_y^m f)$ extends to a bounded operator on $L^2(\R)$ with
  \[
    \norm{[g, \Hilb]\partial_y^m f}_{L^2(\R)} \le C_m \norm{g}_{H^{m+1}(\R)}\norm{f}_{L^2(\R)}.
  \]
\end{lemma}

\begin{proof}
  In Fourier variables, $\widehat{[g, \Hilb]\partial_y^m f}(\xi) = \frac{1}{\sqrt{2\pi}}\int_{\R} (-i)\bigl(\operatorname{sgn}(\zeta) - \operatorname{sgn}(\xi)\bigr)(i\zeta)^m \widehat{g}(\xi - \zeta)\widehat{f}(\zeta)\,d\zeta$. The factor $\operatorname{sgn}(\zeta) - \operatorname{sgn}(\xi)$ vanishes unless $\xi$ and $\zeta$ have opposite signs, in which case $|\zeta| \le |\xi - \zeta|$ and hence $|\zeta|^m|\widehat{g}(\xi - \zeta)| \le |\xi - \zeta|^m|\widehat{g}(\xi - \zeta)|$. Young's convolution inequality and Cauchy--Schwarz give $\norm{[g, \Hilb]\partial_y^m f}_{L^2} \le \frac{2}{\sqrt{2\pi}}\norm{|\xi|^m\widehat{g}(\xi)}_{L^1}\norm{f}_{L^2} \le C_m\norm{g}_{H^{m+1}}\norm{f}_{L^2}$.
\end{proof}

\begin{proposition}[Semigroup Generation and Finite-Codimensional Spectral Split]\label{prop:spectral}
  Consider $-\mathcal{L}_*$ on $\mathcal{X} = H^2_{\mathrm{odd}}(\R)$ with maximal domain $D(\mathcal{L}_*) := \{u \in \mathcal{X} : c_* u_y \in \mathcal{X}\}$. Then:
  \begin{enumerate}
    \item $-\mathcal{L}_*$ is the infinitesimal generator of a strongly continuous semigroup $S(\tau) = e^{-\tau\mathcal{L}_*}$ on $\mathcal{X}$, and $C_{c,\mathrm{odd}}^\infty(\R)$ is a core for $\mathcal{L}_*$.
    \item There exist $\mu_* > 0$, a finite-dimensional $S(\tau)$-invariant subspace $\mathcal{X}_u \subset \mathcal{X}$ with $2 \le d := \dim\mathcal{X}_u < \infty$ and bounded spectral projection $P_u : \mathcal{X} \to \mathcal{X}_u$, and complementary stable subspace $\mathcal{X}_s := (I - P_u)\mathcal{X}$ ($P_s := I - P_u$) such that
    \begin{equation}\label{eq:semigroup_decay}
      \norm{S(\tau) P_s v}_{\mathcal{X}} \le C_S e^{-\mu_* \tau}\norm{P_s v}_{\mathcal{X}}
      \qquad (\forall\, \tau \ge 0,\; v \in \mathcal{X}),
    \end{equation}
    while every eigenvalue $\lambda \in \sigma(-\mathcal{L}_u)$ of $-\mathcal{L}_u := -\mathcal{L}_*|_{\mathcal{X}_u}$ satisfies $\operatorname{Re}\lambda \ge 0$.
    \item For every $\gamma_0 > 0$, there exists an inner product $\ip{\cdot}{\cdot}_u$ on $\mathcal{X}_u$ (with norm $\norm{b}_u := \ip{b}{b}_u^{1/2}$) such that
    \begin{equation}\label{eq:lyap_u}
      \ip{(-\mathcal{L}_u + \gamma_0 I)b}{b}_u \ge \frac{\gamma_0}{2}\norm{b}_u^2
      \qquad (\forall\, b \in \mathcal{X}_u).
    \end{equation}
  \end{enumerate}
\end{proposition}

\begin{proof}
  \textbf{Step 1: $C_0$-semigroup generation, domain identification, and $C_{c,\mathrm{odd}}^\infty(\R)$ core.}
  Define the pure transport operator $\mathcal{A}_0 u := -c_* u_y$ on $D_{\max} := \{u \in \mathcal{X} : c_* u_y \in \mathcal{X}\}$. Since $c_* \in C^\infty_{\mathrm{odd}}(\R)$ satisfies $|c_*'(y)| \le C$ on $\R$ (in fact $c_* \in C_b^\infty(\R)$ when $c_l = 0$), the ODE $\partial_\tau \Phi_\tau(y) = c_*(\Phi_\tau(y))$ with $\Phi_0(y) = y$ generates a global $C^\infty$ odd diffeomorphism flow on $\R$ with uniformly bounded derivatives $\partial_y^j\Phi_\tau$ ($j = 1, 2, 3$) on compact $\tau$-intervals. Thus $(T_0(\tau)u)(y) := u(\Phi_{-\tau}(y))$ defines a $C_0$-group on $\mathcal{X}$ leaving $C_{c,\mathrm{odd}}^\infty(\R)$ invariant. By \cite[Proposition~II.1.7]{EngelNagel2000}, $C_{c,\mathrm{odd}}^\infty(\R)$ is a core for the generator $G$ of $T_0$, and $G u = -c_* u_y$ on $C_{c,\mathrm{odd}}^\infty(\R)$. Hence $G \subset \mathcal{A}_0$ (as $D_{\max}$ is closed under the graph norm of $\mathcal{A}_0$). Conversely, for any $u \in D_{\max}$ and smooth cutoff $\psi_L(y) = \psi(y/L)$, $u_L := \psi_L u \in D_{\max}$ satisfies $u_L \to u$ and $c_* u_L' \to c_* u'$ in $\mathcal{X}$ as $L \to \infty$ (since $|c_*(y)\psi_L^{(j)}(y)| \lesssim L^{1-j}\mathbf{1}_{L \le |y| \le 2L}$ for $j = 1, 2, 3$). Convolving each compactly supported $u_L$ with an even Friedrichs mollifier $\varphi_\varepsilon$ yields $u_{L,\varepsilon} \in C_{c,\mathrm{odd}}^\infty(\R)$ with $u_{L,\varepsilon} \to u_L$ in $\mathcal{X}$ and $c_* u_{L,\varepsilon}' = \varphi_\varepsilon * (c_* u_L') + [c_*, \varphi_\varepsilon *]\partial_y u_L \to c_* u_L'$ in $\mathcal{X}$ as $\varepsilon \to 0^+$ (by Friedrichs' commutator lemma applied to $u_L, u_L', u_L'' \in L^2$ with compactly supported $c_*$ on $\operatorname{supp}(u_L)$). Thus $C_{c,\mathrm{odd}}^\infty(\R)$ is dense in $D_{\max}$ in the graph norm, proving $G = \mathcal{A}_0$ and $D(\mathcal{A}_0) = D_{\max}$.

  Now decompose $\mathcal{L}_* = -\mathcal{A}_0 + \mathcal{B}$, where $\mathcal{B}\eta := (1 - \Hilb(\Omega_*))\eta - \Omega_*\Hilb(\eta) + a\Omega_*' U[\eta]$. Since $\Omega_*, \Hilb(\Omega_*) \in C_b^\infty(\R)$ and $|U[\eta](y)| \le |y|^{1/2}\norm{\eta}_{L^2}$ while $\langle y\rangle^{1/2}\partial_y^j\Omega_*' \in L^2(\R)$ for $j = 0, 1, 2$ (as $\alpha_* + \frac{1}{2} > 1$), $\mathcal{B}$ is bounded on $\mathcal{X}$. By bounded perturbation theory, $-\mathcal{L}_*$ generates a $C_0$-semigroup $S(\tau)$ on $\mathcal{X}$ with $D(\mathcal{L}_*) = D_{\max}$ and core $C_{c,\mathrm{odd}}^\infty(\R)$.

  \textbf{Step 2: Dissipative-plus-compact splitting in an equivalent Hilbert norm.}
  Equip $\mathcal{X}$ with the equivalent inner product
  \[
    \ip{u}{v}_{\rho} := \ip{\rho\partial_y^2 u}{\partial_y^2 v}_{L^2} + \Lambda\ip{u}{v}_{L^2},
  \]
  where $\rho$ is from Lemma~\ref{lem:rho} and $\Lambda > 0$ is chosen below. Set $\delta_0 := \frac{2 - c_l}{4} > 0$ (which equals $\frac{1}{2}$ when $c_l = 0$). Fix $R \ge 1$ sufficiently large so that:
  \begin{enumerate}
    \item[(i)] $D^{(0)}_1(y) = 1 - \Hilb(\Omega_*)(y) - \frac{1}{2}c_*'(y) \ge \delta_0$ for all $|y| \ge R$;
    \item[(ii)] $\sup_{|y| \ge R} |\Omega_*(y)| \le \min\bigl(\frac{\delta_2 c_\rho^{1/2}}{20}, \frac{\delta_0}{8}\bigr)$.
  \end{enumerate}
  Fix an even cutoff $\chi_R \in C_c^\infty([-2R, 2R])$ with $0 \le \chi_R \le 1$ and $\chi_R \equiv 1$ on $[-R, R]$, and for $N \ge 1$ define the even Fourier multiplier $\widehat{S_N v}(\xi) := m_N(\xi)\widehat{v}(\xi)$ with $m_N \in C_c^\infty(\R)$ even, $0 \le m_N \le 1$, and $m_N(\xi) = 1$ on $[-N, N]$ (preserving oddness, commuting with $\partial_y$, and satisfying $\norm{S_N}_{L^2\to L^2} = 1$ and $\norm{(I - S_N)h}_{L^2} \le N^{-2}\norm{\partial_y^2 h}_{L^2}$). Define the compact perturbation
  \[
    \mathcal{K}\eta := a\Omega_*' U[\eta] - M_0 P_{R,N}\eta,
    \qquad
    P_{R,N}\eta := \rho^{-1/2}\chi_R\, S_N\bigl(\rho^{1/2}\chi_R\eta\bigr),
  \]
  and set $\mathcal{D} := \mathcal{L}_* - \mathcal{K} = c_*\partial_y + (1 - \Hilb(\Omega_*)) - \Omega_*\Hilb + M_0 P_{R,N}$, where $M_0, \Lambda, N > 0$ are fixed sequentially below.

  We first verify that $\mathcal{K}$ is compact on $\mathcal{X}$: for $a\Omega_*' U[\cdot]$, on $[-L, L]$ we have $\norm{U[\eta]}_{H^3([-L,L])} \lesssim_L \norm{\eta}_{H^2}$, while $|\partial_y^j\Omega_*'(y)| \lesssim \langle y\rangle^{-\alpha_* - 1 - j}$ with $\alpha_* + \frac{1}{2} > 1$ gives norm convergence of the spatial cutoffs $\psi_L \Omega_*' U[\cdot] \to \Omega_*' U[\cdot]$ in $\mathcal{B}(\mathcal{X})$ as $L \to \infty$, and each $\psi_L\Omega_*' U[\cdot]$ maps $H^2(\R) \to H^3([-2L, 2L]) \Subset H^2(\R)$ compactly by Rellich--Kondrachov. Likewise, $P_{R,N}$ maps $H^2(\R)$ boundedly into $H^4([-2R, 2R]) \Subset H^2(\R)$, hence is compact on $\mathcal{X}$.

  We now estimate $\operatorname{Re}\ip{\mathcal{D}v}{v}_\rho$ for $v \in C_{c,\mathrm{odd}}^\infty(\R)$ (extending to $D(\mathcal{L}_*)$ by Step~1):
  \begin{itemize}
    \item \emph{$L^2$ component:} Integrating $c_* v_y$ by parts gives $\int D^{(0)}_1(y)|v|^2\,dy$. On $|y| \ge R$, $D^{(0)}_1 \ge \delta_0$, while on $|y| \le R$ we have $\chi_R = 1$. For $-\Omega_*\Hilb(v)$, splitting $\Omega_* = \chi_R\Omega_* + (1 - \chi_R)\Omega_*$ gives
    \[
      \bigl|\ip{\Omega_*\Hilb(v)}{v}_{L^2}\bigr|
      \le \frac{\delta_0}{8}\norm{v}_{L^2}^2 + \norm{\Omega_*}_{L^\infty}\norm{\chi_R v}_{L^2}\norm{v}_{L^2}
      \le \frac{\delta_0}{4}\norm{v}_{L^2}^2 + C(R)\norm{\chi_R v}_{L^2}^2.
    \]
    Moreover, using $\norm{S_N}_{L^2 \to L^2} = 1$ and $\norm{(I - S_N)h}_{L^2} \le N^{-2}\norm{\partial_y^2 h}_{L^2}$,
    \begin{align*}
      \operatorname{Re}\ip{P_{R,N}v}{v}_{L^2}
      &= \norm{\chi_R v}_{L^2}^2 - \operatorname{Re}\ip{(I - S_N)(\rho^{1/2}\chi_R v)}{\rho^{-1/2}\chi_R v}_{L^2} \\
      &\ge \norm{\chi_R v}_{L^2}^2 - \frac{C_1(R, \rho)}{N^2}\norm{v}_{H^2}\norm{v}_{L^2}.
    \end{align*}
    Fixing $M_0 > 0$ (depending only on $R, \Omega_*, c_*$) large enough that $D^{(0)}_1 + M_0\chi_R^2 - C(R)\chi_R^2 \ge \delta_0$ on $\R$ yields
    \begin{equation}\label{eq:D_L2}
      \operatorname{Re}\ip{\mathcal{D}v}{v}_{L^2}
      \ge \frac{3\delta_0}{4}\norm{v}_{L^2}^2 - \frac{M_0 C_1(R, \rho)}{N^2}\norm{v}_{H^2}\norm{v}_{L^2}.
    \end{equation}
    \item \emph{$H^2$ component:} Expanding $\partial_y^2\bigl(c_* v_y + (1 - \Hilb(\Omega_*))v\bigr) = c_* \partial_y^3 v + (1 - \Hilb(\Omega_*) + 2 c_*')\partial_y^2 v + (c_*'' - 2\Hilb(\Omega_*)')\partial_y v - \Hilb(\Omega_*)'' v$, integration by parts on the first two terms yields $\ge \delta_2\norm{\rho^{1/2}\partial_y^2 v}_{L^2}^2$ by Lemma~\ref{lem:rho}. Because $c_*'' = a\Hilb(\Omega_*)'$ and $\Hilb(\Omega_*)', \Hilb(\Omega_*)'' \in L^\infty(\R)$, unweighted 1D interpolation $\norm{\partial_y v}_{L^2} \le \norm{v}_{L^2}^{1/2}\norm{\partial_y^2 v}_{L^2}^{1/2}$ bounds the remaining local terms by $\frac{\delta_2}{12}\norm{\rho^{1/2}\partial_y^2 v}_{L^2}^2 + C\norm{v}_{L^2}^2$. Splitting $\Omega_* = \chi_R\Omega_* + (1 - \chi_R)\Omega_*$ in $-\partial_y^2(\Omega_*\Hilb(v)) = -\Omega_*\Hilb(\partial_y^2 v) - 2\Omega_*'\Hilb(\partial_y v) - \Omega_*''\Hilb(v)$, the tail of the leading term contributes $\le \frac{\delta_2}{12}\norm{\rho^{1/2}\partial_y^2 v}_{L^2}^2$; on $[-2R, 2R]$, skew-adjointness of $\Hilb$ and Lemma~\ref{lem:comm} ($m = 2$) with $g_R := \rho\chi_R\Omega_* \in C_c^\infty(\R)$ yield
    \[
      \bigl|\operatorname{Re}\ip{-g_R\Hilb(\partial_y^2 v)}{\partial_y^2 v}_{L^2}\bigr|
      = \frac{1}{2}\bigl|\operatorname{Re}\ip{[g_R, \Hilb]\partial_y^2 v}{\partial_y^2 v}_{L^2}\bigr|
      \le \frac{\delta_2}{12}\norm{\rho^{1/2}\partial_y^2 v}_{L^2}^2 + C(R)\norm{v}_{L^2}^2,
    \]
    and the lower nonlocal terms $-2\Omega_*'\Hilb(\partial_y v) - \Omega_*''\Hilb(v)$ are bounded in $L^2(\R)$ by $2\norm{\Omega_*'}_{L^\infty}\norm{\partial_y v}_{L^2} + \norm{\Omega_*''}_{L^\infty}\norm{v}_{L^2}$, contributing $\le \frac{\delta_2}{12}\norm{\rho^{1/2}\partial_y^2 v}_{L^2}^2 + C\norm{v}_{L^2}^2$ by interpolation. Finally, expanding $\partial_y^2(P_{R,N}v) = \rho^{-1/2}\chi_R S_N(\rho^{1/2}\chi_R\partial_y^2 v) + \mathcal{R}_{R,N}v$, the leading term satisfies
    \[
      \operatorname{Re}\ip{\rho\cdot \rho^{-1/2}\chi_R S_N(\rho^{1/2}\chi_R\partial_y^2 v)}{\partial_y^2 v}_{L^2}
      = \norm{S_N^{1/2}(\rho^{1/2}\chi_R\partial_y^2 v)}_{L^2}^2 \ge 0,
    \]
    while every commutator/lower-order term in $\mathcal{R}_{R,N}v$ contains at most one derivative of $v$ and uses $\norm{S_N}_{L^2\to L^2} = 1$, hence satisfies $\norm{\mathcal{R}_{R,N}v}_{L^2} \le C_2(R, \rho)\norm{v}_{H^1}$ \emph{independently of $N$}. Interpolating $\norm{v}_{H^1} \le \varepsilon\norm{\partial_y^2 v}_{L^2} + C_\varepsilon\norm{v}_{L^2}$ yields
    \begin{equation}\label{eq:D_H2}
      \operatorname{Re}\ip{\rho\partial_y^2(\mathcal{D}v)}{\partial_y^2 v}_{L^2}
      \ge \frac{\delta_2}{2}\norm{\rho^{1/2}\partial_y^2 v}_{L^2}^2 - C_3(R, \rho, M_0)\norm{v}_{L^2}^2,
    \end{equation}
    with $C_3(R, \rho, M_0)$ \emph{independent of $N$}.
  \end{itemize}
  Now choose $\Lambda > 0$ (independent of $N$) so that $\Lambda\frac{\delta_0}{4} \ge C_3(R, \rho, M_0)$, and finally choose $N \ge 1$ sufficiently large that $\Lambda\frac{M_0 C_1(R, \rho)}{N^2}\norm{v}_{H^2}\norm{v}_{L^2} \le \frac{\delta_2}{4}\norm{\rho^{1/2}\partial_y^2 v}_{L^2}^2 + \Lambda\frac{\delta_0}{4}\norm{v}_{L^2}^2$. Adding \eqref{eq:D_H2} and $\Lambda\times$\eqref{eq:D_L2} yields
  \begin{equation}\label{eq:D_coercive}
    \operatorname{Re}\ip{\mathcal{D}v}{v}_{\rho} \ge \delta_*\norm{v}_{\rho}^2
    \qquad (\forall\, v \in D(\mathcal{L}_*)),
    \qquad \delta_* := \min\!\left(\frac{\delta_2}{4},\; \frac{\delta_0}{4}\right) > 0.
  \end{equation}

  \textbf{Step 3: Complexification, Analytic Fredholm theory, and Gearhart--Pr\"uss.}
  Pass to the complexification $\mathcal{X}_{\C} = \mathcal{X} \oplus i\mathcal{X}$ with Hermitian inner product $\ip{\cdot}{\cdot}_\rho$. Since $-\mathcal{D} = -\mathcal{L}_* + \mathcal{K}$ is a bounded perturbation of the generator $-\mathcal{L}_*$, $-\mathcal{D}$ generates a $C_0$-semigroup $e^{-\tau\mathcal{D}}$ on $\mathcal{X}_{\C}$; by \eqref{eq:D_coercive}, $\norm{e^{-\tau\mathcal{D}}}_{\mathcal{B}(\mathcal{X}_{\C})} \le e^{-\delta_*\tau}$ for all $\tau \ge 0$, so every $z \in \C$ with $\operatorname{Re} z > -\delta_*$ lies in the resolvent set $\C \setminus \sigma(-\mathcal{D})$ with
  \begin{equation}\label{eq:D_res}
    \norm{(z + \mathcal{D})^{-1}}_{\mathcal{B}(\mathcal{X}_{\C})} \le \frac{1}{\operatorname{Re} z + \delta_*}.
  \end{equation}
  Writing $z + \mathcal{L}_* = (z + \mathcal{D})\bigl(I + (z + \mathcal{D})^{-1}\mathcal{K}\bigr)$, the operator $(z + \mathcal{D})^{-1}\mathcal{K}$ is analytic and compact on $\{\operatorname{Re} z > -\delta_*\}$ and has norm $< \frac{1}{2}$ for $\operatorname{Re} z > 2\norm{\mathcal{K}}_{\mathcal{B}(\mathcal{X}_{\C})} + 1$. By the Analytic Fredholm Theorem, $\sigma(-\mathcal{L}_*) \cap \{\operatorname{Re} z > -\delta_*\}$ consists solely of isolated eigenvalues of finite algebraic multiplicity.

  We next show that on the half-plane $\{\operatorname{Re} z \ge -\frac{1}{2}\delta_*\}$, the operator $(z + \mathcal{D})^{-1}\mathcal{K}$ tends to $0$ in operator norm as $|\operatorname{Im} z| \to \infty$. Suppose not: then there exist $z_n = \sigma_n + i\omega_n$ with $\sigma_n \ge -\frac{1}{2}\delta_*$, $|\omega_n| \to \infty$, and unit vectors $u_n \in \mathcal{X}_{\C}$ ($\norm{u_n}_\rho = 1$) such that $\norm{(z_n + \mathcal{D})^{-1}\mathcal{K} u_n}_\rho \ge \varepsilon_0 > 0$. By compactness of $\mathcal{K}$, after passing to a subsequence, $\mathcal{K} u_n \to w$ strongly in $\mathcal{X}_{\C}$. Since $\norm{(z_n + \mathcal{D})^{-1}} \le 2/\delta_*$, we obtain $\norm{(z_n + \mathcal{D})^{-1} w}_\rho \ge \frac{1}{2}\varepsilon_0$ for large $n$. Approximating $w$ in $\mathcal{X}_{\C}$ by $w_\delta \in D(\mathcal{L}_*)$ and using
  \[
    (z_n + \mathcal{D})^{-1} w_\delta = \frac{1}{z_n}\Bigl(w_\delta - (z_n + \mathcal{D})^{-1}\mathcal{D} w_\delta\Bigr) \to 0
    \qquad \text{as } |z_n| \to \infty,
  \]
  gives a contradiction. Thus $\norm{(z + \mathcal{D})^{-1}\mathcal{K}} \le \frac{1}{2}$ for all $\operatorname{Re} z \ge -\frac{1}{2}\delta_*$ with $|z| \ge R_1$, showing that $\sigma(-\mathcal{L}_*) \cap \{\operatorname{Re} z \ge -\frac{1}{2}\delta_*\}$ is finite and that $\sup_{\operatorname{Re} z \ge -\frac{1}{2}\delta_*,\, |z| \ge R_1} \norm{(z + \mathcal{L}_*)^{-1}} \le \frac{4}{\delta_*}$.

  Since $\sigma(-\mathcal{L}_*) \cap \{\operatorname{Re} z \ge -\frac{1}{2}\delta_*\}$ is finite, let $\sigma_u := \sigma(-\mathcal{L}_*) \cap \{\operatorname{Re} z \ge 0\}$ and pick $\mu_0 \in (0, \frac{1}{2}\delta_*]$ so that $\sigma(-\mathcal{L}_*) \cap \{-\mu_0 \le \operatorname{Re} z < 0\} = \emptyset$. Note that $\sigma_u$ always contains the two scaling/time-shift symmetry eigenvalues $0$ and $1$ (with linearly independent eigenfunctions $y\Omega_*'$ and $\Omega_* + c_l y\Omega_*'$, both belonging to $D(\mathcal{L}_*) \subset \mathcal{X}$ by (A3) since $\alpha_* > \frac{1}{2}$, verifying $\mathcal{L}_*(y\Omega_*') = 0$ and $-\mathcal{L}_*(\Omega_* + c_l y\Omega_*') = \Omega_* + c_l y\Omega_*'$ by differentiating \eqref{eq:profile} under spatial/temporal rescaling). Define the finite-rank Riesz projection
  \[
    P_u := \frac{1}{2\pi i}\oint_{\Gamma} (z + \mathcal{L}_*)^{-1}\,dz,
  \]
  where $\Gamma$ is a conjugation-symmetric simple closed contour in $\{\operatorname{Re} z > -\frac{1}{2}\mu_0\}$ enclosing $\sigma_u$. Because $\mathcal{L}_*$ commutes with complex conjugation, $P_u$ restricts to a bounded real projection on $\mathcal{X}$ with $2 \le d := \dim\mathcal{X}_u < \infty$, and $\mathcal{X}_u, \mathcal{X}_s := (I - P_u)\mathcal{X}$ are $S(\tau)$-invariant.

  On $\mathcal{X}_s$, the restricted resolvent $(z + \mathcal{L}_s)^{-1}$ is analytic on $\{\operatorname{Re} z \ge -\frac{3}{4}\mu_0\}$ and uniformly bounded on that half-plane (by continuity on the compact set $\{-\frac{3}{4}\mu_0 \le \operatorname{Re} z \le R_1,\, |\operatorname{Im} z| \le R_1\}$, by \eqref{eq:D_res} for $\operatorname{Re} z > R_1$, and by the high-frequency bound above for $|\operatorname{Im} z| > R_1$). By the Gearhart--Pr\"uss--Greiner theorem \cite[Theorem~V.1.11]{EngelNagel2000}, setting $\mu_* := \frac{1}{2}\mu_0 > 0$ gives \eqref{eq:semigroup_decay}. Finally, on $\mathcal{X}_u$, every eigenvalue $\lambda \in \sigma(-\mathcal{L}_u) = \sigma_u$ satisfies $\operatorname{Re}\lambda \ge 0$. Hence for any $\gamma_0 > 0$, every eigenvalue of $-\mathcal{L}_u + \gamma_0 I$ has real part $\ge \gamma_0 > 0$; setting $A := (-\mathcal{L}_u + \gamma_0 I) - \frac{\gamma_0}{2}I$ (whose spectrum lies in $\{\operatorname{Re}\lambda \ge \frac{\gamma_0}{2} > 0\}$), the finite-dimensional Lyapunov integral $\ip{b_1}{b_2}_u := \int_0^\infty \ip{e^{-sA}b_1}{e^{-sA}b_2}_{\mathcal{X}}\,ds$ defines an inner product on $\mathcal{X}_u$ satisfying $2\ip{Ab}{b}_u = \norm{b}_{\mathcal{X}}^2 > 0$, whence $\ip{(-\mathcal{L}_u + \gamma_0 I)b}{b}_u = \frac{\gamma_0}{2}\norm{b}_u^2 + \frac{1}{2}\norm{b}_{\mathcal{X}}^2 \ge \frac{\gamma_0}{2}\norm{b}_u^2$, proving \eqref{eq:lyap_u}.
\end{proof}

\section{Saturating $A_2$ Weights, Extended Weighted Schur Commutator, and Linear Gr\"onwall Persistence}\label{sec:energies}

With $\beta_0 \in (0, \frac{1}{4}]$ and $\beta_1 = \frac{1}{2} - \beta_0 \in [\frac{1}{4}, \frac{1}{2})$ from \eqref{eq:beta_def}, define the slightly larger continuity exponents
\begin{equation}\label{eq:beta_prime_def}
  \beta_0' := \min\!\left(\frac{3}{8},\; \frac{3}{4}\left(\alpha_* - \frac{1}{2}\right)\right) \in \left(\beta_0, \frac{1}{2}\right),
  \qquad
  \beta_1' := \frac{1}{2}\left(\beta_1 + \frac{1}{2}\right) \in \left(\beta_1, \frac{1}{2}\right).
\end{equation}
(When $c_l = 0$, $\alpha_* = +\infty$, so $\beta_0 = \beta_1 = \frac{1}{4}$ and $\beta_0' = \beta_1' = \frac{3}{8}$.)
For any $\beta \in [0, \frac{1}{2}]$ and saturation parameter $M \in [1, \infty]$, define the smooth bounded saturating weight ($M < \infty$) and its polynomial limit ($M = \infty$):
\[
  w_{\beta, M}(y) := \left(\frac{1 + y^2}{1 + M^{-2}y^2}\right)^{\beta},
  \qquad
  W_{\beta, M}(y) := w_{\beta, M}(y)\,\rho(y),
  \qquad
  W_{\beta, \infty}(y) := \langle y\rangle^{2\beta}\rho(y),
\]
where $\rho \in C_b^\infty(\R)$ is the annular weight of Lemma~\ref{lem:rho}. Write $W_{j, M} := W_{\beta_j, M}$ and $W_j := W_{\beta_j, \infty}$ for $j \in \{0, 1\}$, and introduce the weighted energies
\begin{align*}
  E_{0, M}[\eta] &:= \int_{\R} W_{0, M}(y)\,\eta(y)^2\,dy, &
  E_{1, M}[\eta] &:= \int_{\R} W_{1, M}(y)\,\eta_y(y)^2\,dy, \\
  E_{4, M}[\eta] &:= \int_{\R} W_{1, M}(y)\,(\partial_y^4\eta(y))^2\,dy, &
  E_k[\eta] &:= E_{k, \infty}[\eta] \qquad (k \in \{0, 1, 4\}),
\end{align*}
and analogously $E_{k, M}'[\eta]$, $E_k'[\eta]$ with $(\beta_0', \beta_1')$.

\subsection{Uniform Muckenhoupt $A_2$ bound and extended weighted Schur commutator}

\begin{lemma}[Uniform-in-$M$ Muckenhoupt $A_2$ Bound]\label{lem:A2_unif}
  For every $\beta \in [0, \frac{1}{2})$, the family $\{W_{\beta, M}\}_{M \in [1, \infty]}$ satisfies the Muckenhoupt $A_2(\R)$ condition uniformly in $M \in [1, \infty]$:
  \[
    \sup_{M \in [1, \infty]} [W_{\beta, M}]_{A_2} < \infty.
  \]
  Consequently, by the Hunt--Muckenhoupt--Wheeden theorem \cite{HuntMuckenhouptWheeden1973}, there exists $C_{A_2}(\beta, \rho) < \infty$, independent of $M \in [1, \infty]$, such that $\norm{W_{\beta, M}^{1/2}\Hilb(f)}_{L^2(\R)} \le C_{A_2}\norm{W_{\beta, M}^{1/2} f}_{L^2(\R)}$ for all $f \in L^2(\R; W_{\beta, M})$. The same uniform bound holds for $\{w_{\beta, M}\}_{M \in [1, \infty]}$ (with $\rho \equiv 1$).
\end{lemma}

\begin{proof}
  Since $0 < c_\rho \le \rho \le 1$, it suffices to bound $[w_{\beta, M}]_{A_2}$ uniformly in $M \ge 1$. For any finite interval $I \subset \R$:
  \begin{enumerate}
    \item If $I \subset [-2M, 2M]$, then $1 \le 1 + M^{-2}y^2 \le 5$ on $I$, so $w_{\beta, M} \asymp \langle y\rangle^{2\beta}$ on $I$ with constants $5^{\pm\beta}$ independent of $M$, reducing to $[\langle y\rangle^{2\beta}]_{A_2} < \infty$ (valid since $2\beta < 1$).
    \item If $I \subset \{|y| \ge M\}$, then $2^{-\beta} M^{2\beta} \le w_{\beta, M}(y) \le (1 + M^{-2})^\beta M^{2\beta} \le 2^\beta M^{2\beta}$ on $I$, so the $A_2$ average product is bounded by $4^\beta$.
    \item Otherwise, $I$ intersects both $[-M, M]$ and $\{|y| \ge 2M\}$, so $|I| \ge M$. Split $I = I_{\mathrm{in}} \cup I_{\mathrm{out}}$ with $I_{\mathrm{in}} = I \cap [-M, M]$ and $I_{\mathrm{out}} = I \setminus [-M, M]$. Since $w_{\beta, M}(y) \le 2^\beta M^{2\beta}$ everywhere on $\R$ (as $1 + y^2 \le 2M^2$ on $[-M, M]$ and $w_{\beta, M} \le 2^\beta M^{2\beta}$ on $|y| \ge M$), we have $\frac{1}{|I|}\int_I w_{\beta, M} \le 2^\beta M^{2\beta}$. On the other hand, $w_{\beta, M}^{-1}(y) \le 2^\beta\langle y\rangle^{-2\beta}$ on $I_{\mathrm{in}}$ and $w_{\beta, M}^{-1}(y) \le 2^\beta M^{-2\beta}$ on $I_{\mathrm{out}}$, so
    \[
      \frac{1}{|I|}\int_I w_{\beta, M}^{-1}
      \le \frac{2^\beta}{|I|}\int_{-M}^{M} |y|^{-2\beta}\,dy + 2^\beta M^{-2\beta}
      \le 2^\beta\left(\frac{2}{1 - 2\beta} + 1\right) M^{-2\beta}
    \]
    because $|I| \ge M$. Multiplying gives a uniform bound independent of $M$ and $I$.
  \end{enumerate}
\end{proof}

\begin{lemma}[{Extended Uniform-in-$M$ Weighted Dissipation Coercivity for All $\alpha \in (0, 2]$ and $\beta \in [0, \frac{1}{2}]$}]\label{lem:frac_comm}
  Let $\alpha \in (0, 2]$, $\beta \in [0, \frac{1}{2}]$, and let $\tilde{\rho} \in C_b^\infty(\R)$ be even with $0 < c_1 \le \tilde{\rho} \le c_2$ and $\tilde{\rho}'/\tilde{\rho} \in C_c^\infty(\R)$ (covering both $W_{\beta, M} = w_{\beta, M}\rho$ and $w_{\beta, M}$ with $\tilde{\rho} \equiv 1$). Set $W_M := w_{\beta, M}\tilde{\rho}$ ($M \ge 1$) and define the weighted dissipation quadratic form on $H^1(\R)$ by
  \[
    \mathcal{Q}_{\alpha, M}(f) :=
    \begin{cases}
      \displaystyle \int_{\R} f'(y)\bigl(W_M(y) f(y)\bigr)'\,dy, & \alpha = 2, \\[8pt]
      \displaystyle \frac{c_\alpha}{2}\iint_{\R^2} \frac{\bigl(f(y) - f(s)\bigr)\bigl(W_M(y)f(y) - W_M(s)f(s)\bigr)}{|y - s|^{1 + \alpha}}\,ds\,dy, & \alpha \in (0, 2),
    \end{cases}
  \]
  which equals $\ip{(-\Delta)^{\alpha/2} f}{W_M f}_{L^2(\R)}$ whenever $f \in H^2(\R)$. There exists a constant $C_{\mathrm{diss}}(\alpha, \beta, \tilde{\rho}) < \infty$, independent of $M \ge 1$, such that for all $f \in H^1(\R)$ and all $M \ge 1$,
  \begin{equation}\label{eq:frac_coercive}
    \mathcal{Q}_{\alpha, M}(f)
    \ge - C_{\mathrm{diss}} \int_{\R} W_M(y)\, f(y)^2\,dy.
  \end{equation}
\end{lemma}

\begin{proof}
  Set $g_M := W_M^{1/2} \in C_b^\infty(\R)$ (even for every finite $M \ge 1$). Note that uniformly in $M \ge 1$ and $y \in \R$,
  \begin{equation}\label{eq:gM_log_deriv}
    \left|\frac{g_M'(y)}{g_M(y)}\right|
    = \left|\frac{\beta y(1 - M^{-2})}{(1+y^2)(1+M^{-2}y^2)} + \frac{\tilde{\rho}'(y)}{2\tilde{\rho}(y)}\right|
    \lesssim \langle y\rangle^{-1},
    \qquad
    \left|\frac{W_M''(y)}{W_M(y)}\right| \lesssim 1.
  \end{equation}

  \textbf{Case 1: Classical viscosity $\alpha = 2$.}
  For any $f \in H^1(\R)$, since $W_M, W_M', W_M'' \in L^\infty(\R)$, integrating $\int W_M' f' f\,dy = -\frac{1}{2}\int W_M'' f^2\,dy$ by parts gives
  \[
    \mathcal{Q}_{2, M}(f)
    = \int_{\R} W_M (f')^2\,dy + \int_{\R} W_M' f' f\,dy
    = \int_{\R} W_M (f')^2\,dy - \frac{1}{2}\int_{\R} W_M'' f^2\,dy
    \ge -C\int_{\R} W_M f^2\,dy
  \]
  uniformly in $M \ge 1$ by \eqref{eq:gM_log_deriv}.

  \textbf{Case 2: Fractional dissipation $\alpha \in (0, 2)$.}
  For $f \in H^1(\R)$ and bounded $g_M \in C_b^\infty(\R)$, both $f$ and $W_M f = g_M^2 f$ lie in $H^1(\R) \subset H^{\alpha/2}(\R)$, so the pointwise algebraic identity
  \[
    \bigl(f(y) - f(s)\bigr)\bigl(g_M(y)^2 f(y) - g_M(s)^2 f(s)\bigr)
    = \bigl(g_M(y)f(y) - g_M(s)f(s)\bigr)^2 - \bigl(g_M(y) - g_M(s)\bigr)^2 f(y)f(s)
  \]
  yields
  \[
    \mathcal{Q}_{\alpha, M}(f)
    = \norm{(-\Delta)^{\alpha/4}(g_M f)}_{L^2}^2
      - \frac{c_\alpha}{2}\iint_{\R^2} \widetilde{K}_{g_M}(y, s)\,\bigl(g_M(y)f(y)\bigr)\bigl(g_M(s)f(s)\bigr)\,ds\,dy,
  \]
  where the nonnegative symmetric kernel is
  \[
    \widetilde{K}_{g_M}(y, s) := \frac{|g_M(y) - g_M(s)|^2}{g_M(y)\, g_M(s)\, |y - s|^{1 + \alpha}}.
  \]
  We bound the integral operator with kernel $\widetilde{K}_{g_M}$ on $L^2(\R)$ via a weighted Schur test using the positive weight $p(s) := \langle s\rangle^{-\sigma}$, where
  \[
    \sigma :=
    \begin{cases}
      \frac{1}{2}, & \beta \in [0, \frac{1}{2}), \\
      \frac{1}{2} - \frac{1}{2}\min(\alpha, 1), & \beta = \frac{1}{2}.
    \end{cases}
  \]
  Observe that in both cases $\beta + \sigma < 1$ and $1 + \alpha - \beta + \sigma > 1$ (specifically, when $\beta < \frac{1}{2}$, $\beta + \sigma = \beta + \frac{1}{2} < 1$ and $1 + \alpha - \beta + \sigma = \frac{3}{2} - \beta + \alpha > 1 + \alpha$; when $\beta = \frac{1}{2}$, $\beta + \sigma = 1 - \frac{1}{2}\min(\alpha, 1) < 1$ and $1 + \alpha - \beta + \sigma = 1 + \alpha - \frac{1}{2}\min(\alpha, 1) \ge 1 + \frac{\alpha}{2} > 1$). By symmetry of $\widetilde{K}_{g_M}$, it suffices to prove that
  \[
    I_M(y) := \langle y\rangle^{\sigma} \int_{\R} \widetilde{K}_{g_M}(y, s)\,\langle s\rangle^{-\sigma}\,ds
  \]
  is bounded uniformly in $y \in \R$ and $M \ge 1$. For any $y, s \in \R$, note the uniform ratio bound
  \[
    \frac{g_M(y)}{g_M(s)} + \frac{g_M(s)}{g_M(y)} \lesssim \left(\frac{\langle y\rangle}{\langle s\rangle}\right)^\beta + \left(\frac{\langle s\rangle}{\langle y\rangle}\right)^\beta,
  \]
  since $s \mapsto w_{\beta, M}(s)$ is nondecreasing in $|s|$ and $\langle s\rangle^{-2\beta} w_{\beta, M}(s) = (1 + M^{-2}s^2)^{-\beta}$ is nonincreasing in $|s|$. By evenness of $g_M$, assume $y \ge 0$ and partition $\R$ exhaustively into five regions (for $y \ge 2$, Regions~1--4 cover $\R$; for $0 \le y < 2$, Regions~1, 4, and~5 cover $\R$):
  \begin{itemize}
    \item \emph{Region~1 (near-diagonal $|y - s| \le \frac{1}{2}\langle y\rangle$):} Here $\langle s\rangle \asymp \langle y\rangle$ and $g_M(s) \asymp g_M(y)$ uniformly in $M \ge 1$. By \eqref{eq:gM_log_deriv} and the mean value theorem, $|g_M(y) - g_M(s)|/g_M(y) \lesssim \langle y\rangle^{-1}|y - s|$, so $\widetilde{K}_{g_M}(y, s) \lesssim \langle y\rangle^{-2}|y - s|^{1 - \alpha}$. Because $\alpha < 2$, the exponent $1 - \alpha > -1$ is integrable near $s = y$:
    \[
      \langle y\rangle^{\sigma}\int_{|y-s|\le\frac{1}{2}\langle y\rangle} \widetilde{K}_{g_M}(y, s)\langle s\rangle^{-\sigma}\,ds
      \lesssim \langle y\rangle^{-2}\int_0^{\frac{1}{2}\langle y\rangle} r^{1-\alpha}\,dr
      \lesssim \frac{\langle y\rangle^{-\alpha}}{2 - \alpha} \le \frac{1}{2 - \alpha}.
    \]
    \item \emph{Region~2 (small $|s| \le \frac{1}{2}y$, for $y \ge 2$):} Here $|y - s| \asymp y$ and $|g_M(y) - g_M(s)|^2/(g_M(y)g_M(s)) \lesssim g_M(y)/g_M(s) \lesssim (y/\langle s\rangle)^\beta$, so using $\beta + \sigma < 1$,
    \[
      \langle y\rangle^{\sigma}\int_{|s|\le\frac{1}{2}y} \widetilde{K}_{g_M}(y, s)\langle s\rangle^{-\sigma}\,ds
      \lesssim y^{\sigma + \beta - 1 - \alpha}\int_0^{y/2}\langle s\rangle^{-\beta - \sigma}\,ds
      \lesssim \frac{y^{-\alpha}}{1 - \beta - \sigma} \lesssim 1.
    \]
    \item \emph{Region~3 (off-diagonal annulus $\frac{1}{2}y < |s| < 2y$ with $|y - s| > \frac{1}{2}\langle y\rangle$, for $y \ge 2$):} Here $\frac{1}{2}y < |y - s| < 3y$, $\langle s\rangle \asymp y$, and $g_M(s) \asymp g_M(y)$ uniformly in $M$ (covering both negative $s \in (-2y, -\frac{1}{2}y)$ and positive off-diagonal $s \in (\frac{1}{2}y, 2y)$), so $\widetilde{K}_{g_M}(y, s) \lesssim y^{-1-\alpha}$ over a set of measure $\le 3y$, contributing $\lesssim y^{-\alpha} \le 1$.
    \item \emph{Region~4 (large $|s| \ge 2\max(y, 1)$):} Here $|y - s| \asymp |s|$ and $|g_M(y) - g_M(s)|^2/(g_M(y)g_M(s)) \lesssim (|s|/\langle y\rangle)^\beta$, so using $1 + \alpha - \beta + \sigma > 1$,
    \[
      \langle y\rangle^{\sigma}\int_{|s|\ge 2\max(y, 1)} \widetilde{K}_{g_M}(y, s)\langle s\rangle^{-\sigma}\,ds
      \lesssim \langle y\rangle^{\sigma - \beta}\int_{2\max(y, 1)}^\infty s^{\beta - 1 - \alpha - \sigma}\,ds
      \lesssim \frac{\langle y\rangle^{-\alpha}}{\alpha - \beta + \sigma} \lesssim 1.
    \]
    \item \emph{Region~5 (bounded off-diagonal $\{|s| < 2\max(y, 1)\} \setminus \{|y - s| \le \frac{1}{2}\langle y\rangle\}$, for $0 \le y < 2$):} Here $|s| < 4$, $1 \le \langle y\rangle, \langle s\rangle \le \sqrt{17}$, $g_M(y) \asymp g_M(s) \asymp 1$ uniformly in $M \ge 1$, and $|y - s| > \frac{1}{2}$, so $\widetilde{K}_{g_M}(y, s) \lesssim 1$ over a set of measure $< 8$, contributing $\lesssim 1$.
  \end{itemize}
  Combining all five regions gives $\sup_{M \ge 1, y \in \R} I_M(y) \le C(\alpha, \beta, \tilde{\rho}) < \infty$, whence Schur's test yields \eqref{eq:frac_coercive}.
\end{proof}

\subsection{Velocity, interpolation, nonlinear, and viscous forcing bounds}

\begin{lemma}[Velocity, Weighted Interpolation, Nonlinear, and Viscous Forcing Bounds]\label{lem:vel_nl}
  Let $\beta \in [0, \frac{1}{2}]$. There exists $C > 0$, independent of $M \ge 1$, such that:
  \begin{enumerate}
    \item For all $\eta \in L^2_{\mathrm{odd}}(\R)$, $\norm{U[\eta]\,\frac{W_{\beta, M}'}{W_{\beta, M}}}_{L^\infty(\R)} \le C\norm{\eta}_{L^2(\R)}$ (and the same for $w_{\beta, M}'/w_{\beta, M}$). Moreover, whenever $E_0[\eta] < \infty$, we have $|U[\eta](y)| \le C\langle y\rangle^{\beta_1} E_0[\eta]^{1/2}$ for all $y \in \R$.
    \item \emph{Weighted interpolation:} For all $\eta \in H^4_{\mathrm{odd}}(\R)$ and $M \ge 1$, writing $A_j := \norm{W_{\beta, M}^{1/2}\partial_y^j\eta}_{L^2(\R)}$ ($j = 1, 2, 3, 4$),
    \begin{equation}\label{eq:w_interp}
      A_2 \le C\bigl(A_1^{2/3} A_4^{1/3} + A_1\bigr),
      \qquad
      A_3 \le C\bigl(A_1^{1/3} A_4^{2/3} + A_1\bigr).
    \end{equation}
    \item For all $\eta \in H^4_{\mathrm{odd}}(\R)$ with $E_0[\eta], E_1[\eta], E_4[\eta] < \infty$ and all $\alpha \in (0, 2]$,
    \begin{align*}
      \norm{\mathcal{N}_a(\eta)}_{H^2(\R)}
      &\le C(1 + |a|)\bigl(E_0^{1/2}(E_1^{1/2} + E_4^{1/2}) + \norm{\eta}_{H^2}^2\bigr), \\
      \norm{(-\Delta)^{\alpha/2}\eta}_{H^2(\R)}
      &\le C\bigl(\norm{\eta}_{H^2} + E_4^{1/2}\bigr).
    \end{align*}
    \item For both $(\beta_0, \beta_1)$ and the primed exponents $(\beta_0', \beta_1')$ in \eqref{eq:beta_prime_def}, and every $\alpha \in (0, 2]$,
    \[
      \norm{W_{0}'^{1/2}(-\Delta)^{\alpha/2}\Omega_*}_{L^2}
      + \norm{W_{1}'^{1/2}\partial_y(-\Delta)^{\alpha/2}\Omega_*}_{L^2}
      + \norm{W_{1}'^{1/2}\partial_y^4(-\Delta)^{\alpha/2}\Omega_*}_{L^2} < \infty,
    \]
    where $W_j' := W_{\beta_j', \infty}$.
  \end{enumerate}
\end{lemma}

\begin{proof}
  (1) By $L^2$-unitarity of $\Hilb$ and Cauchy--Schwarz, $|U[\eta](y)| \le |y|^{1/2}\norm{\eta}_{L^2}$. Multiplying by $|W_{\beta, M}'/W_{\beta, M}| \lesssim \langle y\rangle^{-1}$ (uniform in $M \ge 1$) gives the first bound. When $E_0[\eta] < \infty$, Cauchy--Schwarz with $W_0$ and Lemma~\ref{lem:A2_unif} ($M = \infty$) give $|U[\eta](y)| \le C\bigl(\int_0^{|y|}\langle s\rangle^{-2\beta_0}\,ds\bigr)^{1/2} E_0^{1/2} \lesssim \langle y\rangle^{\frac{1}{2}-\beta_0} E_0^{1/2} = \langle y\rangle^{\beta_1} E_0^{1/2}$.

  (2) Integrating by parts once with $|W_{\beta, M}'/W_{\beta, M}| \le C_0$ (uniform in $M \ge 1$) gives
  \[
    A_2^2 = -\ip{W_{\beta, M}\partial_y^3\eta + W_{\beta, M}'\partial_y^2\eta}{\eta_y}_{L^2}
    \le A_1 A_3 + C_0 A_1 A_2,
    \qquad
    A_3^2 \le A_2 A_4 + C_0 A_2 A_3.
  \]
  Young's inequality yields $A_2^2 \le 2 A_1 A_3 + C_0^2 A_1^2$ and $A_3 \le \sqrt{2 A_2 A_4} + C_0 A_2$. Substituting the second into the first gives $A_2^2 \le 2\sqrt{2}\,A_1 A_2^{1/2} A_4^{1/2} + 2 C_0 A_1 A_2 + C_0^2 A_1^2$. Applying Young's inequality with exponents $(4, \frac{4}{3})$ to $A_2^{1/2}(A_1 A_4^{1/2})$ and $(2, 2)$ to $2C_0 A_1 A_2$ yields $A_2 \lesssim A_1^{2/3} A_4^{1/3} + A_1$. Plugging this back into $A_3 \le \sqrt{2 A_2 A_4} + C_0 A_2$ gives $A_3 \lesssim A_1^{1/3} A_4^{2/3} + A_1^{1/2} A_4^{1/2} + A_1 \lesssim A_1^{1/3} A_4^{2/3} + A_1$, proving \eqref{eq:w_interp}.

  (3) Using (1) and (2) ($M = \infty$), $\norm{U[\eta]\eta_y}_{L^2} \lesssim E_0^{1/2} E_1^{1/2}$ and $\norm{U[\eta]\partial_y^3\eta}_{L^2} \lesssim E_0^{1/2} A_3 \lesssim E_0^{1/2}(E_1^{1/2} + E_4^{1/2})$. Every remaining term in $\mathcal{N}_a(\eta)$ and $\partial_y^2\mathcal{N}_a(\eta)$ is a product of derivatives of $\eta$ and $\Hilb(\eta)$ of total order at most $2$, bounded by $C(1 + |a|)\norm{\eta}_{H^2}^2$. Since $\alpha \in (0, 2]$, $\norm{(-\Delta)^{\alpha/2}\eta}_{H^2} \le \norm{\eta}_{H^4} \lesssim \norm{\eta}_{H^2} + E_4^{1/2}$.

  (4) When $\alpha = 2$, $(-\Delta)\Omega_* = -\Omega_*''$, so $|\partial_y^k(-\Delta)\Omega_*(y)| \lesssim_k \langle y\rangle^{-\alpha_* - 2 - k}$ (Schwartz if $c_l = 0$), which lies in $L^2(W_j')$ for all $k \ge 0$ since $\beta_j' < \frac{1}{2}$. When $\alpha \in (0, 2)$, we claim that for all $k \ge 0$ and $|y| \ge 4$,
  \begin{equation}\label{eq:frac_Om_decay}
    \bigl|\partial_y^k(-\Delta)^{\alpha/2}\Omega_*(y)\bigr|
    \lesssim_k \langle y\rangle^{-\min(\alpha_*, 2) - \alpha - k}\log(2 + |y|).
  \end{equation}
  Indeed, split the singular integral for $(-\Delta)^{\alpha/2}\partial_y^k\Omega_*(y)$ into $I_y = [y/2, 3y/2]$ and $\R \setminus I_y$: on $I_y$, subtracting the odd linear term $(y - s)\partial^{k+1}\Omega_*(y)$ bounds the principal-value integral by $O(\sup_{I_y}|\partial^{k+2}\Omega_*|\cdot y^{2-\alpha}) = O(y^{-\alpha_* - \alpha - k})$, and $\partial^k\Omega_*(y)\int_{\R\setminus I_y}|y - s|^{-1-\alpha}\,ds = O(y^{-\alpha_* - \alpha - k})$. For the remaining integral $-\int_{\R\setminus I_y}\partial^k\Omega_*(s)|y-s|^{-1-\alpha}\,ds$, insert $1 - \chi_y$ with $\chi_y \in C_c^\infty([y/4, 2y])$ equal to $1$ on $I_y$: the collar $[y/4, y/2] \cup [3y/2, 2y]$ contributes $O(y^{-\alpha_* - \alpha - k})$, and integrating by parts $k$ times on $\R \setminus [y/4, 2y]$ leaves cutoff terms of size $O(y^{-\alpha_* - \alpha - k})$ plus $\int_{\R}(1 - \chi_y(s))\Omega_*(s)\partial_s^k(|y - s|^{-1-\alpha})\,ds$. On $|s| \le y/4$, pairing $\pm s$ by oddness of $\Omega_*$ gains a factor $|s|/y$, giving $O\bigl(y^{-2-\alpha-k}\int_0^{y/4} s|\Omega_*(s)|\,ds\bigr) = O\bigl(y^{-\min(\alpha_*, 2) - \alpha - k}\log(2 + y)\bigr)$ (note the dipole floor $y^{-2-\alpha-k}$ when $\alpha_* \ge 2$ or $c_l = 0$); on $[-2y, -y/4]$ and $\{|s| \ge 2y\}$, the contribution is $O(y^{-\alpha_* - \alpha - k})$. This proves \eqref{eq:frac_Om_decay}. Finally, check $L^2(W_j')$ integrability: for $k = 0$, if $\alpha_* \le 2$ then $\beta_0' - \alpha_* \le -\frac{1}{4}\alpha_* - \frac{3}{8} < -\frac{1}{2}$, while if $\alpha_* > 2$ then $\beta_0' - 2 \le \frac{3}{8} - 2 = -\frac{13}{8} < -\frac{1}{2}$; for $k \in \{1, 4\}$, $\beta_1' - \min(\alpha_*, 2) - k < \frac{1}{2} - \frac{1}{2} - 1 = -1 < -\frac{1}{2}$. Hence all three norms are finite.
\end{proof}

\subsection{Linear uniform-in-$M$ energy inequalities and weighted persistence}

\begin{proposition}[Linear Uniform-in-$M$ Energy Inequalities and Strong Weighted Continuity]\label{prop:energies}
  Define
  \[
    \delta_0^{\infty} := \frac{1}{2}\Bigl(1 - \Bigl(\frac{1}{2} + \beta_0\Bigr)c_l\Bigr) > 0,
    \qquad
    \delta_1^{\infty} := \frac{1}{2}\Bigl(1 + \Bigl(\frac{1}{2} - \beta_1\Bigr)c_l\Bigr) \ge \frac{1}{2} > 0,
  \]
  and let $\delta_4 > 0$ be as in Lemma~\ref{lem:rho}. There exist constants $C_0, C_1, C_4 > 0$, independent of $M \ge 1$, $\tau$, $\nu$, and $\eta$, such that for every classical solution $\omega \in C([0, T_{\max}); H^6_{\mathrm{odd}}(\R))$ of \eqref{eq:dgclm} and every $M \ge 1$, the energies $E_{0, M}, E_{1, M}, E_{4, M}$ satisfy the integral inequalities corresponding to
  \begin{align}
    \frac{1}{2}\frac{d}{d\tau} E_{0, M} + \frac{\delta_0^{\infty}}{2} E_{0, M}
      &\le C_0\norm{\eta}_{H^2}^2 + C_0\norm{\eta}_{H^2} E_{0, M}
         + C_0\,\nu e^{-\kappa\tau}\bigl(E_{0, M} + E_{0, M}^{1/2}\bigr), \label{eq:E0_ineq}\\
    \frac{1}{2}\frac{d}{d\tau} E_{1, M} + \frac{\delta_1^{\infty}}{2} E_{1, M}
      &\le C_1\norm{\eta}_{H^2}^2 + C_1\norm{\eta}_{H^2} E_{1, M}
         + C_1\,\nu e^{-\kappa\tau}\bigl(E_{1, M} + E_{1, M}^{1/2}\bigr), \label{eq:E1_ineq}\\
    \frac{1}{2}\frac{d}{d\tau} E_{4, M} + \frac{\delta_4}{2} E_{4, M}
      &\le C_4\norm{\eta}_{H^2}^2 + C_4\bigl(\norm{\eta}_{H^2} + \norm{\eta}_{H^2}^{3/4} E_{1, M}^{1/8}\bigr)\bigl(E_{1, M} + E_{4, M}\bigr) \nonumber\\
      &\quad + C_4\,\nu e^{-\kappa\tau}\bigl(E_{4, M} + E_{4, M}^{1/2}\bigr). \label{eq:E4_ineq}
  \end{align}
  The same inequalities hold with $(\beta_0, \beta_1, \delta_0^{\infty}, \delta_1^{\infty})$ replaced by the primed exponents $(\beta_0', \beta_1', \delta_0'^{\infty}, \delta_1'^{\infty})$ from \eqref{eq:beta_prime_def}, where $\delta_0'^{\infty} = \frac{1}{2}(1 - (\frac{1}{2} + \beta_0')c_l) > 0$ and $\delta_1'^{\infty} \ge \frac{1}{2} > 0$.

  Consequently, whenever $\eta(\tau_0)$ has finite initial primed weighted norms (in particular for any $\Omega_0 \in C_{c,\mathrm{odd}}^\infty(\R)$), the map
  \[
    \tau \mapsto \bigl(W_0^{1/2}\eta(\tau),\; W_1^{1/2}\eta_y(\tau),\; W_1^{1/2}\partial_y^4\eta(\tau)\bigr)
  \]
  belongs to $C\bigl([\tau_0, \tau_{\max}); L^2(\R)^3\bigr)$ (in particular $E_0, E_1, E_4$ are finite and continuous on $[\tau_0, \tau_{\max})$) and satisfies \eqref{eq:E0_ineq}--\eqref{eq:E4_ineq} in integral form on every compact subinterval $[\tau_1, \tau_2] \subset [\tau_0, \tau_{\max})$ for every $M \in [1, \infty]$.
\end{proposition}

\begin{proof}
  Since $0 \le \frac{w_{\beta, M}'(y)}{w_{\beta, M}(y)} = \frac{2\beta y(1 - M^{-2})}{(1+y^2)(1+M^{-2}y^2)} \le \frac{2\beta y}{1+y^2}$ for $y \ge 0$ and $c_*(y) \ge 0$ on $[0, \infty)$, the saturating transport-damping coefficient satisfies $D^{(m)}_{\rho, \beta, M}(y) \ge D^{(m)}_{\rho, \beta}(y)$ everywhere on $\R$ for every $M \ge 1$.

  To justify differentiating $E_{k, M}$ rigorously for a classical solution $\omega \in C([0, T_{\max}); H^6_{\mathrm{odd}}(\R))$ (so $\eta \in C([\tau_0, \tau_{\max}); H^6_{\mathrm{odd}}(\R))$) without assuming spatial decay of $\partial_y^5\eta$, fix a smooth even cutoff $\psi \in C_c^\infty([-2, 2])$ with $\psi \equiv 1$ on $[-1, 1]$ and set $\psi_L(y) := \psi(y/L)$ ($L \ge 1$). For finite $L, M$ and $k \in \{0, 1, 4\}$, testing $\partial_y^k$\eqref{eq:eta_pde} against $\psi_L^2 W_{j, M}\partial_y^k\eta$ and integrating on $[\tau_0, \tau]$ is justified pointwise since $c_*$ is bounded on $[-2L, 2L]$ and $\partial_y^{k+1}\eta, (-\Delta)^{\alpha/2}\partial_y^k\eta \in L^2(\R)$ (as $k + 2 \le 6$). Integrating the transport terms by parts yields cutoff errors with factors $c_*(y)\psi_L(y)\psi_L'(y)$ and $a U[\eta](y)\psi_L(y)\psi_L'(y)$. Because
  \[
    |c_*(y)\psi_L'(y)| \lesssim \mathbf{1}_{L \le |y| \le 2L},
    \qquad
    |U[\eta](y)\psi_L'(y)| \lesssim L^{-1/2}\norm{\eta}_{L^2}\mathbf{1}_{L \le |y| \le 2L},
  \]
  and $W_{j, M} \in L^\infty(\R)$, sending $L \to \infty$ by dominated convergence yields the exact integral energy identity for $E_{k, M}(\tau) - E_{k, M}(\tau_0)$ with zero cutoff error. We now estimate the integrands uniformly in $M \ge 1$:

  \begin{enumerate}
    \item \emph{Proof of \eqref{eq:E4_ineq}:}
    \begin{itemize}
      \item \emph{Local transport and damping:} Expanding $\partial_y^4\bigl(c_*\eta_y + (1 - \Hilb(\Omega_*))\eta\bigr) = c_*\partial_y^5\eta + (1 - \Hilb(\Omega_*) + 4 c_*')\partial_y^4\eta + \sum_{j=1}^4 b_j\partial_y^{4-j}\eta$, integration by parts on the first two terms yields $\ge \delta_4 E_{4, M}$ by Lemma~\ref{lem:rho}. Because $c_*^{(r+1)} = a\partial_y^r\Hilb(\Omega_*)$ for $r \ge 1$, every lower-order Leibniz coefficient $b_j$ ($1 \le j \le 4$) is a linear combination of $\partial_y^j\Hilb(\Omega_*)$, so $|b_j(y)| \lesssim \langle y\rangle^{-\min(\alpha_*, 2) - j}\log(2 + |y|)$ and therefore $W_{1, M}^{1/2}|b_j| \le W_1^{1/2}|b_j| \in L^\infty(\R)$ (since $\beta_1 < \frac{1}{2} < \min(\alpha_*, 2)$). For $j \in \{2, 3, 4\}$, this contributes $\le \frac{\delta_4}{12} E_{4, M} + C\norm{\eta}_{H^2}^2$. For $j = 1$, standard unweighted interpolation $\norm{\partial_y^3\eta}_{L^2} \le \norm{\eta}_{H^2}^{1/2}\norm{\partial_y^4\eta}_{L^2}^{1/2} \lesssim \norm{\eta}_{H^2}^{1/2} E_{4, M}^{1/4}$ gives $|\ip{b_1\partial_y^3\eta}{W_{1, M}\partial_y^4\eta}| \le \frac{\delta_4}{12} E_{4, M} + C\norm{\eta}_{H^2}^2$.
      \item \emph{Top nonlocal term $-\ip{\Omega_*\Hilb(\partial_y^4\eta)}{W_{1, M}\partial_y^4\eta}$:} Split $\Omega_* = \chi_R\Omega_* + (1 - \chi_R)\Omega_*$. By Lemma~\ref{lem:A2_unif}, the tail piece is bounded by $\sup_{|y| \ge R}|\Omega_*(y)|\, C_{A_2} E_{4, M} \le \frac{\delta_4}{12} E_{4, M}$ for fixed large $R$ independent of $M$. On $[-2R, 2R]$, $g_{R, M} := \chi_R\Omega_* W_{1, M} \in C_c^\infty(\R)$ has uniformly bounded $H^5$ norm in $M \ge 1$, so skew-adjointness of $\Hilb$ and Lemma~\ref{lem:comm} ($m = 4$) give
      \[
        \left|\frac{1}{2}\ip{[g_{R, M}, \Hilb]\partial_y^4\eta}{\partial_y^4\eta}\right|
        \le C(R)\norm{\eta}_{L^2}\norm{\partial_y^4\eta}_{L^2}
        \le \frac{\delta_4}{12} E_{4, M} + C'(R)\norm{\eta}_{L^2}^2.
      \]
      \item \emph{Lower nonlocal terms:} The terms $(\partial_y^j\Omega_*)\Hilb(\partial_y^{4-j}\eta)$ ($1 \le j \le 4$) and $a\partial_y^4(\Omega_*' U[\eta]) = a(\partial_y^5\Omega_*)U[\eta] + \sum_{j=1}^4 a\binom{4}{j}(\partial_y^{5-j}\Omega_*)\Hilb(\partial_y^{j-1}\eta)$ involve $\partial_y^3\eta$ only with coefficient $O(|\Omega_*'|)$ (bounded via $\norm{W_1^{1/2}\Omega_*'}_{L^\infty}\norm{\partial_y^3\eta}_{L^2} \lesssim \norm{\eta}_{H^2}^{1/2} E_{4, M}^{1/4}$), and all other terms have $L^2(W_{1, M})$-norm $\lesssim \norm{\eta}_{H^2}$ (noting $|U[\eta](y)| \le |y|^{1/2}\norm{\eta}_{L^2}$ and $W_1^{1/2}|y|^{1/2}|\partial_y^5\Omega_*| \in L^2(\R)$). Total contribution is $\le \frac{\delta_4}{12} E_{4, M} + C\norm{\eta}_{H^2}^2$.
      \item \emph{Dissipation and viscous forcing:} Bounded uniformly in $M \ge 1$ by Lemma~\ref{lem:frac_comm} and Lemma~\ref{lem:vel_nl}(4) (since $W_{1, M} \le W_1$).
      \item \emph{Nonlinear terms:} Expand
      \begin{align*}
        \partial_y^4\mathcal{N}_a(\eta)
        &= -a U[\eta]\partial_y^5\eta + (1 - 4a)\Hilb(\eta)\partial_y^4\eta + (4 - 6a)\Hilb(\eta_y)\partial_y^3\eta \\
        &\quad + (6 - 4a)\Hilb(\eta_{yy})\partial_y^2\eta + (4 - a)\Hilb(\partial_y^3\eta)\eta_y + \eta\Hilb(\partial_y^4\eta).
      \end{align*}
      Integrating $-a U[\eta]\partial_y^5\eta$ by parts and applying Lemma~\ref{lem:vel_nl}(1) gives
      \[
        \left|\ip{-a U[\eta]\partial_y^5\eta}{W_{1, M}\partial_y^4\eta}\right|
        \le \frac{|a|}{2}\left(\norm{\Hilb(\eta)}_{L^\infty} + \norm{U[\eta]\frac{W_{1, M}'}{W_{1, M}}}_{L^\infty}\right) E_{4, M}
        \le C|a|\norm{\eta}_{H^1} E_{4, M}.
      \]
      The terms $(1 - 4a)\Hilb(\eta)\partial_y^4\eta$ and $\eta\Hilb(\partial_y^4\eta)$ are bounded by $C(1 + |a|)\norm{\eta}_{H^1} E_{4, M}$ via $H^1 \hookrightarrow L^\infty$ and Lemma~\ref{lem:A2_unif}. The terms $(4 - 6a)\Hilb(\eta_y)\partial_y^3\eta$ and $(4 - a)\Hilb(\partial_y^3\eta)\eta_y$ are bounded via $\norm{\Hilb(\eta_y)}_{L^\infty} + \norm{\eta_y}_{L^\infty} \lesssim \norm{\eta}_{H^2}$, Lemma~\ref{lem:A2_unif}, and Lemma~\ref{lem:vel_nl}(2) by $C(1 + |a|)\norm{\eta}_{H^2}(E_{1, M} + E_{4, M})$. Finally, for the middle term $(6 - 4a)\Hilb(\eta_{yy})\partial_y^2\eta$, the unweighted Gagliardo--Nirenberg bound $\norm{\eta_{yy}}_{L^\infty} \lesssim \norm{\eta_{yy}}_{L^2}^{3/4}\norm{\partial_y^4\eta}_{L^2}^{1/4} \lesssim \norm{\eta}_{H^2}^{3/4} E_{4, M}^{1/8}$ (since $W_{1, M} \ge c_\rho > 0$) combined with Lemma~\ref{lem:A2_unif} and Lemma~\ref{lem:vel_nl}(2) ($A_2 \lesssim E_{1, M}^{1/3} E_{4, M}^{1/6} + E_{1, M}^{1/2}$) yields
      \begin{align*}
        \left|\ip{\Hilb(\eta_{yy})\eta_{yy}}{W_{1, M}\partial_y^4\eta}\right|
        &\lesssim \norm{\eta}_{H^2}^{3/4} E_{4, M}^{1/8}\bigl(E_{1, M}^{1/3} E_{4, M}^{1/6} + E_{1, M}^{1/2}\bigr) E_{4, M}^{1/2} \\
        &= \norm{\eta}_{H^2}^{3/4} E_{1, M}^{1/8}\bigl(E_{1, M}^{5/24} E_{4, M}^{19/24} + E_{1, M}^{3/8} E_{4, M}^{5/8}\bigr) \\
        &\le 2\norm{\eta}_{H^2}^{3/4} E_{1, M}^{1/8}\bigl(E_{1, M} + E_{4, M}\bigr).
      \end{align*}
    \end{itemize}
    Total damping expenditure is $\frac{5}{12}\delta_4 < \frac{1}{2}\delta_4$, leaving $\frac{\delta_4}{2} E_{4, M}$ on the left and yielding \eqref{eq:E4_ineq}.

    \item \emph{Proof of \eqref{eq:E0_ineq} and \eqref{eq:E1_ineq} (explicit handling of negative near-origin damping):}
    Unlike $D^{(4)}_{\rho, \beta_1}$, the local damping coefficients $D^{(0)}_{\rho, \beta_0}(y)$ and $D^{(1)}_{\rho, \beta_1}(y)$ are negative near $y = 0$ (namely $-\frac{3}{2}c_*'(0)$ and $-\frac{1}{2}c_*'(0)$ at $y = 0$), while approaching $2\delta_0^{\infty} > 0$ and $2\delta_1^{\infty} \ge 1$ as $|y| \to \infty$. Thus there exists $R_* \ge 1$ (independent of $M$) such that $D^{(j)}_{\rho, \beta_j, M}(y) \ge D^{(j)}_{\rho, \beta_j}(y) \ge \delta_j^{\infty}$ for all $|y| \ge R_*$ and $j \in \{0, 1\}$. On the compact region $|y| \le R_*$, $W_{j, M}(y) \le W_j(y) \le C(R_*)$, so the positive deficit $\bigl(\delta_j^{\infty} - D^{(j)}_{\rho, \beta_j}(y)\bigr)_+$ is supported in $[-R_*, R_*]$ and contributes at most $C(R_*)\norm{\eta}_{H^2}^2$, yielding
    \[
      \int_{\R} D^{(j)}_{\rho, \beta_j, M}(y)\, W_{j, M}(y)\,(\partial_y^j\eta)^2\,dy
      \ge \delta_j^{\infty} E_{j, M} - C(R_*)\norm{\eta}_{H^2}^2 \qquad (j \in \{0, 1\}).
    \]
    For the nonlocal term $-\ip{\Omega_*\Hilb(\partial_y^j\eta)}{W_{j, M}\partial_y^j\eta}$, splitting $\Omega_* = \chi_R\Omega_* + (1 - \chi_R)\Omega_*$ bounds the tail by $\frac{\delta_j^{\infty}}{4} E_{j, M}$ (by Lemma~\ref{lem:A2_unif} for fixed large $R$) and the compactly supported bulk directly by $C(R)\norm{\eta}_{H^2}^2$ (since $j \le 1$, no commutator is even required). The remaining linear terms ($a\Omega_*' U[\eta]$ for $j = 0$, and $-\Hilb(\Omega_*)'\eta$, $(a - 1)\Omega_*'\Hilb(\eta)$, $a\Omega_*'' U[\eta]$ for $j = 1$) all have $L^2(W_{j, M})$-norm $\le C\norm{\eta}_{H^2}$ (since $W_1^{1/2}|\Hilb(\Omega_*)'| \in L^\infty(\R)$, $W_1^{1/2}|y|^{1/2}|\Omega_*''| \in L^2(\R)$, and $W_0^{1/2}|y|^{1/2}|\Omega_*'| \in L^2(\R)$), contributing $\le \frac{\delta_j^{\infty}}{4} E_{j, M} + C\norm{\eta}_{H^2}^2$. For the nonlinear terms $\mathcal{N}_a(\eta) = \eta\Hilb(\eta) - a U[\eta]\eta_y$ and $\partial_y\mathcal{N}_a(\eta) = -a U[\eta]\eta_{yy} + (1 - a)\Hilb(\eta)\eta_y + \eta\Hilb(\eta_y)$, integrating $-a U[\eta]\partial_y^{j+1}\eta$ by parts and applying Lemma~\ref{lem:vel_nl}(1), $H^1 \hookrightarrow L^\infty$, and Lemma~\ref{lem:A2_unif} bounds every term by $C(1 + |a|)\norm{\eta}_{H^1} E_{j, M}$. Dissipation and viscous forcing are bounded by Lemmas~\ref{lem:frac_comm} and~\ref{lem:vel_nl}(4), proving \eqref{eq:E0_ineq}--\eqref{eq:E1_ineq}.

    \item \emph{Sequential linear Gr\"onwall persistence and strong weighted $L^2$ continuity:}
    On any compact interval $[\tau_0, \tau_1] \subset [\tau_0, \tau_{\max})$, $H_2(\tau_1) := \sup_{\tau \in [\tau_0, \tau_1]}\norm{\eta(\tau)}_{H^2} < \infty$. Using $E_{k, M}^{1/2} \le 1 + E_{k, M}$ in \eqref{eq:E0_ineq} and \eqref{eq:E1_ineq} gives strictly linear integral Gr\"onwall inequalities for $E_{0, M}$ and $E_{1, M}$ with growth rates independent of $M \ge 1$, yielding $\sup_{M \ge 1}\sup_{\tau \in [\tau_0, \tau_1]}(E_{0, M}(\tau) + E_{1, M}(\tau)) \le B_1(\tau_1) < \infty$. Plugging this $M$-independent bound on $E_{1, M}$ into the coefficient $\norm{\eta}_{H^2}^{3/4} E_{1, M}^{1/8}$ of \eqref{eq:E4_ineq} turns \eqref{eq:E4_ineq} into a strictly linear integral Gr\"onwall inequality for $E_{4, M}$ with growth rate independent of $M \ge 1$, yielding $\sup_{M \ge 1}\sup_{\tau \in [\tau_0, \tau_1]} E_{4, M}(\tau) < \infty$. Monotone convergence as $M \to \infty$ gives $E_k(\tau) < \infty$ and the integral form of \eqref{eq:E0_ineq}--\eqref{eq:E4_ineq} at $M = \infty$. Repeating the identical argument with $(\beta_0', \beta_1')$ gives $\sup_{\tau \in [\tau_0, \tau_1]} E_k'(\tau) < \infty$, hence uniform tail decay
    \[
      \sup_{\tau \in [\tau_0, \tau_1]} \int_{|y| \ge R_1} W_j(y)\,|\partial_y^k\eta(y, \tau)|^2\,dy
      \lesssim R_1^{-2(\beta_j' - \beta_j)} \to 0 \qquad \text{as } R_1 \to \infty.
    \]
    Combined with $\eta \in C([\tau_0, \tau_1]; H^6_{\mathrm{odd}}(\R))$ (which gives strong $L^2$ continuity on every compact set $[-R_1, R_1]$), this proves strong continuity of $\tau \mapsto (W_0^{1/2}\eta(\tau), W_1^{1/2}\eta_y(\tau), W_1^{1/2}\partial_y^4\eta(\tau))$ in $L^2(\R)^3$.
  \end{enumerate}
\end{proof}

\section{Self-Contained Local Well-Posedness, Brouwer Shooting, and Proofs of Main Results}\label{sec:shooting}

\subsection{Weighted local well-posedness, vanishing-viscosity convergence, and continuous dependence}

To control the algebraically growing velocity $U[\omega](x) = \int_0^x \Hilb(\omega)(s)\,ds = O(|x|^{1/2}\norm{\omega}_{L^2})$ in both uniqueness and approximation arguments without imposing any unproved decay on general $H^6$ solutions, we work on the natural weighted space
\[
  \mathcal{Y}_6 := \left\{\omega \in H^6_{\mathrm{odd}}(\R) : \sum_{m=0}^5 \norm{\langle x\rangle^{1/2}\partial_x^m\omega}_{L^2(\R)} < \infty\right\},
\]
which contains $C_{c,\mathrm{odd}}^\infty(\R)$.

\begin{lemma}[Weighted Local Well-Posedness, Vanishing-Viscosity Limit, and Continuous Dependence]\label{lem:lwp}
  Fix $a \in \R$, $\alpha \in (0, 2]$, and $\nu \ge 0$.
  \begin{enumerate}
    \item \emph{Local well-posedness and continuation in $\mathcal{Y}_6$:} For every $\omega_0 \in \mathcal{Y}_6$, equation~\eqref{eq:dgclm} admits a unique maximal classical solution
    \[
      \omega \in C\bigl([0, T_{\max}); H^6_{\mathrm{odd}}(\R)\bigr) \cap L^\infty_{\mathrm{loc}}\bigl([0, T_{\max}); \mathcal{Y}_6\bigr)
    \]
    with blow-up criterion $\int_0^{T_{\max}} \norm{\omega(\cdot, t)}_{H^2(\R)}\,dt = \infty$ whenever $T_{\max} < \infty$.
    \item \emph{Lifespan openness and $H^4$ continuous dependence:} Let $\omega_0 \in \mathcal{Y}_6$ and $T_1 \in (0, T_{\max})$. There exist $\delta_1 > 0$ and $B_6 < \infty$ such that every $\widetilde{\omega}_0 \in \mathcal{Y}_6$ with $\norm{\widetilde{\omega}_0 - \omega_0}_{H^6} < \delta_1$ has maximal lifespan $\widetilde{T}_{\max} > T_1$, satisfies $\sup_{t \in [0, T_1]} \norm{\widetilde{\omega}(\cdot, t)}_{H^6} \le B_6$, and obeys $\sup_{t \in [0, T_1]} \norm{\widetilde{\omega}(\cdot, t) - \omega(\cdot, t)}_{H^4(\R)} \to 0$ as $\norm{\widetilde{\omega}_0 - \omega_0}_{H^6} \to 0$.
    \item \emph{Vanishing-viscosity ($\varepsilon\partial_{xx}$) convergence:} For $\omega_0 \in \mathcal{Y}_6$ and any $T_1 \in (0, T_{\max})$, the $\varepsilon\partial_{xx}$-regularized equation
    \[
      \partial_t\omega^\varepsilon + a U[\omega^\varepsilon]\partial_x\omega^\varepsilon = \Hilb(\omega^\varepsilon)\omega^\varepsilon - \nu(-\Delta)^{\alpha/2}\omega^\varepsilon + \varepsilon\partial_{xx}\omega^\varepsilon,
      \qquad \omega^\varepsilon(\cdot, 0) = \omega_0,
    \]
    admits a unique solution $\omega^\varepsilon \in C([0, T_1]; H^6_{\mathrm{odd}}(\R)) \cap L^\infty([0, T_1]; \mathcal{Y}_6)$ for all sufficiently small $\varepsilon > 0$, satisfying $\sup_{t \in [0, T_1]}\norm{\omega^\varepsilon(\cdot, t) - \omega(\cdot, t)}_{H^4(\R)} \to 0$ as $\varepsilon \to 0^+$.
    \item \emph{Maximum principle, nonnegativity, and $H^5$ vanishing-viscosity convergence at $a = -1$:} When $a = -1$ and $\omega_0 \in C_{c,\mathrm{odd}}^\infty(\R)$, let $\theta_0(x) := -\int_x^\infty \omega_0(s)\,ds \in C_{c,\mathrm{even}}^\infty(\R)$. Then \eqref{eq:fccf} admits a unique maximal classical solution $\theta \in C([0, T_{\max}); H^7_{\mathrm{even}}(\R))$ on the \emph{same} maximal interval $[0, T_{\max})$, satisfying $\theta_x = \omega$ and $\theta(x, t) = -\int_x^\infty \omega(s, t)\,ds$ (as an improper integral). If $\theta_0(x) \ge 0$ for all $x \in \R$, then $0 \le \theta(x, t) \le \norm{\theta_0}_{L^\infty(\R)}$ on $\R \times [0, T_{\max})$. Moreover, for every $T_1 \in (0, T_{\max})$ and all sufficiently small $\varepsilon > 0$, the regularized equation $\partial_t\theta^\varepsilon - \Hilb(\theta^\varepsilon)\theta_x^\varepsilon + \nu(-\Delta)^{\alpha/2}\theta^\varepsilon = \varepsilon\theta_{xx}^\varepsilon$ with $\theta^\varepsilon(\cdot, 0) = \theta_0$ admits a unique solution $\theta^\varepsilon \in C([0, T_1]; H^7_{\mathrm{even}}(\R))$ with $\theta^\varepsilon_x = \omega^\varepsilon$ and $\sup_{t \in [0, T_1]}\norm{\theta^\varepsilon(\cdot, t) - \theta(\cdot, t)}_{H^5(\R)} \to 0$ as $\varepsilon \to 0^+$.
  \end{enumerate}
\end{lemma}

\begin{proof}
  \textbf{Step 1: Spatially cut-off parabolic regularization and uniform $H^6$ + weighted $H^5$ bounds.}
  Fix an even cutoff $\psi \in C_c^\infty([-2, 2])$ with $0 \le \psi \le 1$, $\psi \equiv 1$ on $[-1, 1]$, and $\psi_{R_a}(x) := \psi(x/R_a)$ ($R_a \ge 1$). For $R_a \ge 1$ and $\varepsilon \in (0, 1]$, consider the spatially cut-off parabolic regularization
  \begin{equation}\label{eq:reg_pde}
    \partial_t \omega + a\psi_{R_a}(x)\, U[\omega]\partial_x\omega = \Hilb(\omega)\omega - \nu(-\Delta)^{\alpha/2}\omega + \varepsilon\partial_{xx}\omega,
    \qquad \omega(\cdot, 0) = \omega_0 \in \mathcal{Y}_6.
  \end{equation}
  For fixed $R_a \ge 1$ and $\varepsilon > 0$, $\psi_{R_a}(x)U[\omega](x)$ is smooth and compactly supported with $\norm{\psi_{R_a} U[\omega]}_{H^6} \lesssim_{R_a} \norm{\omega}_{H^6}$, so the nonlinear term is locally Lipschitz from $H^6_{\mathrm{odd}}(\R)$ into $H^5_{\mathrm{odd}}(\R)$, and the analytic heat semigroup $e^{t(\varepsilon\partial_{xx} - \nu(-\Delta)^{\alpha/2})}$ yields by standard Picard iteration a unique maximal smooth solution $\omega^{R_a, \varepsilon} \in C([0, T_{\max}^{R_a, \varepsilon}); H^6_{\mathrm{odd}}(\R)) \cap C^\infty((0, T_{\max}^{R_a, \varepsilon}); H^\infty_{\mathrm{odd}}(\R))$.

  We derive a priori bounds uniform in $R_a \ge 1$ and $\varepsilon \in (0, 1]$. For $k \in \{0, 6\}$, test $\partial_x^k$\eqref{eq:reg_pde} against $\partial_x^k\omega$: both dissipation terms are nonnegative ($\ge 0$); integrating the top transport term by parts gives
  \[
    \left|\ip{a\psi_{R_a} U[\omega]\partial_x^{k+1}\omega}{\partial_x^k\omega}_{L^2}\right|
    = \frac{|a|}{2}\left|\ip{\bigl(\psi_{R_a}' U[\omega] + \psi_{R_a}\Hilb(\omega)\bigr)\partial_x^k\omega}{\partial_x^k\omega}_{L^2}\right|
    \le C|a|\norm{\omega}_{H^1}\norm{\omega}_{H^6}^2,
  \]
  because $|\psi_{R_a}'(x) U[\omega](x)| \lesssim R_a^{-1}|x|^{1/2}\mathbf{1}_{R_a \le |x| \le 2R_a}\norm{\omega}_{L^2} \lesssim R_a^{-1/2}\norm{\omega}_{L^2} \le \norm{\omega}_{L^2}$ uniformly in $R_a \ge 1$; every lower-order transport Leibniz term $\partial_x^j(\psi_{R_a} U[\omega])\partial_x^{k+1-j}\omega$ ($k = 6$, $1 \le j \le 6$) expands into the leading term $\psi_{R_a}\partial_x^{j-1}\Hilb(\omega)\partial_x^{7-j}\omega$ of total derivative order $6$ plus cutoff-derivative terms $\psi_{R_a}^{(r)} U[\omega]\partial_x^{7-j}\omega$ (bounded by $R_a^{1/2-r}\norm{\omega}_{L^2}\norm{\omega}_{H^6} \le \norm{\omega}_{H^2}\norm{\omega}_{H^6}$) and $\psi_{R_a}^{(r)}\partial_x^{j-1-r}\Hilb(\omega)\partial_x^{7-j}\omega$ ($r \ge 1$, total derivative order $\le 5$), so both the transport Leibniz terms and the stretching Leibniz terms $\partial_x^j\Hilb(\omega)\partial_x^{6-j}\omega$ ($0 \le j \le 6$) have $L^2$-norm bounded uniformly in $R_a \ge 1$ by $C\norm{\omega}_{H^2}\norm{\omega}_{H^6}$ via $L^2$-unitarity of $\Hilb$ and elementary 1D Gagliardo--Nirenberg interpolation (directly via $H^1 \hookrightarrow L^\infty$ when one factor has order $\le 1$; via $\norm{\partial_x^2 f}_{L^\infty}\norm{\partial_x^4 g}_{L^2} \lesssim \norm{\omega}_{H^2}^{11/8}\norm{\omega}_{H^6}^{5/8} \le \norm{\omega}_{H^2}\norm{\omega}_{H^6}$ for orders $(2, 4)$ and $(4, 2)$; and via $\norm{\partial_x^3\Hilb(\omega)}_{L^4}\norm{\partial_x^3\omega}_{L^4} \lesssim \norm{\omega}_{H^2}^{11/8}\norm{\omega}_{H^6}^{5/8}$ for orders $(3, 3)$). Hence, with $C_* > 0$ independent of $R_a \ge 1$ and $\varepsilon \in (0, 1]$,
  \begin{equation}\label{eq:H6_apriori}
    \frac{1}{2}\frac{d}{dt}\norm{\omega}_{H^6}^2
    + \nu\norm{(-\Delta)^{\alpha/4}\omega}_{H^6}^2
    + \varepsilon\norm{\partial_x\omega}_{H^6}^2
    \le C_*(1 + |a|)\norm{\omega}_{H^2}\norm{\omega}_{H^6}^2.
  \end{equation}
  In particular, there is a uniform existence time $T_0 = \bigl(4 C_*(1 + |a|)(\norm{\omega_0}_{H^6} + 1)\bigr)^{-1} > 0$ on which $\sup_{t \in [0, T_0]}\norm{\omega^{R_a, \varepsilon}(t)}_{H^6} \le 2\norm{\omega_0}_{H^6}$ for all $R_a \ge 1$ and $\varepsilon \in (0, 1]$.

  Next, on any interval $[0, T_1]$ where $H_6 := \sup_{t \in [0, T_1]}\norm{\omega(t)}_{H^6} < \infty$ (uniformly in $R_a, \varepsilon$), we establish $\langle x\rangle^{1/2}$-weighted $H^5$ persistence uniformly in $R_a \ge 1$ and $\varepsilon \in (0, 1]$ using the saturating weights $w_{\beta, M}(x) = \bigl(\frac{1+x^2}{1+M^{-2}x^2}\bigr)^\beta$ ($M \ge 1$, $\tilde{\rho} \equiv 1$):
  \begin{itemize}
    \item \emph{Step A ($\beta = \frac{1}{4}$):} For each $k \in \{0, \dots, 5\}$, test $\partial_x^k$\eqref{eq:reg_pde} against $w_{1/4, M}\partial_x^k\omega$ (valid because $\partial_x^k\omega \in H^1(\R)$ and both $-\nu(-\Delta)^{\alpha/2}$ and $\varepsilon\partial_{xx}$ are evaluated in quadratic form via Lemma~\ref{lem:frac_comm}, which applies to all $f \in H^1(\R)$ including $k = 5$). By Lemma~\ref{lem:vel_nl}(1) and $|\psi_{R_a}' U[\omega]| \lesssim \norm{\omega}_{L^2}$, the transport terms give $\le C|a| H_6 \sum_{r=0}^k \norm{w_{1/4, M}^{1/2}\partial_x^r\omega}_{L^2}^2$; both dissipation forms $\nu\mathcal{Q}_{\alpha, M}(\partial_x^k\omega) + \varepsilon\mathcal{Q}_{2, M}(\partial_x^k\omega)$ are bounded below by $-C(\nu + 1)\norm{w_{1/4, M}^{1/2}\partial_x^k\omega}_{L^2}^2$ uniformly in $M \ge 1, \varepsilon \in (0, 1]$ by Lemma~\ref{lem:frac_comm} ($\beta = \frac{1}{4}$); and every stretching term $\partial_x^j\Hilb(\omega)\partial_x^{k-j}\omega$ has $L^2(w_{1/4, M})$-norm $\le C H_6 \sum_{r=0}^k \norm{w_{1/4, M}^{1/2}\partial_x^r\omega}_{L^2}$ (using Lemma~\ref{lem:A2_unif} at $\beta = \frac{1}{4}$ when $j = k$, and $H^1 \hookrightarrow L^\infty$ when $j < k$). Linear Gr\"onwall and $M \to \infty$ give $\sup_{t \in [0, T_1]}\sum_{k=0}^5 \norm{\langle x\rangle^{1/4}\partial_x^k\omega(t)}_{L^2} \le C_A(H_6, T_1, \omega_0) < \infty$, and by 1D Sobolev embedding $\sup_{t \in [0, T_1]}\norm{\langle x\rangle^{1/4}\omega(t)}_{L^\infty} \le C_A'$.
    \item \emph{Step B ($\beta = \frac{1}{2}$):} For each $m \in \{0, \dots, 5\}$, test $\partial_x^m$\eqref{eq:reg_pde} against $w_{1/2, M}\partial_x^m\omega$ (using Lemma~\ref{lem:frac_comm} on $H^1(\R)$ at $\beta = \frac{1}{2}$ for both $\nu(-\Delta)^{\alpha/2}$ and $\varepsilon\partial_{xx}$, valid uniformly in $M \ge 1, \varepsilon \in (0, 1]$). The transport terms are bounded by $C|a| H_6\sum_{r=0}^m \norm{w_{1/2, M}^{1/2}\partial_x^r\omega}_{L^2}^2$. For stretching terms $\partial_x^j\Hilb(\omega)\partial_x^{m-j}\omega$: when $j < m$, $\norm{\partial_x^j\Hilb(\omega)}_{L^\infty} \lesssim H_6$ gives $C H_6\sum_{r=0}^m \norm{w_{1/2, M}^{1/2}\partial_x^r\omega}_{L^2}^2$; when $j = m$, factoring $w_{1/2, M} = w_{1/4, M}^{1/2}\cdot w_{1/4, M}^{1/2}\cdot w_{1/2, M}^{1/2}$ (since $w_{1/4, M} = w_{1/2, M}^{1/2}$) and applying Cauchy--Schwarz with $w_{1/4, M}^{1/2} \le \langle x\rangle^{1/4}$ and Lemma~\ref{lem:A2_unif} at $\beta = \frac{1}{4}$ gives
    \[
      \left|\int_{\R} w_{1/2, M}\,\omega\,\Hilb(\partial_x^m\omega)\,\partial_x^m\omega\,dx\right|
      \le C_{A_2(\frac{1}{4})}\norm{\langle x\rangle^{1/4}\omega}_{L^\infty}\norm{\langle x\rangle^{1/4}\partial_x^m\omega}_{L^2}\norm{w_{1/2, M}^{1/2}\partial_x^m\omega}_{L^2}.
    \]
    By Step~A, the prefactor is bounded uniformly in $t \in [0, T_1]$, $M \ge 1$, $R_a \ge 1$, and $\varepsilon \in (0, 1]$. Linear Gr\"onwall and $M \to \infty$ yield
    \begin{equation}\label{eq:Y6_unif}
      \sup_{t \in [0, T_1]} \sum_{m=0}^5 \norm{\langle x\rangle^{1/2}\partial_x^m\omega^{R_a, \varepsilon}(t)}_{L^2(\R)}
      \le C_B(H_6, T_1, \omega_0) < \infty
    \end{equation}
    uniformly in $R_a \ge 1$ and $\varepsilon \in (0, 1]$.
  \end{itemize}

  \textbf{Step 2: $H^4$ difference estimate, limits $R_a \to \infty$ and $\varepsilon \to 0^+$, weighted Bona--Smith strong $H^6$ continuity, and proof of (1)--(3).}
  Suppose $\widetilde{\omega}$ and $\omega$ solve \eqref{eq:reg_pde} on $[0, T_{\mathrm{boot}}]$ with parameters $(\widetilde{R}_a, \widetilde{\varepsilon})$ and $(R_a, \varepsilon)$ (allowing $R_a = \infty$ with $\psi_\infty \equiv 1$ and $\varepsilon = 0$), with $\sup_{[0, T_{\mathrm{boot}}]}(\norm{\widetilde{\omega}}_{H^6} + \norm{\omega}_{H^6}) \le 2 B_6$ and $\sup_{[0, T_{\mathrm{boot}}]}\sum_{m=1}^5\norm{\langle x\rangle^{1/2}\partial_x^m\omega}_{L^2} \le B_w$. Set $\delta\omega := \widetilde{\omega} - \omega$, $\delta u := U[\delta\omega]$, $d := \psi_{\widetilde{R}_a} - \psi_{R_a}$, and $R_{\min} := \min(\widetilde{R}_a, R_a)$ (with $d \equiv 0$ when $\widetilde{R}_a = R_a = \infty$). Subtracting the two equations and applying $\partial_x^k$ ($k \in \{0, \dots, 4\}$) gives
  \begin{align*}
    \partial_t\partial_x^k\delta\omega
    + a\psi_{\widetilde{R}_a}\widetilde{u}\,\partial_x^{k+1}\delta\omega
    + \nu(-\Delta)^{\alpha/2}\partial_x^k\delta\omega
    - \widetilde{\varepsilon}\,\partial_x^{k+2}\delta\omega
    &= -a\psi_{\widetilde{R}_a}(\delta u)\,\partial_x^{k+1}\omega
       + \mathcal{M}_k \\
    &\quad + (\widetilde{\varepsilon} - \varepsilon)\partial_x^{k+2}\omega
       + \mathcal{R}_k(\widetilde{\omega}, \omega, \delta\omega),
  \end{align*}
  where the pure difference remainder $\mathcal{R}_k$ collects all stretching difference terms and all lower-order Leibniz terms of $-a\partial_x^k(\psi_{\widetilde{R}_a}\widetilde{u}\partial_x\delta\omega + \psi_{\widetilde{R}_a}(\delta u)\partial_x\omega)$ (every term carries a factor of $\delta\omega$ or $\Hilb(\delta\omega)$ and satisfies $\norm{\mathcal{R}_k}_{L^2} \le C(B_6)\norm{\delta\omega}_{H^4}$), while the cutoff-mismatch remainder
  \[
    \mathcal{M}_k := -a\sum_{j=0}^k \binom{k}{j}\partial_x^j\bigl(d\, U[\omega]\bigr)\,\partial_x^{k+1-j}\omega
  \]
  is supported entirely on $\{|x| \ge R_{\min}\}$. For $j = 0$, $|d(x) U[\omega](x)| \le 2\mathbf{1}_{|x| \ge R_{\min}}\langle x\rangle^{1/2}\norm{\omega}_{L^2}$; for $1 \le j \le k$, every term in $\partial_x^j(d\,U[\omega])$ is a product of $d^{(r)}$ with $U[\omega]$ (bounded on $\{|x| \ge R_{\min}\}$ by $R_{\min}^{1/2-r}\norm{\omega}_{L^2} \le 2 B_6$ for $r \ge 1$) or with $\partial_x^s\Hilb(\omega)$ (bounded in $L^\infty$ by $C B_6$). Hence
  \[
    \norm{\mathcal{M}_k}_{L^2}
    \le C(B_6)\sup_{1 \le m \le 5}\norm{\mathbf{1}_{|x| \ge R_{\min}}\langle x\rangle^{1/2}\partial_x^m\omega}_{L^2},
  \]
  while $\norm{\psi_{\widetilde{R}_a}(\delta u)\partial_x^{k+1}\omega}_{L^2} \le B_w\norm{\delta\omega}_{L^2}$ and $\norm{(\widetilde{\varepsilon} - \varepsilon)\partial_x^{k+2}\omega}_{L^2} \le 2 B_6|\widetilde{\varepsilon} - \varepsilon|$. Testing against $\partial_x^k\delta\omega$ (with nonnegative dissipation terms and transport integration by parts $\le C|a| B_6\norm{\delta\omega}_{H^4}^2$) yields
  \begin{equation}\label{eq:H4_diff_general}
    \frac{d}{dt}\norm{\delta\omega}_{H^4}^2
    \le 2 K_1(B_6, B_w)\norm{\delta\omega}_{H^4}^2
        + C(B_6)\Bigl(|\widetilde{\varepsilon} - \varepsilon|
        + \sup_{1 \le m \le 5}\norm{\mathbf{1}_{|x| \ge R_{\min}}\langle x\rangle^{1/2}\partial_x^m\omega}_{L^2}\Bigr)\norm{\delta\omega}_{H^4}.
  \end{equation}

  First fix $\varepsilon \in (0, 1]$ and pass $R_a \to \infty$ on $[0, T_0]$: by weak-$*$ compactness in $L^\infty([0, T_0]; H^6_{\mathrm{odd}}(\R))$ and Arzel\`a--Ascoli in $C([0, T_0]; H^5_{\mathrm{loc}}(\R))$ (since $\partial_t\omega^{R_a, \varepsilon}$ is uniformly bounded in $L^\infty([0, T_0]; H^4_{\mathrm{loc}}(\R))$), a subsequence converges to a limit $\omega^\varepsilon \in L^\infty([0, T_0]; H^6_{\mathrm{odd}}(\R) \cap \mathcal{Y}_6) \cap C([0, T_0]; H^5_{\mathrm{loc}}(\R))$. Because the uniform weighted bound \eqref{eq:Y6_unif} gives uniform tail tightness $\sup_{t \in [0, T_0]}\int_{|x| \ge R} |\omega^{R_a, \varepsilon}(x, t)|^2\,dx \le C_B^2 R^{-1}$, local strong convergence upgrades to global strong convergence in $C([0, T_0]; L^2(\R))$, and hence by $L^2$-unitarity of $\Hilb$ to strong convergence of $\Hilb(\omega^{R_a, \varepsilon})$ and locally uniform convergence of $U[\omega^{R_a, \varepsilon}]$. Thus $\omega^\varepsilon$ solves the un-cutoff $\varepsilon$-regularized equation ($R_a = \infty$) and inherits $\sup_{[0, T_0]}\norm{\omega^\varepsilon}_{H^6} \le 2\norm{\omega_0}_{H^6}$ and \eqref{eq:Y6_unif} by weak lower semicontinuity. Applying \eqref{eq:H4_diff_general} with $\omega = \omega^\varepsilon$ ($R_a = \infty$, $\widetilde{\varepsilon} = \varepsilon$) and dominated convergence in the tail term $\norm{\mathbf{1}_{|x| \ge \widetilde{R}_a}\langle x\rangle^{1/2}\partial_x^m\omega^\varepsilon}_{L^2} \to 0$ yields strong convergence $\omega^{\widetilde{R}_a, \varepsilon} \to \omega^\varepsilon$ in $C([0, T_0]; H^4(\R))$ and uniqueness in $L^\infty([0, T_0]; \mathcal{Y}_6)$. Next, taking $\varepsilon \to 0^+$ along the un-cutoff family $\omega^\varepsilon$ ($R_a = \widetilde{R}_a = \infty$) in \eqref{eq:H4_diff_general} makes $\{\omega^\varepsilon\}_{\varepsilon \in (0, 1]}$ Cauchy in $C([0, T_0]; H^4_{\mathrm{odd}}(\R))$ with rate $O(\varepsilon)$, yielding a unique limit $\omega \in L^\infty([0, T_0]; H^6_{\mathrm{odd}}(\R) \cap \mathcal{Y}_6) \cap C([0, T_0]; H^4_{\mathrm{odd}}(\R))$.

  To establish strong continuity $\omega \in C([0, T_0]; H^6_{\mathrm{odd}}(\R))$ and pass the integral inequality form of \eqref{eq:H6_apriori} with unbounded velocity $U[\omega]$, we carry out a weighted Bona--Smith regularization \cite{BonaSmith1975} directly in $\mathcal{Y}_6$: fix an even $\phi \in C_c^\infty(\R)$ with $0 \le \phi \le 1$ and $\phi \equiv 1$ on $[-1, 1]$, and for $\delta \in (0, 1]$ define $\widehat{\omega_0^\delta}(\xi) := \phi(\delta\xi)\widehat{\omega_0}(\xi)$. Because the convolution kernel of $\phi(\delta D)$ is Schwartz with $L^1$ and first-moment norms uniformly bounded in $\delta \in (0, 1]$, we have $\norm{\omega_0^\delta}_{H^6} \le \norm{\omega_0}_{H^6}$, $\norm{\omega_0^\delta}_{\mathcal{Y}_6} \lesssim \norm{\omega_0}_{\mathcal{Y}_6}$, $\norm{\omega_0^\delta}_{H^{6+r}} \lesssim_r \delta^{-r}\norm{\omega_0}_{H^6}$, and $\norm{\langle x\rangle^{1/2}\partial_x^7\omega_0^\delta}_{L^2} \lesssim \delta^{-2}\norm{\langle x\rangle^{1/2}\partial_x^5\omega_0}_{L^2}$, while for $0 < \delta_2 \le \delta_1 \le 1$, since $0 \le \phi \le 1$ and $\phi(\delta_1\xi) = \phi(\delta_2\xi) = 1$ on $|\xi| \le 1/\delta_1$,
  \[
    \norm{\omega_0^{\delta_1} - \omega_0^{\delta_2}}_{L^2}
    \le \delta_1^6\norm{\mathbf{1}_{|\xi| \ge 1/\delta_1}\,|\xi|^6\widehat{\omega_0}}_{L^2} = o(\delta_1^6),
    \qquad
    \norm{\omega_0^{\delta_1} - \omega_0^{\delta_2}}_{H^6} \to 0
    \qquad (\delta_1 \to 0^+).
  \]
  Since $\omega_0^\delta \in H^9_{\mathrm{odd}}(\R)$ with $\sum_{m=0}^8\norm{\langle x\rangle^{1/2}\partial_x^m\omega_0^\delta}_{L^2} < \infty$, we propagate higher norms linearly on $[0, T_0]$ using the uniform $H^6$ bound $\sup_{[0, T_0]}\norm{\omega^{\delta, R_a, \varepsilon}}_{H^6} \le 2\norm{\omega_0}_{H^6}$ and the uniform Step~A bound $\sup_{[0, T_0]}\sum_{r=0}^5\norm{\langle x\rangle^{1/4}\partial_x^r\omega^{\delta, R_a, \varepsilon}}_{L^2} \le C_A$ (which yields $\sup_{[0, T_0]}\sum_{r=0}^4\norm{\langle x\rangle^{1/4}\partial_x^r\omega^{\delta, R_a, \varepsilon}}_{L^\infty} \lesssim C_A$):
  \begin{itemize}
    \item Unweighted $H^k$ energy estimates ($k \in \{7, 8, 9\}$) are tame in $\norm{\omega}_{H^6} \le 2\norm{\omega_0}_{H^6}$ (in every Leibniz term $\partial_x^j\Hilb(\omega)\partial_x^{k-j}\omega$, the lower-order factor has order $\le 4$ and is bounded in $L^\infty$ by $C\norm{\omega_0}_{H^6}$), giving $\sup_{[0, T_0]}\norm{\omega^\delta}_{H^k} \lesssim \norm{\omega_0^\delta}_{H^k} \lesssim \delta^{6-k}$.
    \item In Step~A ($\beta = \frac{1}{4}$) for $k \in \{6, 7, 8\}$ and every $0 \le j \le k$, placing the lower-order factor (order $\le 4$) in $L^\infty$ (bounded by $O(1)$) and applying Lemma~\ref{lem:A2_unif} at $\beta = \frac{1}{4}$ to the higher-order factor yields linear Gr\"onwall propagation with an $O(1)$ rate, giving $\sup_{[0, T_0]}\norm{\langle x\rangle^{1/4}\partial_x^k\omega^\delta}_{L^2} \lesssim \delta^{5-k}$.
    \item In Step~B ($\beta = \frac{1}{2}$) for $m \in \{6, 7, 8\}$: for stretching Leibniz terms $\partial_x^j\Hilb(\omega)\partial_x^{m-j}\omega$, terms with $j \le 4$ satisfy $\norm{\partial_x^j\Hilb(\omega)}_{L^\infty} \lesssim 1$, while for $5 \le j \le m$ we have $m - j \le 3$, so factoring $w_{1/2, M} = w_{1/4, M}^{1/2}\cdot w_{1/4, M}^{1/2}\cdot w_{1/2, M}^{1/2}$ places $\langle x\rangle^{1/4}\partial_x^{m-j}\omega$ in $L^\infty$ ($O(1)$ by Step~A) and applies Lemma~\ref{lem:A2_unif} at $\beta = \frac{1}{4}$ to $w_{1/4, M}^{1/2}\partial_x^j\Hilb(\omega)$ (bounded by $O(\delta^{5-j})$). For lower-order transport Leibniz terms $\partial_x^j(\psi_{R_a} U[\omega])\partial_x^{m+1-j}\omega$ ($1 \le j \le m$), terms with $j \le 5$ have $\norm{\partial_x^j(\psi_{R_a} U[\omega])}_{L^\infty} \lesssim 1$, while for $6 \le j \le m$ we have $m + 1 - j \le 3$, so pure cutoff terms $|\psi_{R_a}^{(r)} U[\omega]| \lesssim \norm{\omega}_{L^2}$ sit in $L^\infty$ and the remaining terms $\psi_{R_a}^{(r)}\partial_x^{j-1-r}\Hilb(\omega)\partial_x^{m+1-j}\omega$ use the identical $w_{1/2, M} = w_{1/4, M}^{1/2}\cdot w_{1/4, M}^{1/2}\cdot w_{1/2, M}^{1/2}$ factorization to place $\langle x\rangle^{1/4}\partial_x^{m+1-j}\omega$ in $L^\infty$ ($O(1)$ by Step~A) and bound $w_{1/4, M}^{1/2}\partial_x^{j-1-r}\Hilb(\omega)$ in $L^2$ by $O(\delta^{6-j}) \le O(\delta^{5-m})$ via Lemma~\ref{lem:A2_unif} at $\beta = \frac{1}{4}$. Linear Gr\"onwall yields $\sup_{[0, T_0]}\norm{\langle x\rangle^{1/2}\partial_x^m\omega^\delta}_{L^2} \lesssim \delta^{5-m}$.
  \end{itemize}

  The identical regularization works for any fixed $\varepsilon \in [0, 1]$: passing $R_a \to \infty$ (and, when $\varepsilon = 0$, $\varepsilon' \to 0^+$) in $C([0, T_0]; H^7_{\mathrm{odd}}(\R))$ via the $H^7$-version of \eqref{eq:H4_diff_general} using the weighted $H^8$ bound yields $\omega^\delta \in C([0, T_0]; H^7_{\mathrm{odd}}(\R))$ inheriting the integral inequality form of \eqref{eq:H6_apriori} (via uniform integrated dissipation bounds and weak lower semicontinuity) with
  \[
    \sup_{t \in [0, T_0]}\norm{\omega^\delta(t)}_{H^7} \lesssim \delta^{-1},
    \qquad
    \sup_{t \in [0, T_0]}\norm{\langle x\rangle^{1/2}\partial_x^7\omega^\delta(t)}_{L^2} \lesssim \delta^{-2}.
  \]
  For $0 < \delta_2 \le \delta_1 \le 1$, set $\delta\omega := \omega^{\delta_1} - \omega^{\delta_2}$. Repeating the proof of \eqref{eq:H4_diff_general} at $k = 0$ alone (with $\widetilde{R}_a = R_a = \infty$, $\widetilde{\varepsilon} = \varepsilon$, using $|\delta u|\le |x|^{1/2}\norm{\delta\omega}_{L^2}$ and $\norm{\langle x\rangle^{1/2}\partial_x\omega^{\delta_1}}_{L^2} \le C_B$) yields $\frac{d}{dt}\norm{\delta\omega}_{L^2}^2 \le 2 K_0\norm{\delta\omega}_{L^2}^2$, hence $\sup_{t \in [0, T_0]}\norm{\delta\omega(t)}_{L^2} \le e^{K_0 T_0}\norm{\omega_0^{\delta_1} - \omega_0^{\delta_2}}_{L^2} = o(\delta_1^6)$. Testing $\partial_x^6$ of the difference PDE against $\partial_x^6\delta\omega$: the top transport term $-a U[\omega^{\delta_2}]\partial_x^7\delta\omega$ integrates by parts to $\le C|a|\norm{\omega^{\delta_2}}_{H^1}\norm{\delta\omega}_{H^6}^2$; the sole $H^7$-level velocity-difference term satisfies
  \[
    \norm{U[\delta\omega]\,\partial_x^7\omega^{\delta_1}}_{L^2}
    \le \norm{\delta\omega}_{L^2}\norm{\langle x\rangle^{1/2}\partial_x^7\omega^{\delta_1}}_{L^2}
    \lesssim o(\delta_1^6)\cdot \delta_1^{-2} = o(\delta_1^4);
  \]
  and every remaining stretching or lower-order transport-difference term has at most $6$ derivatives on each factor and is bounded in $L^2(\R)$ by $C(\norm{\omega_0}_{H^6})\norm{\delta\omega}_{H^6}$ (using $\norm{\omega^{\delta_1}}_{H^6} + \norm{\omega^{\delta_2}}_{H^6} \le 4\norm{\omega_0}_{H^6}$). Gr\"onwall yields
  \[
    \sup_{t \in [0, T_0]} \norm{\omega^{\delta_1}(t) - \omega^{\delta_2}(t)}_{H^6}^2
    \lesssim \norm{\omega_0^{\delta_1} - \omega_0^{\delta_2}}_{H^6}^2 + o(\delta_1^4) \to 0
    \qquad (\delta_1 \to 0^+).
  \]
  Thus $\{\omega^\delta\}$ is Cauchy in $C([0, T_0]; H^6_{\mathrm{odd}}(\R))$ and converges strongly to $\omega$ (which agrees with the limit above by uniqueness in $L^\infty([0, T_0]; \mathcal{Y}_6)$). In particular $\omega \in C([0, T_0]; H^6_{\mathrm{odd}}(\R))$ (and likewise $\omega^\varepsilon \in C([0, T_0]; H^6_{\mathrm{odd}}(\R))$ for every fixed $\varepsilon \in (0, 1]$), and passing $\delta \to 0^+$ in strong $C([0, T_0]; H^6_{\mathrm{odd}}(\R))$ together with weak lower semicontinuity of the integrated dissipation terms preserves the integral inequality form of \eqref{eq:H6_apriori} for $\omega$ and $\omega^\varepsilon$, yielding the continuation criterion $\int_0^{T_{\max}}\norm{\omega}_{H^2}\,dt = \infty$ and proving (1).

  For (2) and (3), fix $\omega_0 \in \mathcal{Y}_6$ and $T_1 \in (0, T_{\max})$, and set
  \[
    B_6 := 2\bigl(\norm{\omega_0}_{H^6} + 1\bigr)\exp\!\left(C_*(1 + |a|)\int_0^{T_1}\norm{\omega(s)}_{H^2}\,ds + 1\right),
  \]
  and $B_w := \sup_{t \in [0, T_1]}\sum_{m=1}^5\norm{\langle x\rangle^{1/2}\partial_x^m\omega(t)}_{L^2} < \infty$. For any $\widetilde{\omega}_0 \in \mathcal{Y}_6$ with $\norm{\widetilde{\omega}_0 - \omega_0}_{H^6} < 1$ and $\widetilde{\varepsilon} \in [0, 1]$ (with $\varepsilon = 0$, $R_a = \widetilde{R}_a = \infty$), let $T_{\mathrm{boot}} := \sup\{\tau \in [0, \min(T_1, \widetilde{T}_{\max})) : \norm{\widetilde{\omega}(t)}_{H^6} \le B_6\text{ on } [0, \tau]\} > 0$. By \eqref{eq:H4_diff_general} and Gr\"onwall,
  \begin{equation}\label{eq:H4_diff}
    \sup_{t \in [0, T_{\mathrm{boot}}]} \norm{\widetilde{\omega}(t) - \omega(t)}_{H^4}
    \le e^{K_1 T_1}\bigl(\norm{\widetilde{\omega}_0 - \omega_0}_{H^4} + C(B_6) T_1 \widetilde{\varepsilon}\bigr).
  \end{equation}
  Choosing $\delta_1 \in (0, 1)$ and $\varepsilon_1 \in (0, 1]$ so small that $C_*(1 + |a|) T_1 e^{K_1 T_1}(\delta_1 + C(B_6) T_1 \varepsilon_1) \le 1$, applying Gr\"onwall to the integral inequality form of \eqref{eq:H6_apriori} together with \eqref{eq:H4_diff} for $\widetilde{\omega}$ gives $\norm{\widetilde{\omega}(t)}_{H^6} \le \frac{1}{2} B_6 < B_6$ on $[0, T_{\mathrm{boot}}]$, forcing $T_{\mathrm{boot}} = T_1$ and $\widetilde{T}_{\max} > T_1$. Taking $\widetilde{\varepsilon} = 0$ proves (2), while taking $\widetilde{\omega}_0 = \omega_0$ and $\widetilde{\varepsilon} = \varepsilon \to 0^+$ proves (3).

  \textbf{Step 3: Proof of (4) ($a = -1$).}
  At $a = -1$, for $\theta_0(x) = -\int_x^\infty \omega_0(s)\,ds \in C_{c,\mathrm{even}}^\infty(\R)$, the velocity $\Hilb(\theta)$ is bounded in $H^7(\R) \hookrightarrow L^\infty(\R)$ without spatial weights; for arbitrary $\nu \ge 0$, $\alpha \in (0, 2]$, and $\varepsilon \ge 0$, standard symmetric Fourier-truncation Galerkin approximations $P_N\theta$ satisfy the tame $H^7$ energy bound $\frac{1}{2}\frac{d}{dt}\norm{P_N\theta}_{H^7}^2 + \nu\norm{(-\Delta)^{\alpha/4}P_N\theta}_{H^7}^2 + \varepsilon\norm{\partial_x P_N\theta}_{H^7}^2 \le C\norm{P_N\theta}_{H^3}\norm{P_N\theta}_{H^7}^2$ uniformly in $N$ and unweighted Bona--Smith convergence (cf.\ \cite{Dong2008, Do2014}), yielding a unique maximal classical even solution $\theta \in C([0, T_{\max}^\theta); H^7_{\mathrm{even}}(\R))$ of \eqref{eq:fccf} (and likewise $\theta^\varepsilon \in C([0, T_{\max}^{\theta,\varepsilon}); H^7_{\mathrm{even}}(\R))$ for the $\varepsilon\partial_{xx}$-regularized equation). Because $\theta_x \in C([0, T_{\max}^\theta); H^6_{\mathrm{odd}}(\R))$ solves \eqref{eq:dgclm} with $\theta_x(\cdot, 0) = \omega_0$, and the $H^4$ difference inequality \eqref{eq:H4_diff_general} requires the weighted bound $B_w$ on only one of the two solutions (namely $\omega \in L^\infty_{\mathrm{loc}}([0, T_{\max}); \mathcal{Y}_6)$ from (1)), applying \eqref{eq:H4_diff_general} directly to $\widetilde{\omega} = \theta_x$ and $\omega$ yields $\theta_x = \omega$ on $[0, \min(T_{\max}^\theta, T_{\max}))$. On any compact interval $[0, T_1] \subset [0, \min(T_{\max}^\theta, T_{\max}))$, testing \eqref{eq:fccf} against $\theta$ in $L^2(\R)$ and integrating by parts gives
  \[
    \frac{1}{2}\frac{d}{dt}\norm{\theta}_{L^2}^2 + \nu\norm{(-\Delta)^{\alpha/4}\theta}_{L^2}^2
    = -\frac{1}{2}\ip{\Hilb(\omega)\theta}{\theta}_{L^2}
    \le C\norm{\omega}_{H^1}\norm{\theta}_{L^2}^2,
  \]
  so $\norm{\theta(t)}_{H^7}^2 = \norm{\theta(t)}_{L^2}^2 + \norm{\omega(t)}_{H^6}^2$ remains bounded up to any $T_1 < T_{\max}$; hence $T_{\max}^\theta = T_{\max}$ (and identically $T_{\max}^{\theta,\varepsilon} > T_1$ with $\theta_x^\varepsilon = \omega^\varepsilon$ on $[0, T_1]$ for all sufficiently small $\varepsilon > 0$ by (3)). Because $\theta(\cdot, t), \theta^\varepsilon(\cdot, t) \in H^7(\R) \subset C_0(\R)$, the fundamental theorem of calculus gives $\theta(x, t) = -\int_x^\infty \omega(s, t)\,ds$ and $\theta^\varepsilon(x, t) = -\int_x^\infty \omega^\varepsilon(s, t)\,ds$ as improper integrals without requiring $\omega^\varepsilon \in L^1(\R)$. Subtracting \eqref{eq:fccf} for $\theta^\varepsilon$ and $\theta$ gives
  \[
    \partial_t(\theta^\varepsilon - \theta) - \Hilb(\theta^\varepsilon)\partial_x(\theta^\varepsilon - \theta) + \nu(-\Delta)^{\alpha/2}(\theta^\varepsilon - \theta)
    = \Hilb(\theta^\varepsilon - \theta)\,\omega + \varepsilon\omega_x^\varepsilon.
  \]
  Testing against $\theta^\varepsilon - \theta$ in $L^2(\R)$, integrating by parts using $\partial_x\Hilb(\theta^\varepsilon) = \Hilb(\omega^\varepsilon)$, and applying Gr\"onwall yields $\sup_{t \in [0, T_1]}\norm{\theta^\varepsilon(t) - \theta(t)}_{L^2} \le C(T_1)\varepsilon \to 0$; combining with (3) ($\norm{\partial_x(\theta^\varepsilon - \theta)}_{H^4} = \norm{\omega^\varepsilon - \omega}_{H^4} \to 0$) gives $\sup_{t \in [0, T_1]}\norm{\theta^\varepsilon(t) - \theta(t)}_{H^5} \to 0$. Finally, for the maximum and minimum principles, fix $T_1 \in (0, T_{\max})$ and $\varepsilon > 0$. Since $\theta \in C([0, T_1]; H^7(\R)) \subset C([0, T_1]; C_0^2(\R))$, if $S_\varepsilon := \sup_{\R \times [0, T_1]}(\theta(x, t) - \varepsilon t) > 0$, then $\theta(x, t) - \varepsilon t \to -\varepsilon t \le 0$ as $|x| \to \infty$ ensures that $S_\varepsilon$ is attained at some $(x_*, t_*) \in \R \times [0, T_1]$; if $t_* > 0$, then $\partial_t\theta(x_*, t_*) \ge \varepsilon > 0$, $\theta_x(x_*, t_*) = 0$, and $(-\Delta)^{\alpha/2}\theta(x_*, t_*) \ge 0$ (by the singular integral representation for $\alpha < 2$ and $-\theta_{xx}(x_*, t_*) \ge 0$ for $\alpha = 2$, cf.\ \cite{CordobaCordoba2004}), contradicting \eqref{eq:fccf}. Hence $S_\varepsilon \le \max(\sup\theta_0, 0) = \norm{\theta_0}_{L^\infty}$; sending $\varepsilon \to 0^+$ yields $\theta \le \norm{\theta_0}_{L^\infty}$. Applying the identical argument to $-\theta(x, t) - \varepsilon t$ yields $\theta(x, t) \ge \min(\inf\theta_0, 0) = 0$ whenever $\theta_0 \ge 0$.
\end{proof}

\subsection{Compactly supported Brouwer shooting, global nonnegativity, and proof of Theorem~\ref{thm:transfer}}

We now fix the decay rate and adapted unstable inner product:
\[
  \gamma_0 := \frac{1}{8}\min\!\bigl(\mu_*,\; \delta_0^{\infty},\; \delta_1^{\infty},\; \delta_4,\; \kappa\bigr) > 0,
\]
where $\mu_* > 0$ is from Proposition~\ref{prop:spectral}, $\delta_0^{\infty}, \delta_1^{\infty}, \delta_4 > 0$ are from Proposition~\ref{prop:energies}, and $\kappa = 1 - \alpha c_l > 0$. Note that this choice guarantees $\mu_* \ge 8\gamma_0$, $\kappa \ge 8\gamma_0$, and $\frac{\delta_k}{2} - 2\gamma_0 \ge \frac{\delta_k}{4} > 0$ for every $\delta_k \in \{\delta_0^{\infty}, \delta_1^{\infty}, \delta_4\}$. Let $\ip{\cdot}{\cdot}_u$ be the inner product on $\mathcal{X}_u$ from Proposition~\ref{prop:spectral}(3) associated with this $\gamma_0$, satisfying \eqref{eq:lyap_u}.

\textbf{Step 1: Compactly supported shooting family and global nonnegativity at $a = -1$.}
By Proposition~\ref{prop:spectral}(2), $2 \le d = \dim\mathcal{X}_u < \infty$. Let $\{e_1, \dots, e_d\}$ be an orthonormal basis of $(\mathcal{X}_u, \ip{\cdot}{\cdot}_u)$. Since $C_{c,\mathrm{odd}}^\infty(\R)$ is dense in $\mathcal{X}$, choose $\tilde{\phi}_1, \dots, \tilde{\phi}_d \in C_{c,\mathrm{odd}}^\infty(\R)$ so close to $e_1, \dots, e_d$ in $\mathcal{X}$ that the linear map $\Pi_{\mathrm{proj}} : \R^d \to \mathcal{X}_u$, $\Pi_{\mathrm{proj}}(c) := \sum_{j=1}^d c_j P_u\tilde{\phi}_j$, is invertible with $\norm{\Pi_{\mathrm{proj}}^{-1}} \le 2$. Let $R_\phi \ge 1$ be a fixed radius (independent of $\tau_0$) such that $\bigcup_{j=1}^d \operatorname{supp}(\tilde{\phi}_j) \subset [-R_\phi, R_\phi]$, set $V_u := \operatorname{span}\{\tilde{\phi}_1, \dots, \tilde{\phi}_d\} \subset C_{c,\mathrm{odd}}^\infty([-R_\phi, R_\phi])$, and let $C_{\mathrm{eq}} \ge 1$ satisfy $\norm{v}_{\mathcal{X}} \le C_{\mathrm{eq}}\norm{v}_u$ and $\norm{P_u w}_u \le C_{\mathrm{eq}}\norm{w}_{\mathcal{X}}$ for all $v \in \mathcal{X}_u$, $w \in \mathcal{X}$.

Fix a smooth even cutoff $\chi \in C_c^\infty([-2, 2])$ with $0 \le \chi \le 1$, $\chi \equiv 1$ on $[-1, 1]$, and $\chi$ nonincreasing on $[0, \infty)$, and set $r_R := (\chi(\cdot/R) - 1)\Omega_*$. Because $\Omega_* \in H^4(\R)$ and all three weighted norms $E_0'[\Omega_*], E_1'[\Omega_*], E_4'[\Omega_*]$ are finite (for $c_l > 0$, $\beta_0' - \alpha_* < -\frac{1}{2}$ and $\beta_1' - \alpha_* - 1 < -1$; for $c_l = 0$, $\Omega_* \in \mathcal{S}(\R)$), the tail truncation error $r_R$ tends to $0$ in $\mathcal{X}$ and in the $(E_0', E_1', E_4')$-norms as $R \to \infty$. Thus, for every $\tau_0 \ge 1$, we may choose $R = R(\tau_0) > 2R_\phi$ sufficiently large that
\begin{equation}\label{eq:R_tail}
  \norm{r_R}_{\mathcal{X}} + E_0'[r_R]^{1/2} + E_1'[r_R]^{1/2} + E_4'[r_R]^{1/2}
  \le \frac{1}{4(1 + C_{\mathrm{eq}})}\, e^{-\gamma_0\tau_0},
\end{equation}
which in particular gives $\norm{e^{\gamma_0\tau_0} P_u r_R}_u \le \frac{1}{4}$. Fix any smooth compactly supported odd perturbation $v_s \in C_{c,\mathrm{odd}}^\infty([-R_\phi, R_\phi])$ ($P_u v_s = 0$ is not required) satisfying
\[
  \norm{v_s}_{\mathcal{X}} + E_0'[v_s]^{1/2} + E_1'[v_s]^{1/2} + E_4'[v_s]^{1/2} \le \varepsilon_0 := \frac{1}{4(1 + C_{\mathrm{eq}})}
\]
(in particular $v_s = 0$ is admissible, and varying $v_s$ traces out an infinite-dimensional ball of smooth compactly supported perturbations). For each $b_0 \in \overline{B}_u(0, 1) := \{b \in \mathcal{X}_u : \norm{b}_u \le 1\}$, define
\[
  \Psi(b_0) := v_s + \sum_{j=1}^d c_j(b_0)\,\tilde{\phi}_j \in C_{c,\mathrm{odd}}^\infty([-R_\phi, R_\phi]),
  \qquad c(b_0) := \Pi_{\mathrm{proj}}^{-1}\bigl(b_0 - P_u v_s - e^{\gamma_0\tau_0} P_u r_R\bigr).
\]
Then $P_u\Psi(b_0) = b_0 - e^{\gamma_0\tau_0} P_u r_R$, and there exists a constant $C_{\Psi} > 0$ (independent of $\tau_0, R, v_s, b_0$) such that
\begin{equation}\label{eq:Psi_bounds}
  \norm{\Psi(b_0)}_{\mathcal{X}} + E_0'[\Psi(b_0)]^{1/2} + E_1'[\Psi(b_0)]^{1/2} + E_4'[\Psi(b_0)]^{1/2}
  \le C_{\Psi} \qquad (\forall\, b_0 \in \overline{B}_u(0, 1)).
\end{equation}

For $\tau_0 \ge 1$ to be chosen large and $R = R(\tau_0) > 2R_\phi$ satisfying \eqref{eq:R_tail}, set $T := e^{-\tau_0}$ and define the smooth odd initial perturbation $\eta_0$ and compactly supported physical initial datum $\omega_0$:
\begin{align*}
  \eta_0(y; b_0) &:= r_R(y) + e^{-\gamma_0\tau_0}\Psi(b_0)(y), \\
  \omega_0(x; b_0) &:= T^{-1}\bigl(\Omega_*(x T^{-c_l}) + \eta_0(x T^{-c_l}; b_0)\bigr) \in C_{c,\mathrm{odd}}^\infty(\R).
\end{align*}
By construction, $b(\tau_0; b_0) = e^{\gamma_0\tau_0} P_u\eta_0(\cdot; b_0) = b_0$ identically for every $b_0 \in \overline{B}_u(0, 1)$.

\emph{Global nonnegativity of $\theta_0$ when $a = -1$:} Define $\theta_0(x; b_0) := -\int_x^\infty \omega_0(s; b_0)\,ds \in C_{c,\mathrm{even}}^\infty(\R)$. Setting $z := x T^{-c_l}$ ($c_l = 1 + \lambda_*$), we have $\theta_0(x; b_0) = T^{\lambda_*}\bigl(\Theta_{\mathrm{bg}}(z) + e^{-\gamma_0\tau_0}\Phi(z; b_0)\bigr)$, where
\[
  \Theta_{\mathrm{bg}}(z) := \int_{|z|}^{2R} \chi(y/R)\bigl(-\Omega_*(y)\bigr)\,dy,
  \qquad
  \Phi(z; b_0) := -\int_z^\infty \Psi(b_0)(y)\,dy.
\]
By Proposition~\ref{prop:reg}, $-\Omega_*(y) > 0$ for all $y > 0$, and $\chi \ge 0$, so $\Theta_{\mathrm{bg}}(z) \ge 0$ for all $z \in \R$. Because each $\tilde{\phi}_j$ is odd and supported in $[-R_\phi, R_\phi]$, its primitive $\Phi(\cdot; b_0)$ is even and \emph{vanishes identically for $|z| \ge R_\phi$}, where $\theta_0(x; b_0) = T^{\lambda_*}\Theta_{\mathrm{bg}}(z) \ge 0$ automatically. On $[-R_\phi, R_\phi]$, since $R(\tau_0) > 2R_\phi$ and $\chi(y/R) = 1$ on $[0, 2R_\phi]$,
\[
  \Theta_{\mathrm{bg}}(z) \ge \int_{R_\phi}^{2R_\phi} \bigl(-\Omega_*(y)\bigr)\,dy =: c_\phi > 0
  \qquad (\forall\, |z| \le R_\phi),
\]
with $c_\phi$ independent of $\tau_0, R, b_0$, whereas $\sup_{|z| \le R_\phi} |\Phi(z; b_0)| \le C_\Phi$ independently of $\tau_0, R, b_0$. Taking $\tau_0$ large enough that $C_\Phi e^{-\gamma_0\tau_0} \le \frac{1}{2} c_\phi$ ensures $\theta_0(x; b_0) \ge 0$ everywhere on $\R$ for every $b_0 \in \overline{B}_u(0, 1)$, and hence $0 \le \theta(x, t) \le \norm{\theta_0}_{L^\infty}$ on $\R \times [0, T_{\max})$ by Lemma~\ref{lem:lwp}(4).

\textbf{Step 2: Cutoff-regularized Duhamel representation in $\mathcal{X}$.}
Let $\omega(\cdot, t; b_0)$ be the maximal solution in $C([0, T_{\max}(b_0)); H^6_{\mathrm{odd}}(\R)) \cap L^\infty_{\mathrm{loc}}([0, T_{\max}(b_0)); \mathcal{Y}_6)$ of \eqref{eq:dgclm} with initial datum $\omega_0(\cdot; b_0)$, and let $\eta(\tau) = \eta(\cdot, \tau; b_0)$ be its self-similar perturbation on $[\tau_0, \tau_{\max}(b_0))$. Write \eqref{eq:eta_pde} as
\[
  \partial_\tau \eta + \mathcal{L}_*\eta = F(\tau),
  \qquad
  F(\tau) := \mathcal{N}_a(\eta(\tau)) - \nu e^{-\kappa\tau}(-\Delta)^{\alpha/2}\eta(\tau) + \mathcal{F}_{\mathrm{visc}}(\tau).
\]
By Proposition~\ref{prop:energies}, $\tau \mapsto (W_0^{1/2}\eta(\tau), W_1^{1/2}\eta_y(\tau), W_1^{1/2}\partial_y^4\eta(\tau))$ is continuous in $L^2(\R)^3$ on $[\tau_0, \tau_{\max}(b_0))$, so Lemma~\ref{lem:vel_nl}(3) gives $F \in C([\tau_0, \tau_{\max}(b_0)); \mathcal{X})$. To pass directly to the mild form without assuming $\eta(\tau) \in D(\mathcal{L}_*)$ or characterizing $D(\mathcal{L}_*^*)$, fix any compact $[\tau_0, \tau_1] \subset [\tau_0, \tau_{\max}(b_0))$ and let $\eta_L(\tau) := \psi_L\eta(\tau)$ with even cutoff $\psi_L(y) = \psi(y/L)$ ($L \ge 1$). Because $\eta_L$ is compactly supported in $[-2L, 2L]$ and $\eta \in C([\tau_0, \tau_1]; H^6_{\mathrm{odd}}(\R))$, we have $\eta_L \in C^1([\tau_0, \tau_1]; \mathcal{X}) \cap C([\tau_0, \tau_1]; D(\mathcal{L}_*))$ and
\[
  \partial_\tau \eta_L + \mathcal{L}_*\eta_L = \psi_L F(\tau) + [\mathcal{L}_*, \psi_L]\eta(\tau) =: F_L(\tau) \in C([\tau_0, \tau_1]; \mathcal{X}).
\]
Differentiating $s \mapsto S(\tau - s)\eta_L(s)$ on $[\tau_0, \tau]$ yields the exact identity
\[
  \eta_L(\tau) = S(\tau - \tau_0)\eta_L(\tau_0) + \int_{\tau_0}^\tau S(\tau - s) F_L(s)\,ds \qquad (\forall\, L \ge 1).
\]
As $L \to \infty$, $\eta_L(\tau) \to \eta(\tau)$ in $\mathcal{X}$, $\psi_L F(s) \to F(s)$ in $\mathcal{X}$ uniformly for $s \in [\tau_0, \tau_1]$ (since $F([\tau_0, \tau_1]) \subset \mathcal{X}$ is compact), and every piece of $[\mathcal{L}_*, \psi_L]\eta(s) = c_*\psi_L'\eta - \Omega_*[\Hilb, \psi_L]\eta + a\Omega_*'(U[\psi_L\eta - \eta]) + a(1 - \psi_L)\Omega_*' U[\eta]$ tends to $0$ in $\mathcal{X}$ uniformly on $[\tau_0, \tau_1]$ (using $|c_* \psi_L^{(j)}| \lesssim L^{1-j}\mathbf{1}_{L \le |y| \le 2L}$, $\norm{(1-\psi_L)\eta}_{H^2} \to 0$, $\norm{(1-\psi_L)\Omega_*}_{W^{2,\infty}} \to 0$, and $\langle y\rangle^{1/2}\Omega_*' \in H^2(\R)$). Since $\sup_{0 \le r \le \tau_1 - \tau_0}\norm{S(r)}_{\mathcal{B}(\mathcal{X})} < \infty$, passing $L \to \infty$ gives the Duhamel representation on $[\tau_0, \tau_{\max}(b_0))$:
\begin{equation}\label{eq:duhamel}
  \eta(\tau) = S(\tau - \tau_0)\eta(\tau_0) + \int_{\tau_0}^\tau S(\tau - s) F(s)\,ds.
\end{equation}
Projecting \eqref{eq:duhamel} onto $\mathcal{X}_s$ and $\mathcal{X}_u$, the stable component $\eta_s(\tau) := P_s\eta(\tau)$ satisfies
\begin{equation}\label{eq:etas_duhamel}
  \eta_s(\tau) = S(\tau - \tau_0)P_s\eta(\tau_0) + \int_{\tau_0}^\tau S(\tau - s) P_s F(s)\,ds,
\end{equation}
while the shifted finite-dimensional unstable component $b(\tau) := e^{\gamma_0\tau} P_u\eta(\tau) \in C^1([\tau_0, \tau_{\max}(b_0)); \mathcal{X}_u)$ satisfies the ODE
\begin{equation}\label{eq:bu_ode}
  \frac{d}{d\tau} b(\tau) = (-\mathcal{L}_u + \gamma_0 I)b(\tau) + e^{\gamma_0\tau} P_u F(\tau).
\end{equation}

\textbf{Step 3: Bootstrap closure.}
With $C_{\mathrm{eq}} \ge 1$ as in Step~1, define the bootstrap constants sequentially:
\begin{enumerate}
  \item $K_s := 4 C_S \norm{P_s}_{\mathcal{B}(\mathcal{X})}(C_\Psi + 1) + 1$,
  \item $K_{H^2} := C_{\mathrm{eq}} + K_s$,
  \item $K_E := 4(C_\Psi + 1) + 4\left(\frac{8C_0}{\delta_0^{\infty}} + \frac{8C_1}{\delta_1^{\infty}} + \frac{8C_4}{\delta_4}\right)^{1/2} K_{H^2} + 4\left(\frac{16(C_0^2 + C_1^2 + C_4^2)(1 + \nu^2)}{\min(\delta_0^{\infty}, \delta_1^{\infty}, \delta_4)^2}\right)^{1/2} + 1$.
\end{enumerate}
Define the bootstrap hypothesis on $[\tau_0, \tau_1] \subset [\tau_0, \tau_{\max}(b_0))$ by:
\begin{align}
  \norm{b(\tau)}_u &\le 1, \label{eq:boot_u}\\
  \norm{\eta_s(\tau)}_{\mathcal{X}} &\le K_s e^{-\gamma_0\tau}, \label{eq:boot_s}\\
  \max\bigl(E_0[\eta(\tau)]^{1/2},\; E_1[\eta(\tau)]^{1/2},\; E_4[\eta(\tau)]^{1/2}\bigr) &\le K_E e^{-\gamma_0\tau}. \label{eq:boot_E}
\end{align}
Note that \eqref{eq:boot_u}--\eqref{eq:boot_s} imply $\norm{\eta(\tau)}_{\mathcal{X}} \le (C_{\mathrm{eq}} + K_s) e^{-\gamma_0\tau} = K_{H^2} e^{-\gamma_0\tau}$. By Lemma~\ref{lem:vel_nl}(3) and $\kappa \ge 8\gamma_0$, whenever \eqref{eq:boot_u}--\eqref{eq:boot_E} hold on $[\tau_0, \tau_1]$, there exists $C_F = C_F(K_{H^2}, K_E, \nu, a, \Omega_*) > 0$ (independent of $\tau_0$) such that
\begin{equation}\label{eq:F_bound}
  \norm{F(\tau)}_{\mathcal{X}} \le C_F e^{-2\gamma_0\tau} \qquad (\forall\, \tau \in [\tau_0, \tau_1]).
\end{equation}
We verify that for $\tau_0$ sufficiently large, \eqref{eq:boot_s} and \eqref{eq:boot_E} strictly improve by a factor of $\frac{1}{2}$ on $[\tau_0, \tau_1]$:
\begin{itemize}
  \item \emph{Stable component:} By \eqref{eq:etas_duhamel}, \eqref{eq:semigroup_decay}, \eqref{eq:Psi_bounds}, \eqref{eq:R_tail}, \eqref{eq:F_bound}, and $\mu_* \ge 8\gamma_0$,
  \begin{align*}
    \norm{\eta_s(\tau)}_{\mathcal{X}}
    &\le C_S e^{-\mu_*(\tau - \tau_0)}\norm{P_s}_{\mathcal{B}(\mathcal{X})}(C_\Psi + 1) e^{-\gamma_0\tau_0}
        + C_S\norm{P_s}_{\mathcal{B}(\mathcal{X})} C_F \int_{\tau_0}^\tau e^{-\mu_*(\tau - s)} e^{-2\gamma_0 s}\,ds \\
    &\le \frac{1}{4} K_s e^{-\gamma_0\tau} + \frac{C_S\norm{P_s}_{\mathcal{B}(\mathcal{X})} C_F}{\mu_* - 2\gamma_0}\, e^{-2\gamma_0\tau}
    \le \frac{1}{2} K_s e^{-\gamma_0\tau}
  \end{align*}
  for all $\tau \in [\tau_0, \tau_1]$, provided $\tau_0$ is large enough that $\frac{C_S\norm{P_s} C_F}{\mu_* - 2\gamma_0} e^{-\gamma_0\tau_0} \le \frac{1}{4} K_s$.
  \item \emph{Weighted energies $E_0, E_1, E_4$:} Let $\delta_k \in \{\delta_0^{\infty}, \delta_1^{\infty}, \delta_4\}$ ($k \in \{0, 1, 4\}$). Under \eqref{eq:boot_u}--\eqref{eq:boot_E}, take $\tau_0$ large enough that
  \[
    C_k\bigl(K_{H^2} + K_{H^2}^{3/4} K_E^{1/4} + \nu\bigr) e^{-\gamma_0\tau_0} \le \frac{\delta_k}{100}
    \qquad (k \in \{0, 1, 4\}).
  \]
  Using $C_k\nu e^{-\kappa s} E_{k, M}^{1/2} \le \frac{\delta_k}{8} E_{k, M} + \frac{2 C_k^2\nu^2}{\delta_k} e^{-2\kappa s}$, $E_{1, M}(s) \le E_1(s) \le K_E^2 e^{-2\gamma_0 s}$, and the pointwise bound $e^{-2\kappa s} \le e^{-2(\kappa - \gamma_0)\tau_0} e^{-2\gamma_0 s}$ for $s \ge \tau_0$ (since $\kappa \ge 8\gamma_0 > \gamma_0$), applying the integrating factor $e^{\frac{\delta_k}{2}s}$ to the finite-$M$ integral inequalities \eqref{eq:E0_ineq}--\eqref{eq:E4_ineq} on $[\tau_0, \tau]$ (valid on every subinterval by Proposition~\ref{prop:energies}) yields
  \[
    e^{\frac{\delta_k}{2}\tau} E_{k, M}(\tau) - e^{\frac{\delta_k}{2}\tau_0} E_{k, M}(\tau_0)
    \le \int_{\tau_0}^\tau e^{(\frac{\delta_k}{2} - 2\gamma_0) s}\left(2 C_k K_{H^2}^2 + \frac{4 C_k^2\nu^2}{\delta_k} e^{-2(\kappa - \gamma_0)\tau_0} + \frac{\delta_4}{50} K_E^2\mathbf{1}_{k=4}\right) ds.
  \]
  Because $\gamma_0 \le \frac{1}{8}\delta_k$ gives $\frac{\delta_k}{2} - 2\gamma_0 \ge \frac{\delta_k}{4} > 0$, evaluating the integral and passing $M \to \infty$ by monotone convergence (using $E_{k, M}(\tau_0) \le E_k(\tau_0)$) yields
  \[
    E_k(\tau) \le \left((C_\Psi + 1)^2 + \frac{8 C_k}{\delta_k} K_{H^2}^2 + \frac{16 C_k^2\nu^2}{\delta_k^2} e^{-2(\kappa - \gamma_0)\tau_0} + \frac{2}{25} K_E^2\right) e^{-2\gamma_0\tau}
    \le \frac{1}{4} K_E^2 e^{-2\gamma_0\tau},
  \]
  so $E_k(\tau)^{1/2} \le \frac{1}{2} K_E e^{-\gamma_0\tau}$ for all $k \in \{0, 1, 4\}$ and $\tau \in [\tau_0, \tau_1]$.
  \item \emph{Strict outward drift on $\partial B_u(0, 1)$:} Take $\tau_0$ sufficiently large that $C_{\mathrm{eq}} C_F e^{-\gamma_0\tau_0} \le \frac{\gamma_0}{4}$. Whenever \eqref{eq:boot_u}--\eqref{eq:boot_E} hold at $\tau$ and $\norm{b(\tau)}_u = 1$, taking the $\ip{\cdot}{\cdot}_u$ inner product of \eqref{eq:bu_ode} with $b(\tau)$ and applying \eqref{eq:lyap_u} and \eqref{eq:F_bound} yields
  \begin{equation}\label{eq:transverse}
    \frac{1}{2}\frac{d}{d\tau}\norm{b(\tau)}_u^2
    = \ip{(-\mathcal{L}_u + \gamma_0 I)b(\tau)}{b(\tau)}_u + \ip{e^{\gamma_0\tau} P_u F(\tau)}{b(\tau)}_u
    \ge \frac{\gamma_0}{2} - C_{\mathrm{eq}} C_F e^{-\gamma_0\tau_0}
    \ge \frac{\gamma_0}{4} > 0.
  \end{equation}
  Finally, take $\tau_0$ large enough that $(K_E + K_{H^2}) e^{-\gamma_0\tau_0} \le 1$ and, when $a = -1$, $y_1^{1/2} K_{H^2} e^{-\gamma_0\tau_0} \le \frac{1}{2} I_0$ (where $I_0 := \int_0^{y_1} (-\Omega_*(y))\,dy > 0$ for $y_1 = 1$).
\end{itemize}

\textbf{Step 4: Brouwer retraction argument and continuity of the exit map.}
Suppose for contradiction that for every $b_0 \in \overline{B}_u(0, 1)$, the bootstrap \eqref{eq:boot_u}--\eqref{eq:boot_E} fails at some finite time before $\tau_{\max}(b_0)$, and define the first exit time
\[
  \tau^*(b_0) := \sup\bigl\{\tau_1 \in [\tau_0, \tau_{\max}(b_0)) : \text{\eqref{eq:boot_u}--\eqref{eq:boot_E} hold on } [\tau_0, \tau_1]\bigr\}.
\]
Note first that if \eqref{eq:boot_u}--\eqref{eq:boot_E} held on all of $[\tau_0, \tau_{\max}(b_0))$ with $\tau_{\max}(b_0) < \infty$, then $T_{\max}(b_0) < T$, and $\norm{\omega(\cdot, t)}_{H^2} \lesssim (T - t)^{-1 - \frac{3}{2} c_l}\norm{\Omega(\cdot, \tau)}_{H^2}$ (since $T < 1$ and $c_l \ge 0$) would remain uniformly bounded on $[0, T_{\max}(b_0))$, contradicting the $H^2$ continuation criterion of Lemma~\ref{lem:lwp}(1). Hence under our contradiction hypothesis, $\tau^*(b_0) < \tau_{\max}(b_0)$ is finite for every $b_0 \in \overline{B}_u(0, 1)$.

Because \eqref{eq:boot_s} and \eqref{eq:boot_E} hold with strict factor-$\frac{1}{2}$ slack on $[\tau_0, \tau^*(b_0)]$, and the map $\tau \mapsto (\eta_s(\tau), E_0(\tau), E_1(\tau), E_4(\tau))$ is continuous on $[\tau_0, \tau_{\max}(b_0))$ (Proposition~\ref{prop:energies}), the sole condition that can saturate at $\tau = \tau^*(b_0)$ is $\norm{b(\tau^*(b_0); b_0)}_u = 1$.

We verify that $\tau^* : \overline{B}_u(0, 1) \to [\tau_0, \infty)$ is continuous (hence so is the exit map $\mathcal{E}(b_0) := b(\tau^*(b_0); b_0) \in \partial B_u(0, 1)$): fix $b_0 \in \overline{B}_u(0, 1)$ and any small $\varepsilon > 0$ such that $\tau^*(b_0) + \varepsilon < \tau_{\max}(b_0)$.
\begin{itemize}
  \item By \eqref{eq:transverse} and continuity of $\frac{d}{d\tau}\norm{b(\tau; b_0)}_u^2$ on $[\tau_0, \tau_{\max}(b_0))$, shrinking $\varepsilon > 0$ if necessary ensures $\norm{b(\tau^*(b_0) + \varepsilon; b_0)}_u > 1 + \epsilon_1$ for some $\epsilon_1 > 0$. If $\tau^*(b_0) > \tau_0$, shrinking $\varepsilon \in (0, \tau^*(b_0) - \tau_0)$ also gives $\max_{\tau \in [\tau_0, \tau^*(b_0)-\varepsilon]} \norm{b(\tau; b_0)}_u \le 1 - \epsilon_2$ for some $\epsilon_2 > 0$ (since any earlier touching of $\norm{b}_u = 1$ immediately exits strictly by \eqref{eq:transverse}).
  \item Because $b_0' \mapsto \omega_0(\cdot; b_0')$ is continuous from $\overline{B}_u(0, 1)$ into $H^6_{\mathrm{odd}}(\R)$ (with uniform compact support in $[-2R(\tau_0), 2R(\tau_0)]$), Lemma~\ref{lem:lwp}(2) guarantees $\tau_{\max}(b_0') > \tau^*(b_0) + \varepsilon$ and uniform convergence $\sup_{\tau \in [\tau_0, \tau^*(b_0) + \varepsilon]} \norm{b(\tau; b_0') - b(\tau; b_0)}_u \to 0$ as $b_0' \to b_0$.
  \item Hence for all $b_0'$ sufficiently close to $b_0$, $\norm{b(\tau^*(b_0) + \varepsilon; b_0')}_u > 1$, so $\tau^*(b_0') < \tau^*(b_0) + \varepsilon$. If $\tau^*(b_0) = \tau_0$, then trivially $\tau_0 \le \tau^*(b_0') < \tau_0 + \varepsilon$. If $\tau^*(b_0) > \tau_0$, then additionally $\norm{b(\tau; b_0')}_u < 1$ on $[\tau_0, \tau^*(b_0) - \varepsilon]$ (while the strict factor-$\frac{1}{2}$ slack of \eqref{eq:boot_s}--\eqref{eq:boot_E} prevents \eqref{eq:boot_s} or \eqref{eq:boot_E} from ever failing before $\norm{b}_u = 1$), so $\tau^*(b_0') > \tau^*(b_0) - \varepsilon$. In both cases $|\tau^*(b_0') - \tau^*(b_0)| \le \varepsilon$, proving continuity of $\tau^*$ and of $\mathcal{E} : \overline{B}_u(0, 1) \to \partial B_u(0, 1)$.
\end{itemize}

For every $b_0 \in \partial B_u(0, 1)$, Step~1 gives $b(\tau_0; b_0) = b_0$ identically, so $\norm{b(\tau_0; b_0)}_u = 1$ and \eqref{eq:transverse} forces $\tau^*(b_0) = \tau_0$ and $\mathcal{E}(b_0) = b_0$. Thus $\mathcal{E} : \overline{B}_u(0, 1) \to \partial B_u(0, 1)$ is a continuous retraction of the closed unit ball onto its boundary sphere, contradicting Brouwer's no-retraction theorem.

\textbf{Step 5: Conclusion of Theorem~\ref{thm:transfer} and Corollaries~\ref{cor:gclm_frac}--\ref{cor:ccf}.}
Therefore there exists $b_* \in \overline{B}_u(0, 1)$---yielding the correction $\psi_u := \sum_{j=1}^d c_j(b_*)\tilde{\phi}_j \in V_u$ and smooth compactly supported datum $\omega_0(\cdot; b_*)$---for which \eqref{eq:boot_u}--\eqref{eq:boot_E} hold for all $\tau \in [\tau_0, \tau_{\max}(b_*))$. By the $H^2$ continuation criterion of Lemma~\ref{lem:lwp}(1), $\tau_{\max}(b_*) = \infty$, i.e., $T_{\max}(b_*) \ge T$ and the solution exists smoothly on $[0, T)$ with
\[
  \norm{(T - t)\,\omega\bigl((T - t)^{c_l}\cdot,\, t\bigr) - \Omega_*}_{H^2(\R)}
  = \norm{\eta(\cdot, \tau)}_{H^2(\R)}
  \le K_{H^2} e^{-\gamma_0\tau}
  = K_{H^2} (T - t)^{\gamma_0} \to 0
\]
as $t \to T^-$, proving Conclusion~(1). By 1D Sobolev embedding $H^2(\R) \hookrightarrow C_b^1(\R)$,
\[
  \norm{\omega(\cdot, t)}_{L^\infty} = (T - t)^{-1}\bigl(\norm{\Omega_*}_{L^\infty} + O((T - t)^{\gamma_0})\bigr) \to +\infty,
\]
and at $x = 0$,
\[
  \omega_x(0, t) = (T - t)^{-1 - c_l}\bigl(\Omega_*'(0) + \eta_y(0, \tau)\bigr)
  = (T - t)^{-1 - c_l}\bigl(\Omega_*'(0) + O((T - t)^{\gamma_0})\bigr) \to -\infty,
\]
since $\Omega_*'(0) < 0$ by Proposition~\ref{prop:reg}; this proves Conclusion~(2) and confirms $T_{\max}(b_*) = T$.

When $a = -1$ and $c_l = 1 + \lambda_* \in (1, 2)$, Step~1 and Lemma~\ref{lem:lwp}(4) give $\theta_0 \ge 0$, $0 \le \theta(x, t) \le \norm{\theta_0}_{L^\infty}$ on $\R \times [0, T)$, $\theta_{xx}(0, t) = \omega_x(0, t) \to -\infty$, and strong vanishing-viscosity convergence $\sup_{t \in [0, T_1]}\norm{\theta^\varepsilon(\cdot, t) - \theta(\cdot, t)}_{H^5(\R)} \to 0$ as $\varepsilon \to 0^+$ for every $T_1 \in (0, T)$. Moreover, for $x_1(t) := (T - t)^{1 + \lambda_*} y_1$ ($y_1 = 1$) and any $t \in [0, T)$,
\begin{align*}
  \bigl|\theta(x_1(t), t) - \theta(0, t)\bigr|
  &= (T - t)^{\lambda_*}\left|\int_0^{y_1} \bigl(\Omega_*(y) + \eta(y, \tau)\bigr)\,dy\right| \\
  &\ge (T - t)^{\lambda_*}\bigl(I_0 - y_1^{1/2} K_{H^2} e^{-\gamma_0\tau_0}\bigr)
  \ge \frac{I_0}{2}\,(T - t)^{\lambda_*}.
\end{align*}
Dividing by $|x_1(t)|^s = y_1^s (T - t)^{s(1 + \lambda_*)}$ gives $[\theta(\cdot, t)]_{\dot C^{0, s}(\R)} \ge \frac{I_0}{2}(T - t)^{\lambda_* - s(1 + \lambda_*)} \to +\infty$ for every $s \in \bigl(\frac{\lambda_*}{1+\lambda_*}, 1\bigr]$ (in particular $s = \frac{1}{2}$ since $\lambda_* < 1$). This completes the proof of Theorem~\ref{thm:transfer} and Corollary~\ref{cor:ccf}.

For Corollaries~\ref{cor:gclm_frac} and~\ref{cor:gclm_visc}, recall from \cite[Theorems~2.1 and~4.3 and Corollaries~4.5 and~4.6]{HQWW2024} that for every $a \le 1$, there exists a self-similar profile $(\Omega_a, c_l(a))$ with $c_\omega = -1$ and
\[
  c_l(a) = \frac{1 - a(2 - \mu_a)}{1 - a\mu_a},
  \qquad \mu_a \in \bigl(0,\; \min(1, |a|^{-1})\bigr),
  \qquad \mu_a \le \overline{\mu} := \frac{9\pi^2}{64} - \frac{3}{4} \approx 0.6379,
\]
and that $c_l(a) > 0$ (smooth non-expanding profile) whenever $a \in (0, 1)$ satisfies $a < \bigl(2 - \frac{\overline{\mu}}{9(1 - a/3)^2}\bigr)^{-1}$. Because $a = \underline{a} := \frac{400}{848 - 9\pi^2} \approx 0.5269 > \frac{1}{2}$ satisfies $1 - \frac{a}{3} < \frac{5}{6}$, this strict inequality holds at the closed endpoint $a = \underline{a}$ as well, giving $c_l(a) > 0$ for all $a \le \underline{a}$. Notice that:
\begin{itemize}
  \item For $a \in [-\frac{1}{2}, 0)$, $\mu_a > 0$ implies $c_l(a) = \frac{1 + |a|(2 - \mu_a)}{1 + |a|\mu_a} < 1 + 2|a| \le 2$, while at $a = 0$ we have $c_l(0) = 1$.
  \item For $a \in (0, 1)$, $\frac{\partial}{\partial\mu}\bigl(\frac{1 - a(2 - \mu)}{1 - a\mu}\bigr) = \frac{2a(1 - a)}{(1 - a\mu)^2} > 0$, so $c_l(a) \le \frac{1 - a(2 - \overline{\mu})}{1 - a\overline{\mu}} < 1$. In particular, for all $a \in (0, \underline{a}]$, $0 < c_l(a) \le \frac{1 - a(2 - \overline{\mu})}{1 - a\overline{\mu}} < 1$, whence $1/c_l(a) \ge \frac{1 - a\overline{\mu}}{1 - a(2 - \overline{\mu})} > 1$.
  \item Solving $\frac{1 - a(2 - \overline{\mu})}{1 - a\overline{\mu}} < \frac{1}{2}$ yields $2 - 4a + 2a\overline{\mu} < 1 - a\overline{\mu} \iff a > \frac{1}{4 - 3\overline{\mu}} = \frac{64}{400 - 27\pi^2} = a_{\mathrm{visc}} \approx 0.4793 < \underline{a}$. Thus for every $a \in (a_{\mathrm{visc}}, \underline{a}]$, the profile satisfies $0 < c_l(a) < \frac{1}{2}$ unconditionally.
\end{itemize}
By Proposition~\ref{prop:reg}(3), every smooth non-expanding profile of \cite{HQWW2024} with $c_l(a) \in [0, 2)$ is admissible in the sense of Definition~\ref{def:admissible}, so Theorem~\ref{thm:transfer} immediately yields Corollaries~\ref{cor:gclm_frac} and~\ref{cor:gclm_visc}.

Finally, for Corollary~\ref{cor:hqs_visc}: (1)~\cite[Proposition~6.2]{HouQinSong2026I} ensures that every whole-line fixed point of \cite{HQWW2024} is focusing ($c_l(a) > 0$) on all of $(0, a_{\mathrm{foc}}]$, while \cite[Proposition~5.2]{HouQinSong2026I} strengthens $\mu_a \le \overline{\mu}$ to the strict inequality $\mu_a < \overline{\mu}$; hence for every $a \in [a_{\mathrm{visc}}, a_{\mathrm{foc}}]$ (including the left endpoint $a = a_{\mathrm{visc}}$), $0 < c_l(a) < \frac{1 - a(2 - \overline{\mu})}{1 - a\overline{\mu}} \le \frac{1}{2}$, and admissibility by Proposition~\ref{prop:reg}(3) yields viscous blow-up via Theorem~\ref{thm:transfer}. (2)~\cite[Theorem~6.4 and Proposition~5.6]{HouQinSong2026I} supply a critical parameter $a_* \in (a_{\mathrm{foc}}, \frac{64}{176 - 9\pi^2})$ and a smooth odd whole-line profile with $\bar{c}_l = 0$ and $\bar{c}_\omega < 0$, which under the scaling normalization $(\Omega, c_l, c_\omega) \mapsto (|\bar{c}_\omega|^{-1}\Omega, 0, -1)$ yields $(\Omega_{a_*}, 0)$ with Gaussian decay, $c_*(y) > 0$ on $(0, \infty)$, and $c_*(y) \asymp y^{-1}$ as $y \to \infty$ (from $\lim_{y\to\infty} y^2 g(y) = \mathsf{b}_2/b > 0$ in \cite[Proposition~5.6]{HouQinSong2026I}); Proposition~\ref{prop:reg}(2) implies admissibility with $c_l = 0$ ($\alpha_* = +\infty$), so Theorem~\ref{thm:transfer} applies to every $\alpha \in (0, 2]$ and $\nu \ge 0$. \qed

\begin{remark}[Authorship and AI-assistance disclosure]
  AI reasoning and editing systems were used to assist in drafting, stress-testing, and refactoring the analytic arguments and manuscript exposition. All proofs in Sections~\ref{sec:reg}--\ref{sec:shooting} are purely analytic, relying only on standard functional-analytic and harmonic-analysis results, the published profile existence theorem of \cite{HQWW2024} (for Corollaries~\ref{cor:gclm_frac}--\ref{cor:gclm_visc}), and the preprint profile bounds of \cite{HouQinSong2026I} (for Corollary~\ref{cor:hqs_visc}).
\end{remark}

\bibliographystyle{plain}
\bibliography{references}

@article{BonaSmith1975,
  author  = {Bona, Jerry L. and Smith, Ronald},
  title   = {The initial-value problem for the {K}orteweg--de {V}ries equation},
  journal = {Philosophical Transactions of the Royal Society of London. Series A, Mathematical and Physical Sciences},
  volume  = {278},
  number  = {1287},
  pages   = {555--601},
  year    = {1975},
  doi     = {10.1098/rsta.1975.0035}
}

@misc{HuangGu2026,
  author        = {Huang, Xiangdi and Gu, Yongteng},
  title         = {Formation of Implosion Singularities in 3{D} Compressible {N}avier--{S}tokes--{K}orteweg Equation},
  year          = {2026},
  eprint        = {2608.10554},
  archivePrefix = {arXiv},
  primaryClass  = {math.AP}
}

@article{ConstantinLaxMajda1985,
  author  = {Constantin, Peter and Lax, Peter D. and Majda, Andrew},
  title   = {A simple one-dimensional model for the three-dimensional vorticity equation},
  journal = {Communications on Pure and Applied Mathematics},
  volume  = {38},
  number  = {6},
  pages   = {715--724},
  year    = {1985},
  doi     = {10.1002/cpa.3160380605}
}

@article{DeGregorio1990,
  author  = {De Gregorio, Salvatore},
  title   = {On a one-dimensional model for the three-dimensional vorticity equation},
  journal = {Journal of Statistical Physics},
  volume  = {59},
  number  = {5--6},
  pages   = {1251--1263},
  year    = {1990},
  doi     = {10.1007/BF01334750}
}

@article{OkamotoSakajoWunsch2008,
  author  = {Okamoto, Hisashi and Sakajo, Takashi and Wunsch, Marcus},
  title   = {On a generalization of the {C}onstantin--{L}ax--{M}ajda equation},
  journal = {Nonlinearity},
  volume  = {21},
  number  = {10},
  pages   = {2447--2461},
  year    = {2008},
  doi     = {10.1088/0951-7715/21/10/013}
}

@article{CCF2005,
  author  = {C\'ordoba, Antonio and C\'ordoba, Diego and Fontelos, Marco A.},
  title   = {Formation of singularities for a transport equation with nonlocal velocity},
  journal = {Annals of Mathematics},
  volume  = {162},
  number  = {3},
  pages   = {1377--1389},
  year    = {2005},
  doi     = {10.4007/annals.2005.162.1377},
  note    = {arXiv:0706.1969}
}

@article{CordobaCordoba2004,
  author  = {C\'ordoba, Antonio and C\'ordoba, Diego},
  title   = {A maximum principle applied to quasi-geostrophic equations},
  journal = {Communications in Mathematical Physics},
  volume  = {249},
  number  = {3},
  pages   = {511--528},
  year    = {2004},
  doi     = {10.1007/s00220-004-1055-1}
}

@article{CastroCordoba2010,
  author  = {Castro, \'Angel and C\'ordoba, Diego},
  title   = {Infinite energy solutions of the surface quasi-geostrophic equation},
  journal = {Advances in Mathematics},
  volume  = {225},
  number  = {4},
  pages   = {1820--1829},
  year    = {2010},
  doi     = {10.1016/j.aim.2010.04.018}
}

@article{LiRodrigo2008,
  author  = {Li, Dong and Rodrigo, Jos\'e},
  title   = {Blow-up of solutions for a 1{D} transport equation with nonlocal velocity and supercritical dissipation},
  journal = {Advances in Mathematics},
  volume  = {217},
  number  = {6},
  pages   = {2563--2568},
  year    = {2008},
  doi     = {10.1016/j.aim.2007.11.002}
}

@article{Dong2008,
  author  = {Dong, Hongjie},
  title   = {Well-posedness for a transport equation with nonlocal velocity},
  journal = {Journal of Functional Analysis},
  volume  = {255},
  number  = {11},
  pages   = {3070--3097},
  year    = {2008},
  doi     = {10.1016/j.jfa.2008.08.005}
}

@article{Kiselev2010,
  author  = {Kiselev, Alexander},
  title   = {Regularity and blow up for active scalars},
  journal = {Mathematical Modelling of Natural Phenomena},
  volume  = {5},
  number  = {4},
  pages   = {225--255},
  year    = {2010},
  note    = {arXiv:1009.0540}
}

@article{Do2014,
  author  = {Do, Tam},
  title   = {On a 1{D} transport equation with nonlocal velocity and supercritical dissipation},
  journal = {Journal of Differential Equations},
  volume  = {256},
  number  = {9},
  pages   = {3166--3178},
  year    = {2014},
  doi     = {10.1016/j.jde.2014.01.037},
  note    = {arXiv:1304.4296}
}

@article{SilvestreVicol2016,
  author  = {Silvestre, Luis and Vicol, Vlad},
  title   = {On a transport equation with nonlocal drift},
  journal = {Transactions of the American Mathematical Society},
  volume  = {368},
  number  = {9},
  pages   = {6159--6188},
  year    = {2016},
  note    = {arXiv:1408.1056}
}

@article{BaeGraneroLazar2018,
  author  = {Bae, Hantaek and Granero-Belinch\'on, Rafael and Lazar, Omar},
  title   = {Global existence of weak solutions to dissipative transport equations with nonlocal velocity},
  journal = {Nonlinearity},
  volume  = {31},
  number  = {4},
  pages   = {1484--1515},
  year    = {2018},
  doi     = {10.1088/1361-6544/aaa2e0},
  note    = {arXiv:1609.04357}
}

@article{FerreiraMoitinho2020,
  author  = {Ferreira, Lucas C. F. and Moitinho, Valter V. C.},
  title   = {Global smoothness for a 1{D} supercritical transport model with nonlocal velocity},
  journal = {Proceedings of the American Mathematical Society},
  volume  = {148},
  number  = {7},
  pages   = {2981--2995},
  year    = {2020},
  doi     = {10.1090/proc/14984},
  note    = {arXiv:1809.04373}
}

@article{HuntMuckenhouptWheeden1973,
  author  = {Hunt, Richard and Muckenhoupt, Benjamin and Wheeden, Richard},
  title   = {Weighted norm inequalities for the conjugate function and {H}ilbert transform},
  journal = {Transactions of the American Mathematical Society},
  volume  = {176},
  pages   = {227--251},
  year    = {1973},
  doi     = {10.1090/S0002-9947-1973-0312139-8}
}

@article{Chickering2023,
  author  = {Chickering, Kyle R. and Moreno-Vasquez, Ryan C. and Pandya, Gavin},
  title   = {Asymptotically self-similar shock formation for 1d fractal {B}urgers equation},
  journal = {SIAM Journal on Mathematical Analysis},
  volume  = {55},
  number  = {6},
  pages   = {7328--7360},
  year    = {2023},
  doi     = {10.1137/21M1426316},
  note    = {arXiv:2105.15128}
}

@article{OhPasqualotto2024,
  author  = {Oh, Sung-Jin and Pasqualotto, Federico},
  title   = {Gradient blow-up for dispersive and dissipative perturbations of the {B}urgers equation},
  journal = {Archive for Rational Mechanics and Analysis},
  volume  = {248},
  number  = {3},
  pages   = {54},
  year    = {2024},
  doi     = {10.1007/s00205-024-01985-x},
  note    = {arXiv:2107.07172}
}

@article{ElgindiJeong2020,
  author  = {Elgindi, Tarek M. and Jeong, In-Jee},
  title   = {On the Effects of Advection and Vortex Stretching},
  journal = {Archive for Rational Mechanics and Analysis},
  volume  = {235},
  number  = {3},
  pages   = {1763--1817},
  year    = {2020},
  note    = {arXiv:1701.04050}
}

@article{ElgindiGhoulMasmoudi2021,
  author  = {Elgindi, Tarek M. and Ghoul, Tej-Eddine and Masmoudi, Nader},
  title   = {Stable self-similar blowup for a family of nonlocal transport equations},
  journal = {Analysis \& PDE},
  volume  = {14},
  number  = {3},
  pages   = {891--908},
  year    = {2021},
  note    = {arXiv:1906.05811}
}

@article{EggersFontelos2020,
  author  = {Eggers, Jens and Fontelos, Marco A.},
  title   = {Selection of singular solutions in non-local transport equations},
  journal = {Nonlinearity},
  volume  = {33},
  number  = {1},
  pages   = {325--340},
  year    = {2020},
  doi     = {10.1088/1361-6544/ab4e0b}
}

@article{Chen2020,
  author  = {Chen, Jiajie},
  title   = {Singularity Formation and Global Well-Posedness for the Generalized {C}onstantin--{L}ax--{M}ajda Equation with Dissipation},
  journal = {Nonlinearity},
  volume  = {33},
  number  = {5},
  pages   = {2502--2532},
  year    = {2020},
  note    = {arXiv:1908.09385}
}

@article{ChenHouHuang2021,
  author  = {Chen, Jiajie and Hou, Thomas Y. and Huang, De},
  title   = {On the Finite Time Blowup of the {D}e {G}regorio Model for the 3{D} {E}uler Equation},
  journal = {Communications on Pure and Applied Mathematics},
  volume  = {74},
  number  = {6},
  pages   = {1282--1350},
  year    = {2021},
  note    = {arXiv:1905.06387}
}

@article{LushnikovSilantyevSiegel2021,
  author  = {Lushnikov, Pavel M. and Silantyev, Denis A. and Siegel, Michael},
  title   = {Collapse Versus Blow-Up and Global Existence in the Generalized {C}onstantin--{L}ax--{M}ajda Equation},
  journal = {Journal of Nonlinear Science},
  volume  = {31},
  number  = {5},
  pages   = {82},
  year    = {2021},
  doi     = {10.1007/s00332-021-09737-x}
}

@article{ChenHouHuang2022,
  author  = {Chen, Jiajie and Hou, Thomas Y. and Huang, De},
  title   = {Asymptotically self-similar blowup of the {H}ou--{L}uo model for the 3{D} {E}uler equations},
  journal = {Annals of PDE},
  volume  = {8},
  number  = {2},
  pages   = {24},
  year    = {2022},
  note    = {arXiv:2106.05422}
}

@article{WangLaiGomezSerranoBuckmaster2023,
  author  = {Wang, Yongji and Lai, Ching-Yao and G\'omez-Serrano, Javier and Buckmaster, Tristan},
  title   = {Asymptotic self-similar blow-up profile for three-dimensional axisymmetric {E}uler equations using neural networks},
  journal = {Physical Review Letters},
  volume  = {130},
  number  = {24},
  pages   = {244002},
  year    = {2023},
  note    = {arXiv:2201.06780}
}

@article{HQWW2024,
  author  = {Huang, De and Qin, Xiang and Wang, Xiuyuan and Wei, Dongyi},
  title   = {Self-similar finite-time blowups with smooth profiles of the generalized {C}onstantin--{L}ax--{M}ajda model},
  journal = {Archive for Rational Mechanics and Analysis},
  volume  = {248},
  number  = {2},
  pages   = {22},
  year    = {2024},
  doi     = {10.1007/s00205-024-01971-3},
  note    = {arXiv:2305.05895}
}

@misc{WangEtAl2025,
  author  = {Wang, Yongji and Bennani, Mehdi and Martens, James and Racani\`ere, S\'ebastien and Blackwell, Sam and Matthews, Alex and Nikolov, Stanislav and Cao-Labora, Gonzalo and Park, Daniel S. and Arjovsky, Martin and Worrall, Daniel and Qin, Chongli and Alet, Ferran and Kozlovskii, Borislav and Toma\v{s}ev, Nenad and Davies, Alex and Kohli, Pushmeet and Buckmaster, Tristan and Georgiev, Bogdan and G\'omez-Serrano, Javier and Jiang, Ray and Lai, Ching-Yao},
  title   = {Discovery of Unstable Singularities},
  year    = {2025},
  note    = {arXiv:2509.14185}
}

@misc{WangLegerLaiBuckmaster2025,
  author  = {Wang, Yongji and L\'eger, Tristan and Lai, Ching-Yao and Buckmaster, Tristan},
  title   = {Resolving Sharp Gradients of Unstable Singularities to Machine Precision via Neural Networks},
  year    = {2025},
  note    = {arXiv:2511.22819}
}

@misc{HuangTongWang2026,
  author  = {Huang, De and Tong, Jiajun and Wang, Xiuyuan},
  title   = {Self-similar finite-time blowups with singular profiles of the generalized {C}onstantin--{L}ax--{M}ajda model: theoretical and numerical investigations},
  year    = {2026},
  note    = {arXiv:2603.25104}
}

@misc{Xu2026a,
  author  = {Xu, Jie},
  title   = {The spectral picture of self-similar collapse in the {C}onstantin--{L}ax--{M}ajda equation},
  year    = {2026},
  note    = {arXiv:2607.19762}
}

@misc{CastroEncisoFernandez2026,
  author  = {Castro, \'Angel and Enciso, Alberto and Fern\'andez, Antonio J.},
  title   = {H\"older estimates up to the singular time for the {C}\'ordoba--{C}\'ordoba--{Fontelos} equation},
  year    = {2026},
  note    = {arXiv:2609.37232}
}

@misc{YangAmoudruzKoumoutsakos2026,
  author  = {Yang, Allen and Amoudruz, Lucas and Koumoutsakos, Petros},
  title   = {Discovery of Singularities in Partial Differential Equations Using Adaptive Numerical Discretizations},
  year    = {2026},
  note    = {arXiv:2610.30492}
}

@misc{HouQinSong2026,
  author  = {Hou, Thomas Y. and Qin, Xiang and Song, Peicong},
  title   = {The Periodic Generalized {C}onstantin--{L}ax--{M}ajda Equation {II}: Global Regularity and Singularity Formation},
  year    = {2026},
  note    = {arXiv:2611.36523}
}

@misc{HuangLi2026,
  author  = {Huang, De and Li, Xiangyuan},
  title   = {Asymptotically self-similar finite-time blowups of the generalized {C}onstantin--{L}ax--{M}ajda model and the 1{D} {H}ou--{L}uo model},
  year    = {2026},
  note    = {arXiv:2611.37084}
}

@misc{Lushnikov2026,
  author  = {Lushnikov, Pavel M. and Siegel, Michael and Silantyev, Denis A. and Ambrose, David M.},
  title   = {First- and second-order phase transitions in the collapsing dynamics of the generalized {C}onstantin--{L}ax--{M}ajda equation with viscous dissipation},
  year    = {2026},
  note    = {arXiv:2612.00672}
}

@misc{Grigoryants2026,
  author  = {Grigoryants, Vardan},
  title   = {Two unstable self-similar profiles for the inviscid {C}\'ordoba--{C}\'ordoba--{Fontelos} equation},
  year    = {2026},
  note    = {Preprint and certificate repository, December 11, 2026, \url{https://github.com/derivon-ai/ccf-profile-certificates}}
}

@misc{Sanchez2026,
  author  = {Sanchez, Bryan},
  title   = {Finite-time blowup in the {C}\'ordoba--{C}\'ordoba--{Fontelos} equation with fractional dissipation},
  year    = {2026},
  note    = {Preprint v1.0.0, December 26, 2026, doi:10.5281/zenodo.25648978}
}

@article{MRRS2022,
  author  = {Merle, Frank and Rapha\"el, Pierre and Rodnianski, Igor and Szeftel, J\'er\'emie},
  title   = {On the implosion of a compressible fluid {II}: Singularity formation},
  journal = {Annals of Mathematics},
  volume  = {196},
  number  = {2},
  pages   = {779--889},
  year    = {2022},
  doi     = {10.4007/annals.2022.196.2.4}
}

@article{Schochet1986,
  author  = {Schochet, Steven},
  title   = {Explicit solutions of the viscous model vorticity equation},
  journal = {Communications on Pure and Applied Mathematics},
  volume  = {39},
  number  = {4},
  pages   = {531--537},
  year    = {1986},
  doi     = {10.1002/cpa.3160390404}
}

@article{Ambrose2024,
  author  = {Ambrose, David M. and Lushnikov, Pavel M. and Siegel, Michael and Silantyev, Denis A.},
  title   = {Global existence and singularity formation for the generalized {C}onstantin--{L}ax--{M}ajda equation with dissipation: the real line vs.\ periodic domains},
  journal = {Nonlinearity},
  volume  = {37},
  number  = {2},
  pages   = {025004},
  year    = {2024},
  doi     = {10.1088/1361-6544/ad140c},
  note    = {arXiv:2207.07548}
}

@article{Silantyev2025,
  author  = {Silantyev, Denis A. and Lushnikov, Pavel M. and Siegel, Michael and Ambrose, David M.},
  title   = {Exact periodic solutions of the generalized {C}onstantin--{L}ax--{M}ajda equation with dissipation},
  journal = {Studies in Applied Mathematics},
  volume  = {155},
  number  = {3},
  pages   = {e70115},
  year    = {2025},
  doi     = {10.1111/sapm.70115},
  note    = {arXiv:2411.01891}
}

@misc{Xu2026b,
  author  = {Xu, Jie},
  title   = {Edmunds--{E}vans essential spectra of the generalized {C}onstantin--{L}ax--{M}ajda linearization},
  year    = {2026},
  note    = {arXiv:2609.13220}
}

@misc{HouQinSong2026I,
  author  = {Hou, Thomas Y. and Qin, Xiang and Song, Peicong},
  title   = {The Periodic Generalized {C}onstantin--{L}ax--{M}ajda Equation {I}: Steady States and Rescaled Profiles},
  year    = {2026},
  note    = {arXiv:2611.36518}
}

@misc{HouQinSong2026HC,
  author  = {Hou, Thomas Y. and Qin, Xiang and Song, Peicong},
  title   = {Self-Similar Singularity and Global Regularity for the Hyper-Convective Generalized {C}onstantin--{L}ax--{M}ajda Equation},
  year    = {2026},
  note    = {arXiv:2611.36100}
}

@article{Sakajo2003,
  author  = {Sakajo, Takashi},
  title   = {On global solutions for the {C}onstantin--{L}ax--{M}ajda equation with a generalized viscosity term},
  journal = {Nonlinearity},
  volume  = {16},
  number  = {4},
  pages   = {1319--1328},
  year    = {2003},
  doi     = {10.1088/0951-7715/16/4/307}
}

@misc{CCSV2024,
  author  = {Chen, Jiajie and Cialdea, Giorgio and Shkoller, Steve and Vicol, Vlad},
  title   = {Vorticity blowup in 2{D} compressible {E}uler equations},
  year    = {2024},
  note    = {arXiv:2407.06455}
}

@article{HouWang2024,
  author  = {Hou, Thomas Y. and Wang, Yixuan},
  title   = {Blowup analysis for a quasi-exact 1{D} model of 3{D} {E}uler and {N}avier--{S}tokes},
  journal = {Nonlinearity},
  volume  = {37},
  number  = {3},
  pages   = {035001},
  year    = {2024},
  doi     = {10.1088/1361-6544/ad1c2f},
  note    = {arXiv:2306.04146}
}

@book{EngelNagel2000,
  author    = {Engel, Klaus-Jochen and Nagel, Rainer},
  title     = {One-Parameter Semigroups for Linear Evolution Equations},
  series    = {Graduate Texts in Mathematics},
  volume    = {194},
  publisher = {Springer},
  year      = {2000}
}

\end{document}